\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathrsfs,mathtools,booktabs,array,longtable}
\usepackage[letterpaper,textwidth=5.92in,textheight=8.7in,headheight=14pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Sasaki--Einstein metrics on the five-sphere},pdfauthor={Jiale Wu}}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\cS}{\mathcal S}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cM}{\mathfrak M}
\newcommand{\reg}{\mathrm{reg}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\lct}{\operatorname{lct}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}

\newcommand{\sm}{\setminus}
\newcommand{\dd}{\mathrm d}

\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\allowdisplaybreaks[2]
\title[Sasaki--Einstein metrics on the five-sphere]{Sasaki--Einstein metrics on the five-sphere}
\author{Jiale Wu}
\email{jl-wu25@mails.tsinghua.edu.cn}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We classify Sasaki--Einstein metrics on the standard smooth five-sphere up to isometry, with the normalization $\Ric_g=4g$. Both the contact structure and the Reeb action are allowed to vary. We describe the moduli space in terms of marked log del Pezzo surfaces and determine its topology. The maximal real dimension is sixteen. Exactly one connected component attains this bound. It is the space of configurations of eleven distinct unordered points on the complex projective line modulo projective transformations and complex conjugation. The positive-dimensional components have fourteen distinct homeomorphism types, and there are countably infinitely many isolated points. The dimension bound is independent of the enumeration. Its proof uses local rigidity of the parametrized Reeb action and a restriction argument on the branch curve of second largest degree. For the discrete part we use a valuative criterion for K-stability on surfaces of Picard rank one, successive blowups at corners, and finite calculations in negative definite lattices.
\end{abstract}
\maketitle
\section{Introduction}\label{int}
How many parameters can a family of pairwise nonisometric Sasaki--Einstein metrics on the five-sphere have? Weighted hypersurfaces supply examples, but an upper bound has to account for variation of the Reeb flow and of the contact distribution. We determine the sharp bound and classify the entire space, including its isolated points.

Throughout, the sphere is the standard smooth $S^5$. Put
\[
 \cM=\{g:\Ric_g=4g,\ (\RR_{>0}\times S^5,\dd r^2+r^2g)
             \text{ admits a K\"ahler structure}\}/\Diff(S^5)
\]
with the $C^\infty$ quotient topology. Thus we forget the choice of complex structure on the cone. In particular, changing the sign of a Reeb field does not produce a second metric. No isotopy class of contact distributions is specified. The classification below makes no assertion that different components give different contact structures.

\begin{mainthm}\label{max}
The largest local dimension of $\cM$ is sixteen. Exactly one connected component has this dimension. Its cones are
\[
 x^2+y^3+F_{11}(z,t)=0,\qquad \wt(x,y,z,t)=(33,22,6,6),
\]
where the binary form has simple zeros. The zero sets are taken modulo projectivities and complex conjugation. Every other component has real dimension at most fourteen.
\end{mainthm}

The metric topology in this statement is essential. Counting monomials of a given weight gives neither an upper bound on deformations changing the circle action nor a proof that two nearby inequivalent polynomials give distinct isometry classes. We prove Theorem~\ref{max} first, without using the tables or the classification of unbranched surfaces.

Let $M_{0,n}$ be the space of ordered configurations of $n$ distinct points of $\PP^1$ modulo $\PGL_2(\CC)$. For $0\le r\le 2$ set
\[
 X_{h,r}=M_{0,h+3}/(\mathfrak S_{h+3-r}\times\langle\kappa\rangle).
\]
The first $r$ points keep their individual labels. The involution $\kappa$ is conjugation. Quotients in the statements are underlying topological spaces.

\begin{mainthm}\label{top}
The space $\cM$ is the topological sum of countably infinitely many isolated points and the spaces in Table~\ref{types}, with the indicated multiplicities. The fourteen entries represent pairwise nonhomeomorphic spaces. Every germ is a quotient of a ball in $\CC^h$ by a finite group of linear and antilinear transformations.
\end{mainthm}
\begin{table}[ht]
\caption{Positive-dimensional components. Here $\mathbb H$ is the closed upper half-plane, and $\infty$ denotes countable infinity.}\label{types}
\centering
\begin{tabular}{crr@{\qquad}crr}
\toprule
Dimension&Space&Number&Dimension&Space&Number\\
\midrule
16&$X_{8,0}$&1&8&$X_{4,2}$&4\\
14&$X_{7,1}$&1&6&$X_{3,1}$&13\\
12&$X_{6,1}$&2&6&$X_{3,2}$&$\infty$\\
10&$X_{5,1}$&4&4&$\RR^4$&13\\
10&$X_{5,2}$&2&4&$X_{2,2}$&$\infty$\\
8&$X_{4,0}$&1&2&$\mathbb H$&62\\
8&$X_{4,1}$&$\infty$&2&$\mathbb H\sm\{0\}$&$\infty$\\
\bottomrule
\end{tabular}
\end{table}

\begin{mainthm}\label{classification}
Normalized isometry classes are parametrized without repetition by the following list. In the last four lines the connected isometry group is a circle. A branch is an irreducible curve with nontrivial generic isotropy in its orbit space.
\begin{enumerate}
\item The round metric and the cones $xy+z^p+t^q=0$, $2\le p<q<2p$, $\gcd(p,q)=1$.
\item With at least two branches, the seven series of Table~\ref{tails} and the $795$ entries of the finite calculation in \sref{multiend}. Each entry prescribes a full configuration space.
\item With one branch, the nine series and $169$ exceptional entries of \sref{oneend}.
\item With no branches and one noncanonical point, the eight families in \sref{unone}.
\item With no branches and two noncanonical points, the three series of \sref{critical} with the indicated common endpoint counted once, and the $60$ isolated classes of \sref{models}.
\end{enumerate}
Only the second line has nontrivial continuous parameters. The circle bundle, the branch orders and the complex structure of the quotient up to conjugation determine the metric.
\end{mainthm}

The division into tails and finite lists depends on the convention at their endpoints. Our convention gives $28$ infinite series and $1+795+169+60=1025$ further components. Of the latter, $210$ have positive dimension. The finite data and verification programs accompanying this paper use these conventions.

\subsection{Background and strategy}
Boyer, Galicki and Koll\'ar \cite[Theorem 1 and Example 41]{BGK} constructed families of Einstein metrics on spheres using weighted hypersurfaces. Koll\'ar's description of Seifert bundles \cite{Kol} translates the topology of the total space into strong restrictions on an orbifold surface. The crucial input for the five-sphere is S\"u\ss's exclusion of irregular Sasaki--Einstein structures \cite[Corollary 2.6]{Su}. Collins and Sz\'ekelyhidi \cite[Theorems 1.2 and 8.1]{CS} produced infinitely many inequivalent metrics on $S^5$. Liu, Sano and Tasin \cite[Theorem 1.1]{LST} proved infinitude in every odd dimension at least five, even for homotopy spheres bounding parallelizable manifolds. We use the variational and valuative results of \cite{MSY,CS,LXZ,LST} to separate existence from the topology of the action.

For $L(2,3,11,11)$, Boyer, Macarini and van Koert \cite[Theorem 3.9]{BMK} report a family with twenty real parameters. The link admits a Sasaki--Einstein metric and the exponent two occurs only once, as required in their weighted hypersurface formula \cite[Proposition 3.6]{BMK}. Substitution in that formula gives a different count,
\[
 \dim P_{66}-\sum_{i=1}^4\dim P_{w_i}
   =(2+12)-(1+1+2+2)=8
\]
over $\CC$, or sixteen real parameters. Here $(w_1,w_2,w_3,w_4)=(33,22,6,6)$ and $P_j$ is the space of forms of weight $j$. At the Fermat member, the directions $z^{10}t$ and $zt^{10}$ are induced by linear changes of variables. The remaining mixed monomials $z^jt^{11-j}$, $2\le j\le9$, give the entire degree-$66$ Jacobian quotient. This calculation concerns weighted polynomials. Theorem~\ref{max} rules out further local directions for the metric quotient.

Two phenomena permit the classification. First, the volume of an Einstein metric of fixed positive Einstein constant is locally constant on the solution set. Comparison of two moments of a Hamiltonian then fixes the actual Reeb vector field under small changes of the metric. Second, the arithmetic of an integral homology sphere makes the class group of the coarse quotient cyclic. With two or more branches a restriction ring forces the quotient to be a weighted plane. With one branch the relevant object is a three-armed divisor. In the absence of branches the argument instead uses exceptional chains and the first nonempty linear system in the class group. The discriminants alone do not always determine the answer. In \sref{models} two surfaces with exactly the same oriented strings of orders eleven and thirteen give two distinct isolated points. Their normalized equations differ by the choice of a real root of $b^2-22b-4$.

A numerical criterion explains why it is possible to classify even the unbranched quotients. For a rank-one cyclic quotient del Pezzo surface $S$ with primitive exceptional lattice, the smooth locus is simply connected. If the canonical orbifold has no vector fields and its tangent sheaf has Euler characteristic zero, K-stability is equivalent to $K_S^2\max_P r_P<9$, where $r_P$ is the local group order and is one at a smooth point. The difficult direction is sufficiency. A hypothetical destabilizing divisor produces a curve that can be contracted after a single weighted extraction. If the contracted point is singular, an infinitesimal symmetry lifts through the construction. If the point is smooth, we obtain an anticanonical section and a restrictive integrality condition. See Theorem~\ref{criterion}.

Here is a guide to the dependencies. Sections~\ref{surface}--\ref{upper} prove the dimension theorem. After the symmetry reduction in Proposition~\ref{sym}, the three cases of the classification are independent except for the surface estimates in \sref{multiv} and the contraction argument in \sref{contract}. The two unbranched cases share Theorem~\ref{criterion}. Only the last of them needs the calculation in Sections~\ref{integer}--\ref{models}. Finally \sref{topology} identifies the underlying spaces without using a compactification of the Einstein moduli space. For papers with a listed preprint, locators refer to the indicated version of that preprint, except in \cite{BMK}. There we use the journal numbering. Proposition~3.6 and Theorem~3.9 correspond to Proposition~3.13 and Theorem~3.16 in the preprint.

The finite and infinite parts of the classification play different roles. For instance, the first row of Table~\ref{tails} gives infinitely many components of real dimension eight. Its first member parametrizes seven unordered points on a projective line. In every subsequent member one of the seven points is distinguished. Even the underlying quotient spaces detect this change. At the configuration of seventh roots of unity the first member has nonzero local cohomology in degree four with coefficients in $\FF_7$, whereas this group vanishes everywhere on each subsequent member. In real dimension four, by comparison, keeping one label on five points has no effect on the homeomorphism type.

\tableofcontents

\section{The quotient surface}\label{surface}
We work over $\CC$. For a normal surface with quotient singularities, the canonical orbifold is the smooth stack obtained by retaining the local uniformizing groups without reflections. Intersection theory with rational coefficients is understood on the coarse space unless otherwise specified. A curve on this orbifold is called smooth if its pullback to each uniformizing chart is smooth. We use additive notation for line bundles.

\subsection{Extracting the data}
By \cite[Corollary 2.6]{Su} every Reeb flow under consideration is quasi-regular. Except at the round metric, the Sasaki structure is determined by the metric up to simultaneous reversal of the Reeb field and conjugation of the cone complex structure \cite[proof of Theorem 21]{BGK}. Indeed the nonflat cone is irreducible, and the hyperk\"ahler alternative is excluded by dimension. Thus the Reeb circle is central in the identity component of the isometry group. Denote the effective quotient by $\cZ$, the coarse surface by $S$, and its canonical orbifold by $\cS$.

\begin{prop}\label{orbdata}
The surface $S$ is a rational homology projective plane with ample anticanonical class. It has at most three singular points, cyclic of pairwise coprime orders $r_P$. There is a positive generator $A$ of $\Cl(S)$ whose image generates every local class group. Write
\[
 R=\prod_P r_P,\qquad A^2=1/R,\qquad -K_S=\ell A,\qquad N=K_S^2.
\]
The orbifold $\cZ$ is obtained from $\cS$ by taking roots of orders $m_i\ge2$ along $b$ smooth rational curves $C_i\sim d_iA$ with simple normal crossings. The orders are pairwise coprime and $(m_i,d_i)=1$. Set
\begin{equation}\label{index}
 M=\prod_i m_i,\quad
 \Delta=\sum_i(1-1/m_i)C_i,\quad B=\ell-\sum_i(1-1/m_i)d_i,\quad I=MB.
\end{equation}
Then $B>0$, $\Pic(\cZ)=\ZZ H$, $A=MH$ on $\cZ$, and $-K_{\cZ}=IH$. The total space is the unit circle bundle in $-H$.
\end{prop}

\begin{proof}
First we explain why the quotient may be treated algebraically. The dual of the line orbibundle whose unit circle bundle is the given fibration has a positive Hermitian metric by the curvature of the Sasaki connection. Each stabilizer is cyclic and acts faithfully on the fiber since the local uniformizing actions on the total space are free. Thus this is an orbifold polarization in the sense of Ross and Thomas \cite[Definition 2.7 and Proposition 2.11]{RT}. Their weighted projective embedding realizes $\cZ$ as a closed suborbifold with the induced stabilizers. Its coarse image is algebraic by Chow's theorem. Taking the reduced inverse image of this image in the weighted projective stack recovers the embedded orbifold, as is seen in the finite charts. The transverse Einstein equation gives positivity of $-K_{\cZ}$, so its descent after taking a sufficiently divisible power is ample.

Locally the stabilizer acts diagonally on two coordinates. Divide first by its reflection subgroups in the two axes. Their orders are coprime since their intersection is trivial. The residual quotient is small, giving the canonical chart. There are no triple points or self-crossings, since the two branches of a self-crossing would have the same nontrivial order. Each coarse branch is smooth as a curve. Geraschenko and Satriano \cite[Theorem 1]{GS} recover the stack as the canonical stack of the iterated root stack over $\cS$. Here the divisors in the canonical charts are coordinate axes, so taking their roots gives smooth charts and the final canonical-stack operation is trivial. The canonical divisor formula for these roots gives the ampleness of $-(K_S+\Delta)$.

The Borel fibration with fiber $S^5$ over $BS^1$ gives
$\pi_1^{\orb}(\cZ)=1$, $H^2(\cZ,\ZZ)=\ZZ$ with generator the circle class, and rational Betti numbers $1,0,1,0,1$. The latter are unchanged on passage to $S$. Thus $\rho(S)=1$, $-K_S$ is ample and every two branches meet. Their orders are pairwise coprime. The torsion formula \cite[Theorem 50(1)]{Kol} implies $g(C_i)=0$, since each genus contributes $(\ZZ/m_i)^{2g(C_i)}$ to $H^3(S^5,\ZZ)$.

A loop in $S_{\reg}$ can avoid the branch curves. Close a lift by a fiber arc, and fill it upstairs by a disc avoiding the finitely many orbits over singular points, which have real codimension four. Projection gives $\pi_1(S_{\reg})=1$. Thus $H_1(S_{\reg},\ZZ)=0$. The rank-one log del Pezzo surface $S$ has only cyclic singularities, so \cite[Theorem 1.2]{HK} bounds their number by three. On the minimal resolution $Y$, $H^2(Y,\ZZ)=\Pic(Y)$ is unimodular, since quotient points are rational, Kodaira vanishing applies on $\cS$, and $Y$ is simply connected by moving loops off the exceptional set. For the lattice $\Lambda$ of exceptional curves excision gives
\[
 H^2(Y,\ZZ)\longrightarrow\Lambda^\vee\longrightarrow H_1(S_{\reg},\ZZ)=0.
\]
In particular $\Lambda$ is primitive, of corank one, and $\Cl(S)=\Pic(Y)/\Lambda$ surjects onto $\Lambda^\vee/\Lambda=\bigoplus_P\ZZ/r_P$. These are precisely the restrictions of characters on the lens space boundaries. This proves the coprimality and generator assertions. The orthogonal complement has discriminant $R$, and projection of the unimodular lattice onto its rational span gives its dual. Thus $A^2=1/R$.

The exponential sequence and vanishing identify $\Pic(\cZ)$ with $H^2(\cZ,\ZZ)$. Removing the characters at the generic points of the root divisors makes a line bundle descend to $\cS$. Hence
\[
 \Pic(\cZ)=\langle A,T_1,\ldots,T_b\mid m_iT_i=d_iA\rangle.
\]
The maximal minors are, up to sign, $M$ and $d_i M/m_i$. Their gcd is one precisely under the asserted primitivity conditions. The formulas follow by adjunction.
\end{proof}

\subsection{The inverse construction}\label{inverse}
Suppose conversely that we have surface and curve data as in Proposition~\ref{orbdata}, including the class group and local generator conditions. The stabilizers of the root orbifold are abelian, and their character groups are generated by the restrictions of $A,T_i$. Indeed $A$ generates on the coarse quotient group and the root characters generate on the kernel. Thus $H$ acts faithfully at each point, the stabilizers are cyclic and the circle bundle is smooth. The section algebra of $H$ is obtained from $\bigoplus_{j\ge0}H^0(S,jA)$ by multiplying degrees by $M$ and adjoining
\begin{equation}\label{roots}
 u_i^{m_i}=F_i,\qquad \deg u_i=Md_i/m_i ,
\end{equation}
where $F_i$ cuts out $C_i$. Reduce exponents modulo $m_i$ and push down to check this in each degree. The punctured spectrum is the complement of the zero section in $-H$, as is seen by localizing at sections of a sufficiently divisible very ample multiple. The ring is normal, being the ring of functions on the normal total space. For a quotient coming from a metric, the same section ring recovers its complex cone. Indeed radial translation and the Reeb flow identify the punctured cone with the holomorphic punctured bundle, and holomorphic functions of integral circle weight $j$ there are precisely sections of $jH$. The completion adds the vertex by normality. The zero section contracts projectively, by the Veronese construction followed by normalization. Its discrepancy is $I-1$ by adjunction. There is no divisorial inertia upstairs. Moreover the cone is factorial. In fact the Picard group of the punctured cone is $\Pic(\cZ)/\ZZ H=0$ by homotopy invariance on the line bundle and the localization sequence for the zero section. Removal of the vertex does not change the class group. A trivialization of $K_{\cZ}+IH$ gives a nowhere vanishing canonical form off the vertex, and the total space has quotient singularities. This gives a klt Fano cone with normalized Reeb generator $3/I$ times the effective circle generator.

We will check simple connectivity in each construction. In the complete intersection cases the affine cone has complex dimension three and is smooth away from its vertex. Its small link is $(3-2)$-connected by Hamm's theorem \cite[Corollary 1.3, p.~237]{Hamm}. Positive weighted radial dilation identifies this link with the circle bundle, since each positive real orbit meets both the small Euclidean sphere and the unit circle bundle exactly once and transversely.

In the other constructions it suffices to prove orbifold simple connectivity. Hurewicz and primitivity then make evaluation of $H$ on $\pi_2^{\orb}$ surjective, and we use the homotopy sequence of the circle bundle. For one branch, if $S_{\reg}$ is simply connected and the complement group in $S_{\reg}$ is abelian, it is $\ZZ/d$ generated by a meridian. Indeed $H^2(S_{\reg},\ZZ)=\ZZ A$ by excision, so intersection with $C$ has image $d\ZZ$. Imposing the $m$th power relation kills the group \cite[Definition 35]{Kol}. In all cases the total space is now simply connected, so its first rational homology and the abelianized orbifold fundamental group of the base vanish. The base has rational singularities and second Betti number one. Thus \cite[Theorem 50(1)]{Kol} gives $H^3=0$ for the total space, since all branch genera vanish. By Poincar\'e duality $H_2=0$. The linking pairing and the homomorphism defined by $w_2$ are therefore trivial. Barden's classification \cite[Theorem 2.2]{Bar} identifies this closed simply connected five-manifold diffeomorphically with $S^5$.

The cone is smooth away from its vertex and the Reeb ray is rational. Thus existence amounts to K-polystability of $(S,\Delta)$ by \cite[Theorem 2.6]{LST}, which relates the quotient pair to the cone criterion of \cite[Theorem 1.1]{CS}. We follow \cite{LST} in calling the condition allowing equality only for product configurations K-polystability. When the automorphism group is finite this amounts to K-stability. Write $L=-(K_S+\Delta)=BA$. We use the Fujita--Li valuative criterion in the form of \cite[Theorem 2.9]{LXZ}
\begin{equation}\label{val}
 A_{S,\Delta}(v)> S_L(v):=\frac{1}{L^2}\int_0^\infty\vol(L-tv)\,\dd t
\end{equation}
for all prime divisorial valuations. Here $A_{S,\Delta}$ denotes log discrepancy, with value one on a prime in the smooth locus outside the boundary. On a model carrying the prime we subtract $t$ times that prime from the pulled-back divisor. We use homogeneity in both the valuation and the polarization. The corresponding non-strict inequalities characterize semistability.

The transverse Einstein constant is six. The K\"ahler class is $\pi IH/3$, and a general orbit has length $2\pi I/3$. Consequently
\[
 \frac{\vol(g)}{\pi^3}=\frac{I^3}{27RM^2}.
\]
An isomorphism of marked surfaces preserves the primitive polarization and lifts to the bundle. A conjugate isomorphism lifts with reversal of the fibers. Reverse the Sasaki structure on one side in the conjugate case. The lifted identification now matches both the normalized Reeb field and the transverse complex structure, which is the compatibility required in the uniqueness theorem of Nitta and Sekiya \cite[Theorem B]{NS}. The transverse class is fixed, and after matching curvatures the connections differ by a closed basic one-form, removable by fiber rotation since $H^1(\cZ,\RR)=0$. Conversely an isometry of nonround metrics preserves or reverses the Sasaki structures, so gives exactly one of these identifications.

\subsection{A deformation formula}
Put $t_i=d_i/\ell$ and $e_i=\sum_{P\in C_i}(1-1/r_P)$. At a point of type $\frac1r(1,a)$ take $1\le a,a'<r$ with $aa'\equiv1\bmod r$. Attach to the axes the two numbers
\[
 (r-1-a)/r,\qquad(r-1-a')/r.
\]
An axis with tangent character normalized to one is assigned the number using its normal character. Delete the number for each branch through the point. In the scalar case delete one copy per branch. Denote the sum of the numbers left at all points by $\epsilon$.

\begin{lem}\label{rr}
We have $H^1(S,jA)=0$ for every integer $j$ and $H^2(T_{\cZ})=0$. If the connected isometry group is the Reeb circle, then $H^0(T_{\cZ})=0$ and
\begin{equation}\label{tangent}
 Nt_i(1-t_i)=2-e_i,\qquad
 h:=h^1(T_{\cZ})=1-b+N\Big(\sum_i t_i-1\Big)-\epsilon .
\end{equation}
\end{lem}
\begin{proof}
On $\cS$ a positive multiple of $A$ has a metric pulled back from a projective embedding, positive off the quotient points. Small invariant cutoff quadratic potentials give strict positivity also in their charts. Kodaira vanishing applied to $K_{\cS}+(j+\ell)A$ for $j\ge0$, and duality for $j<0$, give the first assertion. Kodaira--Nakano vanishing applies to $T_{\cZ}=\Omega^1_{\cZ}\otimes(-K_{\cZ})$. The identities used in these vanishing theorems hold on finite charts by invariant integration. For a holomorphic vector field, contraction with the Einstein form gives a complex potential. After removing its mean the potential has complex Laplace eigenvalue six. The Bochner formula makes the $(1,0)$ gradients of both real components holomorphic. A nonconstant real potential gives a Hamiltonian Killing field, which lifts horizontally with a vertical correction by the Hamiltonian to preserve the connection. This would give a second infinitesimal isometry.

Orbifold Riemann--Roch \cite[formula (IV), p.~153]{Kaw} on $T_{\cS}-2\OO$ has identity term $N-c_2(\cS)$, with $c_2(\cS)=3-\sum_P(1-1/r_P)$. At a nontrivial stabilizer it contributes
\[
 \frac1r\sum_{\zeta^r=1,\ \zeta\ne1}
 \frac{\zeta+\zeta^a-2}{(1-\zeta^{-1})(1-\zeta^{-a})}
 =\frac{r-1-a-a'}r .
\]
Indeed $\sum_{\zeta\ne1}\zeta^j/(1-\zeta^{-1})=(r-1)/2-j$ for $0\le j<r$ by taking successive differences. Thus $\chi(T_{\cS})=N-1+\sum_P(2-(a+a'+2)/r)$. Taking invariants in root coordinates pushes $T_{\cZ}$ to $T_{\cS}(-\log\sum C_i)$, without higher images. The quotient of $T_{\cS}$ by this sheaf is the sum of the normal bundles. Adjunction gives the first equality of \eqref{tangent}. For each normal bundle the Euler characteristic is
\[
 1+Nt_i^2-\sum_{P\in C_i}\sigma_P/r_P
 =Nt_i-1+\sum_{P\in C_i}(r_P-1-\sigma_P)/r_P ,
\]
where $\sigma_P$ is the normal character. Subtraction proves the formula.
\end{proof}

\section{Rigidity of the action and the metric quotient}\label{action}
\begin{prop}\label{freeze}
Let $g_j\longrightarrow g$ smoothly be normalized Sasaki--Einstein metrics on $S^5$ with $g$ nonround. After pullback by diffeomorphisms converging smoothly to the identity and a choice of signs, the Reeb fields agree with that of $g$ for all sufficiently large $j$.
\end{prop}
\begin{proof}
We first establish local constancy of volume on the space of Einstein metrics with a fixed positive Einstein constant $\lambda$ on a closed manifold of dimension $n$. This preliminary change of gauge is independent of the one used below to compare isometry groups. Use the divergence $\delta_g$ with a minus sign. For $k\ge 4$ solve
\[
  \delta_g(\psi^*h-g)=0,\qquad \psi(x)=\exp_x^g X(x),
\]
near $(X,h)=(0,g)$. Take $C^{k+1,\alpha}$ fields orthogonal in $L^2(g)$ to the Killing fields, $C^{k+3,\alpha}$ inputs $h$ and $C^{k-1,\alpha}$ outputs, identifying one-forms with fields by $g$. The output lies in the same orthogonal complement by integration by parts. The spare derivatives give a $C^1$ map, without requiring differentiability of composition at equal regularity. Its field derivative is the elliptic isomorphism $2\delta_g\delta_g^*$ on these complements. The implicit function theorem gives $u=\psi^*h$ close to $g$ in $C^{k,\alpha}$.

For an Einstein input the resulting $u$ solves the real analytic equation
\[
  \mathcal E(u)=\Ric(u)-\lambda u+\delta_u^*\delta_g(u-g)=0
\]
in $C^{k-2,\alpha}$. The symbol of the derivative at $g$ sends a symmetric tensor $b$ to
$(|\zeta|^2b+\zeta\otimes\zeta\,\mathrm{tr}_g b)/2$, invertible for $\zeta\ne0$ by taking the trace. The derivative is Fredholm. Project the equation onto the range of this derivative and solve in a closed complement of the kernel. This places all nearby gauged solutions in an analytic family over a neighborhood of zero in the finite-dimensional kernel. Restrict to this family the functional
\[
                 u\longmapsto\int(\mathrm{scal}_u-(n-2)\lambda)\,\dd V_u .
\]
Each Einstein solution is critical with value $2\lambda\vol(u)$ by first variation. The restriction has only one critical value near zero. Indeed complexify it and decompose the germ of its critical locus into finitely many irreducible germs. On the regular part of each, the differential vanishes, so the function is constant on that germ, with its value at zero. This proves volume constancy. At the round metric, equality in Bishop's volume comparison now gives isolation up to isometry.

By Ebin's theorem \cite[Theorem 8.1]{Ebin} we may pull back by diffeomorphisms tending smoothly to the identity so that $\Isom(g_j)\subset\Isom(g)$. Indeed one may use a decreasing countable neighborhood basis at the identity. See also the Slice Theorem in \cite[pp.~1--2]{CK}. Relabel the pulled-back metrics. Uniform equivalence of the metrics bounds the unit Reeb fields in the fixed finite-dimensional Killing algebra, hence in every smooth norm. Subsequential limits satisfy the Sasaki equations of $g$ and are therefore $\pm\xi$. Choosing signs by the $L^2(g)$ pairing with $\xi$ gives $\xi_j\to\xi$. The complex structures $J_j$ on the cones then converge to $J$ on compact annuli, since $J_j=\nabla^{\rm cone,j}\xi_j$. Put $V=\xi_j$, $\eta=g(\xi,\cdot)$ and $\phi=\eta(V)>0$. The connected flow of $V$ preserves the old Sasaki structure by uniqueness up to sign. It acts on the parallel complex volume form of the old cone with weight $c$, and on the new one with weight $3$ since $\nabla^{\rm cone}V=J_j$ there. The respective canonical connections are flat by Ricci flatness and have trivial holonomy by simple connectivity. Write $\Omega$ and $\Omega_j$ for nonzero parallel sections, using pullback by the flow to define the weights. Each flow acts by a character on the corresponding complex line of parallel sections. Along $r=1$, on the full real tangent bundle of the cone, put
\[
        D_j=\tfrac12(1-J_jJ), \qquad D_jJ=J_jD_j .
\]
This is a complex linear bundle isomorphism by convergence and intertwines the flow since both structures are preserved. Here $D_j^*$ denotes the induced pointwise pullback of forms. Thus $D_j^*\Omega_j/\Omega$ is a map $S^5\to\CC^*$ whose winding along any closed $V$-orbit of period $T_j$ is $(3-c)T_j/(2\pi)$. The orbit is null-homotopic in $S^5$. Hence $c=3$, with no comparison of periods.

On the old cone $\iota_V\omega=-\dd F$ with $F=r^2\phi/2$, since $\omega=\dd(r^2\eta/2)$ and $\eta$ is invariant. Thus $V=J\nabla F$ and the Killing equation implies that the Hessian of $F$ commutes with $J$. Evaluating the Lie derivative of $\Omega$ by parallelism gives $3i=\mathrm{tr}_{\CC}(\nabla V)=i\Delta_{\rm cone}F/2$, with $\Delta=\operatorname{div}\nabla$. Thus $6=6\phi+\Delta_g\phi/2$ and $\operatorname{avg}_g\phi=1$. Interpolate linearly between $\alpha=\eta/\phi$ and $\eta_j=g_j(V,\cdot)$. Both forms are invariant and take value one on $V$. Along this interpolation
\[
 \frac{\dd}{\dd s}\int\alpha_s\wedge(\dd\alpha_s)^2
 =3\int(\eta_j-\alpha)\wedge(\dd\alpha_s)^2=0
\]
since all three factors on the right annihilate $V$. No contact condition is needed along the path. For the two Sasaki structures the contact orientations agree by convergence and the corresponding contact volume forms are eight times the Riemannian ones. Since $\alpha\wedge(\dd\alpha)^2=\phi^{-3}\eta\wedge(\dd\eta)^2$, volume constancy gives $\operatorname{avg}_g\phi^{-3}=1$. Strict convexity gives $\phi=1$. Invariance now gives $\iota_V\dd\eta=0$, proving $V=\xi$.
\end{proof}

\begin{prop}\label{sym}
The first line of Theorem~\ref{classification} is exactly the locus with extra continuous symmetries. All its points are isolated.
\end{prop}
\begin{proof}
Set aside the round metric, already isolated. If the identity component is larger than the central Reeb circle, this circle lies in a two-torus of isometries. The torus acts on each graded piece in \sref{inverse}. On a finite-dimensional graded generating space this action diagonalizes with integral characters, hence extends to an algebraic torus action on the section ring. It has rank two by effectiveness on the punctured cone. By \cite[Proposition 2.4 and Corollary 2.5]{Su}, the factorial affine cone is smooth or is $xy+z^p+t^q=0$ with coprime exponents greater than one. We spell out compatibility with the grading. Lift a torus eigenbasis of $\mathfrak m/\mathfrak m^2$ to homogeneous generators, using positivity to induct on weights. In the singular case the single relation is an eigenvector, with quadratic part of rank two or three. The quadratic part pairs a character space only with the space of the complementary character relative to the relation. On the quotient by its radical, spaces paired with themselves all have the same character since the character lattice is torsion free. Thus one can split off $xy$ or $xy+z^2$ in eigenvectors. In increasing ordinary degree, express terms involving these variables as sums of first partials of the quadratic form times eigenpolynomials of the appropriate weights and subtract by triangular coordinate changes. The corrections involve only lower weights, and fixed weight bounds the ordinary degree. The remainder cannot vanish, since the singularity is isolated. The class of $x$ in the cotangent space is nonzero, hence $x$ cannot be a product of two nonunits in the factorial local ring. It is prime, so the binary remainder in the rank-two case is irreducible. A weighted binary form factors over $\CC$ into coordinate factors and binomials $z^p-c t^q$ with $(p,q)=1$, by grouping the exponents along the primitive step of the weight line. The remainder has order at least three, so it is one such binomial with both exponents greater than one. In rank three the last pure power has odd exponent by the same primality argument. The length and last nonzero maximal ideal power of the Tjurina algebra are $(p-1)(q-1)$ and $p+q-4$, recovering the pair.

For weights $\alpha,\beta,\gamma,\delta$ in this order, normalization gives $D=\alpha+\beta=p\gamma=q\delta$ and $\gamma+\delta=3$. The leading coefficient of the index character is proportional to $D/(\alpha\beta\gamma\delta)$, by dividing $1-e^{-Ds}$ by the four factors $1-e^{-w_i s}$ and taking the leading term at $s=0$. By volume minimization \cite[formula (1.17) and Section 3]{MSY}, this coefficient is stationary along normalized product actions. Equivalently, the product action and its inverse give opposite Futaki invariants, both nonnegative \cite[pp.~5--6]{CS}. Varying the weights by $(1,-1,0,0)$ gives $\alpha=\beta$. In the smooth case pairwise opposite variations at fixed sum likewise give equal weights, hence the round metric by uniqueness.

For $p<q$, existence is equivalent to $q<2p$ by \cite[Theorem 1.2]{CS}. The normalized weights above are precisely those in \cite[Theorem 8.1(I)]{CS}. To check the topology, write $xy$ as a sum of two squares. In the Brieskorn graph for $(2,2,p,q)$ an edge joins exponents of gcd greater than one. Both $p,q$ are isolated if both are odd. Otherwise there is one odd isolated vertex and the three even vertices have pairwise gcd two. Thus the link is a topological sphere by \cite[Theorem 30]{BGK}, and is diffeomorphic to the standard sphere by \cite[Theorem 2.2]{Bar}. Opposite scaling of $x,y$ induces a nonzero holomorphic vector field on the quotient, so the argument of Lemma~\ref{rr} gives an additional infinitesimal isometry.

For the hypersurface quotient of degree $D$ in the weighted projective stack, the restriction sequence gives $H^1(\OO_{\cZ}(j))=0$ for all $j$. Euler and normal sequences identify $H^1(T_{\cZ})$ with the Jacobian quotient in degree $D$ since $H^2(\OO_{\cZ})=0$. No surviving monomial $z^it^j$ has $qi+pj=pq$ with $0\le i\le p-2$, $0\le j\le q-2$, by reduction modulo $p,q$. Thus the fixed-action transverse complex structure is rigid by the Kuranishi construction \cite[Section 3.1.1]{vC}. Here basic tensors are precisely orbifold tensors. One can also use the gauge below, restricting vector fields to the orthogonal complement of holomorphic fields. The gauge output is automatically orthogonal to the latter and the fixed point equation has only the zero solution when $H^1(T_{\cZ})=0$. Uniqueness of the normalizing map without this restriction is unnecessary. Small changes of orbifold coordinates lift along an isotopy by horizontal transport. Proposition~\ref{freeze} and metric uniqueness therefore give isolation.
\end{proof}

\begin{prop}\label{germ}
At every remaining point the metric quotient has the germ of $H^1(T_{\cZ})$ modulo the finite group $\Isom(g)/S^1$.
\end{prop}
\begin{proof}
Proposition~\ref{freeze} fixes the parametrized locally free circle action, including its exceptional stabilizers. Hence we may use the same differentiable orbifold and the same smooth circle bundle. A transverse structure can be read on the normal bundle of the flow, with no choice of a moving horizontal distribution. It converges smoothly when the Sasaki structures converge.

\smallskip\noindent\emph{The complex slice.}
In the Beltrami description use $\bar\partial^*\mu=0$. The linearized change of gauge on vector fields is, up to sign, $\bar\partial^*\bar\partial$, invertible by Lemma~\ref{rr}. Identify real orbifold fields with their $(1,0)$ parts and use the pointwise exponential of the reference quotient metric. As in the volume argument, the pullback followed by the gauge operator is $C^1$ on $C^{k+1,\alpha}$ fields and $C^{k+3,\alpha}$ inputs, with values in $C^{k-1,\alpha}$. This gives a unique small normalizing field. For smooth input the gauge equation is a quasilinear elliptic system near zero and bootstraps on the uniformizing charts. For a sequence converging smoothly, uniqueness identifies the solutions obtained at successively higher fixed regularities, so they converge smoothly to zero. The isotopy obtained by scaling the field lifts to the circle bundle. The integrability equation in this gauge has a smooth Kuranishi base with harmonic coordinates because $H^2(T_{\cZ})=0$ \cite[Section 3.1.1 and Proposition 40]{vC}. The elliptic estimates are local on finite charts with invariant data. More explicitly, with $\mathcal H$ and $\mathcal G$ the harmonic projection and Green operator of the reference Dolbeault Laplacian, solve
\[
 \mu=t+\tfrac12\bar\partial^*\mathcal G[\mu,\mu],\qquad
 t\in\mathcal H^{0,1}(T_{\cZ}),
\]
using the sign convention $\bar\partial\mu=[\mu,\mu]/2$. This is an implicit equation with identity derivative in $\mu$ at zero. In complex dimension two the right side of the integrability equation has top antiholomorphic degree, so its closedness is automatic. The vanishing of the harmonic part in degree two now gives integrability by Hodge decomposition. Conversely the gauge and the equation give precisely this fixed point identity. The map $\bar\partial^*\mathcal G$ gains one derivative, offsetting the derivative in the bracket. The gauge and integrability equations together form a small elliptic perturbation of the Dolbeault system, so elliptic bootstrapping also gives smooth parameter dependence in every higher norm. An isometry preserving the Reeb field acts on the parameter space by complex linear pullback. One reversing it acts by pullback followed by complex conjugation, since one must reverse the sign of the pulled-back transverse complex structure. Both operations intertwine the gauge, the bracket and the Green operator. The circle acts trivially.

\smallskip\noindent\emph{Return to Einstein metrics.}
Write $J_t$ for the transverse structures just obtained. Choose a smooth family of Hermitian metrics on their anticanonical bundles agreeing at zero with the one induced by the reference Einstein metric. The associated volume forms $\Omega_t$ satisfy $\Ric(\Omega_t)=6\omega_t^0$ for a smooth family of closed forms $\omega_t^0$, positive for small $t$. Use $\Ric(\Omega)=-i\partial\bar\partial\log\Omega$ in local holomorphic coordinates. Solve
\[
 \log\frac{(\omega_t^0+i\partial_t\bar\partial_t u)^2}{\Omega_t}+6u=0
                  \quad\text{modulo constants},
\]
with $u$ of reference mean zero. At $(0,0)$ the potential derivative is the nonpositive complex Laplacian plus six on functions modulo constants. Its kernel vanishes by the Bochner argument in Lemma~\ref{rr}, and self-adjoint elliptic theory gives surjectivity. The implicit function theorem and regularity give a smoothly varying form $\omega_t$ with $\Ric(\omega_t)=6\omega_t$. Its cohomology class is fixed since $J_t$ is homotopic to $J_0$. For the reference Hodge operators take
\[
       \eta_t=\eta+2\pi_{\rm orb}^*\dd^*\mathcal G_{\rm dR}(\omega_t-\omega_0)
\]
where $\pi_{\rm orb}$ is the quotient map and $\mathcal G_{\rm dR}$ the real Green operator. Exactness gives $\dd\eta_t=2\pi_{\rm orb}^*\omega_t$ and $\eta_t(\xi)=1$. This is the regular Sasaki construction in the finite charts, giving the metric $\eta_t^2+\pi_{\rm orb}^*(\omega_t(\,\cdot\,,J_t\,\cdot\,))$ with Ricci tensor four times the metric. Its isometry class is independent of these choices and invariant under the finite action by \sref{inverse}.

\smallskip\noindent\emph{Identifications and topology.}
Suppose two parameter sequences tend to zero and corresponding metrics are isometric. A subsequence of the isometries converges smoothly to a reference isometry. Indeed the first derivatives of the maps and inverses are uniformly bounded, and preservation of the Levi-Civita connections bounds higher derivatives inductively in local coordinates. Applying the argument to the inverses gives a diffeomorphism in the limit. All nearby metrics are nonround. Hence each map sends $\xi$ to $\pm\xi$ and the sign eventually agrees with that of the limit. Remove the limiting isometry, acting also on the corresponding complex parameter. The remaining maps commute with the parametrized circle, approach the identity, and identify the resulting transverse structures.

For clarity, a small commuting map $F$ induces a small exponential change of orbifold coordinates even at exceptional orbits. Write $\Phi_s$ for the reference flow. At each point $p$ solve
\[
     g_p\big((\exp_p^g)^{-1}(\Phi_{s(p)}F(p)),\xi_p\big)=0
\]
for the unique small real $s(p)$. At $F=\id$ and $s=0$ the scalar derivative is one. Compactness gives a uniform choice, smooth and invariant along the orbits by uniqueness. The logarithm in this formula is horizontal and invariant. It therefore defines a small orbifold field, and its exponential downstairs is the induced map because horizontal geodesics project to quotient geodesics in the local Riemannian submersions. The correcting flow shift acts trivially transversely. Uniqueness in the gauge now identifies the two parameters up to the finite action. By contradiction with shrinking balls this gives injectivity on the finite quotient of a sufficiently small invariant closed ball.

The same isometry compactness shows that the equivalence relation on the space of normalized metrics is closed. The quotient map is open, since saturation is a union of translates. Thus the quotient is Hausdorff and first countable. A convergent sequence of classes admits representatives converging to a prescribed representative of its limit, by a decreasing countable neighborhood basis there. At the central class, Proposition~\ref{freeze} and gauge normalization then give parameters tending to zero. The lifted isotopy and \sref{inverse} show that these parameters recover the given classes. Consequently the image of the closed ball contains a neighborhood of the central class. The continuous injection from its compact quotient is a homeomorphism onto its image, proving the germ assertion.
\end{proof}

\section{The sharp dimension bound}\label{upper}
\begin{proof}[Proof of Theorem~\ref{max}]
Assume $h\ge8$. If $b=0$, \eqref{tangent} gives $h<1$. Order the remaining degrees decreasingly. We have $N(t_1-1)<1$, since for $t_1>1$ the left side is $(e_1-2)/t_1$ and $e_1<3$. Thus $b\ge2$. By \eqref{index}, $\sum t_i<2$, so $N>h+b-1\ge9$. By adjunction each $t_i$ is either below $1/3$ or above $2/3$. If $t_2<1/3$ then $Nt_i<3$ for $i\ge2$. Any two such branches have intersection $Nt_it_j\in(0,1)$, hence must meet at a quotient point. No pair can share this point with another pair among them. Thus $\binom{b-1}{2}\le3$ and
\[
 h\le N(t_1-1)+\sum_{i\ge2}(Nt_i-1)<1+6 .
\]
This is impossible.

Write $t=t_2$. At most one coefficient of $\Delta$ is below $2/3$, so $\sum t_i/2+t/6<1$ and $2/3<t<6/7$. If $C_2$ meets a quotient point then $Nt(1-t)\le3/2$, whence
\[
 h<-1+\frac32\frac{1-t/3}{t(1-t)}\le -1+\frac32\cdot\frac{35}6=\frac{31}4.
\]
The fraction is increasing on this interval. Consequently $C_2$ avoids the quotient points. Put $d=d_2$, $q=\ell-d$. We have $2<d/q<6$ and $a=d/R=A\cdot C_2$ is a positive integer satisfying $aq=2$. If $a=2$ then $d=4$, $R=2$, $\ell=5$. But at the point of order two the canonical class is Cartier, contradicting odd $\ell$. Hence $a=1$, $q=2$, $5\le d=R\le11$.

Modulo an equation $w$ for $C_2$, the section ring of $A$ is $\CC[z,t]$ in ordinary degree one by Lemma~\ref{rr} and restriction to $C_2$. Lifting and inducting on degree shows the whole ring is polynomial in $z,t,w$. Any relation could repeatedly be divided by $w$. Thus $S=\PP(1,1,d)$. By adjunction all degrees are below $d+2$. Below $d$ only lines occur, and exactly two curves have degree at least $d$, since $(1/2+2/3+3/4)d>d+2$. Let $i\le1$ count degrees $d+1$ and $e$ the lines. The lines and the degree-$(d+1)$ curves all pass through the vertex, so $i+e\le2$. Formula \eqref{tangent} with $\epsilon=(2-i-e)(d-2)/d$ gives $h=d-3+2i+e$. Positivity yields $7d/6+(i+e)/2<d+2$, hence $d+3(i+e)\le11$. It follows that $8\le h\le8-i-2e$. Equality forces $d=11$ and orders two and three.

After translating and scaling $w$ the curves are $w=0$ and $w+F_{11}=0$. Transversality means simple zeros. Equation \eqref{roots} gives the asserted cone. For any effective $D\sim_{\QQ} A/6$, a divisible multiple $kD$ has ordinary polynomial degree at most $k/6$ on each uniformizing affine chart. Hence $v(D)\le A_S(v)/6$. Indeed in successive point blowups the strict-transform multiplicity never increases, and each new coefficient is the sum of the old coefficients through the center plus that multiplicity, whereas $A_S-1$ obeys the same rule with one in place of multiplicity. The inequality descends since the quotient charts are quasi-\'etale. The reduced pair is log canonical, so
\[
 S_{A/6}(v)\le A_S(v)/6 < A_S(v)/3\le A_{S,\Delta}(v).
\]
The complete intersection construction and \eqref{val} give existence on $S^5$.

An automorphism of the marked plane lifts to the graded ring since it preserves $A$. Fixing the first equation removes translation in $w$. The remaining equivalences act on the roots by projectivities and conjugation. Stabilizers are finite. The Euler sequence on the weighted plane gives $H^1(T_{\cS})=0$ and the logarithmic tangent sequence identifies all infinitesimal deformations with normal sections modulo ambient fields. Every normal section lifts to an equation by $H^1(\OO)=0$. The connecting homomorphism is the Kodaira--Spencer map, since it takes differences of local coordinate changes moving the branches, and taking root invariants gives the same logarithmic fields. Fixing three ordered roots therefore gives a local isomorphism of smooth deformation bases. Along a small parameter ball one may identify the circle bundles smoothly by equivariant local triviality of the links, using the transverse weighted radial field. Proposition~\ref{germ} proves the claimed quotient topology. Local dimension is locally constant since a finite effective linear quotient has the dimension of its ball at every point. The configuration quotient is connected, so is a whole component.
\end{proof}

\section{Two or more branches}\label{multi}
We now exclude the metrics in Proposition~\ref{sym}. Holomorphic vector fields of the marked quotient vanish. We first determine the possible equations, without imposing stability.

\begin{prop}\label{wp}
If $b\ge2$ then $S$ is a weighted projective plane with pairwise coprime weights.
\end{prop}
\begin{proof}
Use the degree ordering of \sref{upper}. Write $d=d_2$, $q=\ell-d$. We have $d<6q$. If $C_2$ contains three quotient points, positivity of $dq$ and pairwise coprimality force orders $2,3,5$, $dq=1$, and $N=4/30$, contradicting $h\ge0$ in \eqref{tangent}. Pad the orders on $C_2$ by ones to get $r\le s$. At any point off this curve the order divides $d$, and at any point on it the degree is a unit modulo the order by the nonzero linear term. Thus, by adjunction,
\[
 m_0=R/(rs),\qquad d=am_0,\qquad aq=r+s,\qquad (a,rs)=1.
\]
The orbifold curve is $\PP(r,s)$, obtained by taking roots at at most two points of $\PP^1$. By intersection $A$ restricts to $\OO(a)$. If $V$ cuts out the curve, Lemma~\ref{rr} identifies the section ring modulo $V$ with the regraded $a$th Veronese of $\CC[u,v]$ of weights $r,s$. For $a=1$ we are done. Otherwise a monomial belongs to the Veronese precisely when its exponents are congruent modulo $a$. Lifting $u^a,v^a,uv$ gives generators $X,Z,Y$ of degrees $r,s,q$ in addition to $V$, with one relation lifting $XZ-Y^a$. Both assertions follow by reducing modulo $V$ and cancelling $V$ inductively.

Absorb terms divisible by $XV$ into $Z$, then the remaining terms involving $ZV$ into $X$ (they are linear in $Z$ since $2s\ge r+s$). This gives $XZ=g(Y,V)$. The element $X$ is prime. A splitting of its zero divisor would factor the section into positive degrees since $\Cl(S)=\ZZ A$, impossible modulo $V$ by $(a,r)=1$. Sections vanishing on that prime divide by $X$ in the section ring. Thus $g$ is irreducible and weighted binary factorization gives
\begin{equation}\label{four}
 XZ=Y^a+V^p,\qquad p=q/m_0,\qquad (a,p)=1
\end{equation}
after rescaling. If $p=1$ the ring is polynomial.

Suppose $a,p\ge2$. Then $r+s=apm_0$, $s>\max(d,q)$, $(rs,apm_0)=1$, and $rs\ge\ell$. For the last assertion use $2s>\ell$ if $r>1$ and $ap-a-p\ge1$ otherwise. In addition to the vertices of orders $r,s$, the only possible quotient point is on $X=Z=0$, a single orbit of order $m_0$ by coprimality. Another branch of degree $z$ satisfies $z<2q+2d/3<q+rs$ by the cost of the two branches when $z\ge d$, and by $d<6q$ otherwise. At either vertex it meets, transversality to $V=0$ gives $z\equiv q$ modulo the order. Meeting both true vertices forces $z=q$.

If one vertex is absent or missed, the branch meets at most two quotient points, so $z<\ell$ by adjunction. Meeting the $s$-vertex still implies $z=q$. Avoiding it forces $z=s$, since $2s>\ell$. Then $r>1$ and the $r$-vertex is met, so $r\mid s-q$ and $r\mid a-1$. But
\[
 r>(ap-a-p)m_0,\qquad ap-a-p=(a-2)+(p-2)(a-1).
\]
This forces $r=a-1,p=2,m_0=1$, contradicting $(r,ap)=1$. Thus all other branches have degree $q$ and meet the $s$-vertex, so there is just one. Its equation is $Y+XU(X,V)=0$ since $q<s$, $d\nmid q$, and $q\ne r$. Replacing $Y$ by this equation and $Z$ by $Z+((Y+XU)^a-Y^a)/X$ preserves \eqref{four}. Opposite scaling of $X,Z$ now gives a forbidden continuous symmetry. Finally in the polynomial case any common factor of two weights gives divisorial inertia on the canonical orbifold, which is impossible.
\end{proof}

\subsection{Equations on the plane}\label{shapes}
Write the weights $r\le s\le v$ and the coordinates $x,y,z$. Put $H_j=\dim\CC[x,y,z]_j$. For every branch of degree $d$ we have
\begin{equation}\label{shapetest}
 d(\ell-d)=2R-\sum_{w\nmid d}(R-R/w),\qquad
 h=1-\sum_w H_w+\sum_i(H_{d_i}-1).
\end{equation}
The first sum ranges over weights not dividing $d$. Such vertices are exactly those on the curve. At one of them the degree must be congruent to one of the two other weights and the two tangent directions must be available if two curves occur. The second formula follows by the Euler and logarithmic sequences as in \sref{upper}. In the following list equations always have their distinct root orders as labels. Degrees that are equal are listed by increasing root order.

\subsubsection{No weight one}
Here $2\le r<s<v$. Every degree $\le v$ curve is a coordinate curve after a graded change. Below $v$ use the linear term at the $v$-vertex, and at $v$ the pure $z$ term. A higher degree meeting at most one vertex would have $d<\ell$. Avoiding the largest vertex gives $d\ge rv\ge\ell$ (for $r=2$, both larger weights are odd). Meeting just that vertex gives $d=Lrs$, $L(\ell-Lrs)=v+1$. For $L=1$ this forces $(r-1)(s-1)=0$, and otherwise $v-d=(L(rs-r-s)+1)/(L-1)>0$, impossible. If exactly two vertices of weights $\alpha,\beta$ are met, the roots of the degree equation are the omitted weight $w$ and $\alpha+\beta$ with $w\mid\alpha+\beta$ in the latter case.

A curve through all three vertices has $d_1=\ell+k$ with $k>0$. Indeed the positive right side in \eqref{shapetest} would require $(2,3,5)$ and value one, impossible, and zero is excluded by coprimality. Another branch has degree below $\ell$ and misses a vertex $w$. If it is a coordinate of weight $w$, transversality gives $d_1=\alpha+\beta+j\alpha\beta$, $j\ge1$. Substitution gives $j(d_1-w)=w-1$, so $w>\max(\alpha,\beta)+k$, incompatible with a linear term at $w$. For the sum degree, transversality gives $d_1=w+j\alpha\beta$ and $j(w+k)=w-1$, again impossible.

A genuine sum degree is $v+\beta$ with $\{\beta,w\}=\{r,s\}$. In coordinates of weights $\beta,w,v$ its equation can be reduced, keeping $y$, to $xz+y^{(v+\beta)/w}$. It is tangent to $x=0$ at the largest vertex, and paired with just $y=0$ retains a torus. Paired with a degree $v$ curve it needs $v\equiv w\bmod\beta$ at the $\beta$-vertex. A second sum omitting the same weight would be tangent. Two different sums use both directions at $v$ and cannot be joined by a degree $v$ curve, since this would force $s\mid2r$. A sum with two different coordinate curves has a tangency or a triple point. Distinct coordinate degrees alone can be straightened simultaneously, leaving a torus. Only the highest coordinate degree can repeat, and two such curves already meet at both smaller vertices.

The resulting list is as follows. In the middle row the first two coordinates have weights $\beta,w$, respectively. Write $G=G_j$ for an ordinary binary form of degree $j\ge1$.
\[
\begin{array}{c|c|ll}
 &v&\multicolumn{2}{c}{\text{equations}}\\ \hline
 \mathrm{CC}&r+s+jrs&z&z+xyG(x^s,y^r)\\
 \mathrm{CD}&w+\beta(jw-1)&z&xz+yG(x^w,y^\beta)\\
 \mathrm{DE}&jrs-r-s&xz+U&yz+V
\end{array}
\]
In the last row $jr>2$ and $yU-xV=G(x^s,y^r)$. The weight formulas are the simultaneous congruences above, with $j=0$ excluded in CC by \eqref{shapetest}. Translate $z$ to straighten the first equation whenever possible. In DE, distributing the monomials between $yU$ and $-xV$ gives every solution, two choices differing by translation of $z$. Nonzero end coefficients and simple roots in $\CC^*$ are exactly the vertex and transversality conditions, as one sees by solving for $z$ on the torus. The curves are rational by projection. Graded automorphisms act on the ratio by scaling, and the remaining relative constant is removed by scaling $z$. The stabilizer is finite modulo the weighted scalar since a nonempty finite subset of $\CC^*$ has finite multiplicative stabilizer. Thus $h=j-1$ and the configuration has two fixed labels, zero and infinity.

\subsubsection{One weight one}
Write $(r,s,v)=(1,u,v)$, $u>1$ and $j=\lfloor v/u\rfloor$. All degrees are below $\ell$. Below $v$ the only curves are $x=0$ and $y-\lambda x^u=0$. Above $v$ a degree below $\ell=1+u+v$ cannot be divisible by $v$, since $2v\ge\ell$. The linear term at that vertex leaves the three high degrees C, D, E, respectively $v,v+1,v+u$, including $v$ itself. For D we need $u\mid v+1$ by \eqref{shapetest}. The ambient automorphism dimension is $j+4$ and these three degrees contribute $j+1,j+2,j+3$. Degree $u$ contributes one but is tangent to E at $v$, and cannot repeat. Thus there are at least two high degrees. Two D or two E are tangent. Both CC and CE require $v\equiv1\bmod u$ at $u$. Three high degrees would require D and either CC or CE, hence $u=2$, and cost at least $59v/30+1/2>v+3$. No degree one curve can be added, by tangency to D or a triple point. There can be $e=0,1$ extra degree $u$ curves in CC and CD only.

Write $X=x^u,Y=y$, and $F_k=F_k(X,Y)$ for a binary form. Here is the list, discarding $h<0$.
\[
\begin{array}{c|c|c|ll}
 &v&h&\multicolumn{2}{c}{\text{high equations}}\\ \hline
 \mathrm{CC}&ju+1&j-2+e&z&z+xF_j\\
 \mathrm{CD}&(j+1)u-1&j-1+e&z&xz+F_{j+1}\\
 \mathrm{CE}&ju+1&j&z&(Y-\lambda X)z+xF_{j+1}\\
 \mathrm{DE}&(j+1)u-1&j+1&xz+F_{j+1}&(Y-\lambda X)z+U_{v+u}
\end{array}
\]
Use the finite roots of $F$ in the first three rows and of $(Y-\lambda X)F_{j+1}-xU_{v+u}$ in the last. In DE the product $xU_{v+u}$ is a multiple of $X$, so matching the coefficient at infinity suffices to solve for the two forms, uniquely up to translation of $z$. In every row all roots must be distinct and finite. The extra fiber or the coefficient of $z$ in E supplies an additional marked point $\lambda$ distinct from the roots. The latter condition excludes a common fiber, and the end coefficient gives transversality or avoidance at $u$. The displayed linear terms check smoothness at $v$. On $x\ne0$ these are graphs wherever their leading coefficient does not vanish. The residual group on $Y/X$ is the affine group, and the total scalar of the eliminant can be removed. There are $h+2\ge2$ finite points, so the stabilizer is finite. Infinity is labeled, as is $\lambda$ when present.

\subsubsection{At least two weights one}
For $(1,1,v)$ with $v>1$ all degrees are $1,v,v+1$. Let $e$ count lines and $i$ count curves of degree $v+1$. Their distinct directions at the vertex require $e+i\le2$. There are at least two high degrees since their respective contributions $v+1,v+3$ and a line's contribution one must cover $v+5$. Three would cost at least $59v/30>v+2$ if $v\ge3$. At $v=2$ adding $1/2$ excludes a cubic, and three quadrics require odd orders and cost at least $2(2/3+4/5+6/7)>4$. Thus there are two high curves and $h=v-3+2i+e$. Their equations have the forms $z+F_v$ and $lz+F_{v+1}$ with $l$ linear. Elimination gives $v+i$ distinct unordered points and $i+e$ labeled points, all disjoint. If both leading coefficients are linear, they span all linear forms so the eliminant can be prescribed, with ambiguity precisely translation of $z$. The other cases follow by straightening a degree $v$ curve. Quotient by projectivities.

On $\PP^2$, with $e$ lines and $i$ conics, $h=2e+5i-8$. Five lines are too expensive. Four curves including a conic cost at least $59/30+6/7+1/2>3$. Two conics and a line cost at least $2(2/3+4/5)+1/2>3$ by oddness. Thus there are four lines, a conic and two lines, or two conics. Four lines give a projective frame. In the second case the two secants give two labeled unordered pairs on the conic. On the cross ratio the two internal switches have the same image, giving $X_{1,2}$ after conjugation. In the last case take nonsingular symmetric matrices $A_1,A_2$. Transversality means that $A_1^{-1}A_2$ has simple spectrum. Indeed tangency is an isotropic eigenvector, which exists for a repeated eigenvalue by taking a two-dimensional eigenspace or the first vector of a Jordan chain and using self-adjointness. With simple spectrum the orthogonal eigenbasis diagonalizes the pair. The three distinct nonzero eigenvalues up to common scaling and permutation give $X_{2,2}$ after conjugation. These identifications are continuous in both directions by local labeling of simple roots.

In all cases the weights are recovered by padding the singular orders with ones. Isomorphisms preserve $A$ and act through the graded ring. The equations describe connected open configuration spaces modulo the stated groups. They exhaust local deformations by the normal sequence argument at the end of \sref{upper}. In particular the map from each such quotient, including conjugation, to metric classes is open at every stable point. Each list for which all configurations are stable will give a whole component once the remaining cases are shown to be isolated.

\section{Testing the marked planes}\label{multiv}
\subsection{Two estimates for expected vanishing}
On a local smooth cover of a quotient point we use the restriction of a valuation to the original function field, retaining its scale. On normalizing a base change of a birational model, orders and log discrepancies both multiply by the ramification index since the original chart is quasi-\'etale. The filtered spaces of sections throughout are the original global spaces, even in a chart. Write $A_0=A_S(\nu)$.

\begin{lem}\label{flag}
Let $F\sim dA$ be prime, smooth in a chart of order $n$ at the center of $\nu$ and with one branch there. With $a=\nu(F)$,
\begin{equation}\label{curvebound}
 S_L(\nu)\le\frac B3\left(\frac ad+\frac{nd}R(A_0-a)\right).
\end{equation}
At a vertex of a weighted plane let the other weights be $\alpha,\beta$ and the chart coordinates $x,y$. Scale $\nu$ so $\nu(x)=p,\nu(y)=q$ are coprime positive integers. Put $b_0=A_0-p-q$. Then
\begin{equation}\label{monobound}
 S_L(\nu)\le\frac B3\left(\frac p\alpha+\frac q\beta+
                  \frac{b_0}{\max(q\alpha,p\beta)}\right),
\end{equation}
with equality for monomial valuations.
\end{lem}
\begin{proof}
We use the compatible-basis argument of Abban and Zhuang \cite[Lemma 3.1]{AZ}. For divisible $k$ take a basis of $H^0(kL)$ simultaneously adapted to the valuation and order along $F$, as in \cite[Lemma 2.18]{LXZ}. The sum of values divided by $k h^0(kL)$ tends to $S_L(\nu)$ by \cite[Corollary 3.6, Remark 3.8 and Corollary 3.9]{BJ}, applied on a model carrying the divisor after clearing denominators. Removing $jF$ on the $j$th graded piece gives independent restrictions. If a residual restriction vanishes to order $t$ in the chart, inversion of adjunction on the smooth axis gives
\begin{equation}\label{adjbound}
 \nu(f)\le ja+t(A_0-a).
\end{equation}
Indeed give the residual divisor coefficient $1/t$ when $t>0$. Its restriction has coefficient one at the point, so the pair with the axis of coefficient one is log canonical there \cite[Theorem]{Kawakita}. For $t=0$ it contributes nothing. Put $D=kB-jd\ge0$. On the normalization the total degree is $dD/R$. Thus $t\le ndD/R$ and all orders are congruent modulo $n$ by the fixed character and faithful tangent representation. Row reduction to distinct orders can only increase their sum. The dimension is at most $dD/R+1$, and the sum at most $n(dD/R)^2/2+O(k+1)$. Sum \eqref{adjbound} over $0\le j\le kB/d$ and divide by $k^3B^2/(2R)+O(k^2)$ to obtain \eqref{curvebound}.

For \eqref{monobound} the basis monomials are the lattice points
$\alpha i+\beta j\le D=kB$, $\alpha i+\beta j\equiv D\bmod n$ in the first quadrant. Their barycenter gives the first two terms exactly in the limit. Adapt a basis simultaneously to $\nu$ and the weight $(p,q)$. On the weighted blowup the center is on the open torus of the exceptional curve $E$, since $y^p/x^q$ is a unit there for $\nu$. The generic center gives the monomial case. Otherwise $\nu(E)=1$, $A_{\widehat S,E}(\nu)=b_0$ in this chart, and an initial form of weight $t$ with vanishing order $l$ at that point gives value at most $t+lb_0$ by \eqref{adjbound}. On a weight line with $m_t$ lattice points, the Laurent monomials in $y^p/x^q$ have invertible jet matrix of length $m_t$ at any torus point by the Vandermonde determinant. Thus the sum of the $l$'s is at most $m_t(m_t-1)/2$.

The chord length $w(t)$ along $(q,-p)$ in lattice units bounds $m_t-1$ even after imposing the congruence. It is piecewise linear with a single peak of height $D/\max(q\alpha,p\beta)$, allowing a one-sided peak. Its area average is $\int w^2/\int w=2D/(3\max(q\alpha,p\beta))$. The fixed-index congruence lattice has the same limiting average after division by $D$, by Riemann sums. This gives precisely the last term.
\end{proof}

\subsection{The finite tests}\label{planechecks}
Every curve of degree $d$ has expected order $B/(3d)$ by direct integration. Thus require
\begin{equation}\label{primitive}
 B<3r,\qquad Bm_i<3d_i .
\end{equation}
The coordinate of smallest weight proves necessity even if branched. These inequalities suffice for curve centers.

At the vertex of weight $v>1$, use graded changes of the smaller coordinates to align the linear terms. A low component is an axis. A high component of order $m$ through this vertex has form
\[
 xU+c y^p,\qquad U(0)\ne0,\quad c\ne0,\quad p\beta=v+\alpha,\quad p>1.
\]
This follows from the equations of \sref{shapes}, taking $y-\lambda x^u$ as coordinate when necessary. The pure power is forced by irreducibility. With $n$ the order of the other component through the vertex, or one if absent, require
\begin{equation}\label{kink}
 \frac B3(p/\alpha+1/\beta)<p/m+1/n .
\end{equation}
Test both directions if necessary. On $\PP^2$ apply the same test to each conic against each other branch with $p=2$, $\alpha=\beta=1$, using tangent lines at their intersection.

These tests are necessary by monomial equality, and sufficient there. Indeed for weights $(a,b)$ the branch values are $\min(a,pb)$ and either $b$ or $\min(b,qa)$, with coefficient zero for an absent branch. Their difference from the linear expected value in the discrepancy test is piecewise linear with rays checked by \eqref{primitive} and \eqref{kink}. At most one leading term can cancel. It then has a simple torus zero, so its extra value is at most $b_0$ in the proof of Lemma~\ref{flag}. The discrepancy gains at least $b_0/m$, whereas the expected value gains at most $Bb_0/(3p\beta)$, sufficient by \eqref{primitive}. Without cancellation use $B<3r$. For a single conic the test with absent second branch is weaker than at an intersection.

For $v>1$ let $m,n$ be the two high orders. At their common points on special fibers require
\begin{equation}\label{cross}
 \frac B3(1/f+1/v)<1/m+1/n .
\end{equation}
For $r>1$ use $f=r$ in CC, $f=w$ in CD and no test in DE. For $r=1<s$ use $f=1$ in CC and CE only. For $r=s=1$ use $f=1$ throughout. At a smaller vertex this is the ordinary blowup test by \eqref{monobound}. In the last case move a common point to a smaller vertex by translation and a linear change. We use the following two additional bounds for sufficiency.
\begin{equation}\label{extra}
 B\max(m,n)<3v,\qquad
 \tfrac B3(1/(rs)+1/v)<1/m+1/n .
\end{equation}

To see this, project away from the largest vertex. A fiber closure has degree $f=rs$ when both small coordinates are nonzero, with equation $x^s-cy^r$, and otherwise is a coordinate of degree $f=r$ or $s$. The local order times $f$ is at most $rs$. With $a$ the value of the fiber, \eqref{curvebound} gives
$S_L\le (B/3)(a/f+(A_0-a)/v)$. High curves are graphs wherever present, with value at most $A_0-a$. For at most one graph use \eqref{primitive} on the fiber and \eqref{extra} on the graph. For two graphs the fiber is unbranched and their values sum to at most $A_0$. With $c=1/m+1/n$, $m_*=\max(m,n)$, this gives the lower bound
\[
 A_{S,\Delta}\ge
 \begin{cases}
 (A_0-2a)/m_*+ca & 2a\le A_0,\\
 2a-A_0+c(A_0-a)&2a\ge A_0 .
 \end{cases}
\]
Check the endpoints $a=0,A_0/2,A_0$. The middle test is \eqref{cross} or the second of \eqref{extra}. The special fibers with two graphs and $f<rs$ are exactly those read off above by setting $x$ or $y$ equal to zero in the normal forms, retaining the stronger test if both occur. This proves the assertion. In particular $B\max_i m_i<3r$ suffices everywhere by \eqref{curvebound} with a coordinate at the vertex and the fiber elsewhere, since the reduced pair is log canonical.

\section{Enumeration of the marked planes}\label{multiend}
\begin{table}[ht]
\caption{The seven series with at least two branches. The entries of each ordered pair of indices correspond to the displayed degrees in that order.}\label{tails}
\centering\small
\begin{tabular}{ccccc}
\toprule
$h$&Weights&Degrees&Orders&Restrictions\\\midrule
4&$1,u,6u+1$&$v,v$&$2,3$&$u\ge1$\\
3&$1,u,3u+1$&$v,4u+1$&$3,2$&$u\ge1$\\
2&$1,u,2u+1$&$v,3u+1$&$2,3$&$u\ge1$\\
1&$1,u,u+1$&$v,2u+1$&$m,2$&$u\ge1,\ \max(2,u)\le m<4v$\\
0&$1,u,2u+1$&$v,v$&$2,m$&$u\ge2,\ 2u\le m<4v$\\
0&$1,u,2u-1$&$v,2u$&$2,m$&$u\ge2,\ 2u-1\le m<8u$\\
0&$5,s,6s+5$&$v,v$&$2,3$&$s>5,\ (5,s)=1$\\\bottomrule
\end{tabular}
\end{table}
In Table~\ref{tails}, $v$ is the last weight. Require $(m,2v)=1$ in rows four and five and $(m,2u)=1$ in row six.

\begin{prop}\label{multicount}
The stable marked planes are precisely Table~\ref{tails} together with the finite list \file{planes.csv} in the supplement. The latter has multiplicities
\[
\begin{array}{c|rrrrrrrrr}
 h&0&1&2&3&4&5&6&7&8\\ \hline
 \text{number}&585&136&43&17&4&6&2&1&1 .
\end{array}
\]
Stability is constant over the indicated configuration spaces.
\end{prop}
\begin{proof}
Here are precise finite instructions, including the treatment of unbounded orders. We have $v<6(r+s)$ from the two high costs. If $r\ge2$ then $v\ge jrs-r-s$, so $jr<14$. Use $2\le r\le13$ and all admissible $j$. For $r=1<s$ take $1\le j\le8$, and for $r=s=1$ take $v\le11$ including the ordinary plane. Including choices of extra fibers and discarding $h<0$ gives $204$ patterns. In each variable pattern the weights and degrees are affine functions of $s\ge r+1$. In every pattern $D=\sum d_i-\ell>0$ by substitution.

Assign the orders in strictly increasing order, trying each remaining degree once and choosing the first of any repeated degree. With $P$ the product already assigned, keep the integral affine function
\[
 a=P\left(D-\sum_{\rm assigned}d_i/m_i\right).
\]
Initially $P=1$. For the next order $m$ on degree $d$ replace $(a,P)$ by $(ma-Pd,mP)$. Require coprimality to $P$ and $d$. If $E$ is the sum of the remaining degrees including $d$, then
\begin{equation}\label{rec}
 m<PE/a\quad(a>0),\qquad m<2Pd/(-a)\quad(a<0).
\end{equation}
These follow from $B>0$ and $Bm<3d$ respectively. Zero is excluded by reducing modulo any assigned order and initially by positivity of $D$.

For clarity, the exact rules used for interval arithmetic are the following.
\begin{enumerate}
\item At a fixed argument, use \eqref{rec}, the coprimalities, and at a leaf test $0<-a<3rP$, \eqref{primitive}, \eqref{kink}, \eqref{cross}. Record failures of \eqref{extra} separately.
\item For $a=As+C$, $A\ne0$, handle the initial interval $s\le\lfloor|C|/|A|\rfloor$ pointwise. On the rest bound each next order by the floor of the larger of the first value and the limiting value of the corresponding ratio in \eqref{rec}. These ratios are monotone or constant. Defer coprimality with the variable degree except for common factors of both coefficients. At a leaf it suffices to test $s\le(3rP+|C|)/|A|$.
\item On an unbounded interval with $A=0$, discard $C=0$ and leaves failing $0<-C<3rP$. Record every other node, without truncating the interval.
\end{enumerate}
The following intermediate counts permit the calculation to be checked without using the output file as input. The constant nodes in step 3, in the order of Table~\ref{tails}, are
\[
 (2,3;-5),\ (3,2;-5),\ (2,3;-5),\
 (*,2;-1),\ (2,*;-1),\ (2,*;-1),\ (2,3;-25).
\]
Here the third entry is $C$, and $*$ means unassigned. The starting middle weights are two except in the last row where the start is six. There are $971$ finite leaves after the curve and coprimality tests, $801$ after the vertex tests, and no failures of \eqref{extra} among these. Their counts in increasing $h$ are
$(585,139,44,18,5,6,2,1,1)$. The first three rows at $u=1$ and the fourth at $u=1$, $m=3,5,7$, account for the six entries removed. These finite calculations use just addition, multiplication, division with remainder and comparisons. They are implemented in \file{planes.cjs}.

The first three series have $B=5/6$ and the last $B=25/6$, so $B\max m_i<3r$. For rows four and five, $B=1/2+v/m$. The curve and special intersection tests give $m<4v$ and $m>2v(v-2)/(2v-1)$, equivalently the listed endpoints with the order restrictions. Conversely $B\le11/6$ and \eqref{primitive}, \eqref{cross}, \eqref{extra} hold. In row four \eqref{kink} reduces to
$B(3u+1)<3u((2u+1)/2+1)$, true since $18u^2-6u-11>0$.
In row six $B=1/2+2u/m$ and the tests give $m<8u$ and $m>8u(u-1)/(4u-1)$, hence $m\ge2u-1$. Conversely $B\le11/6$. The vertex is settled by \eqref{kink}. Off it, points on the degree $2u$ branch are smooth since the branch misses the $u$-vertex. Use that branch as flag. The two coefficients required in \eqref{curvebound} are strictly bounded by $1/m,1/2$, since $Bm<6u$ and $4B<3v$. Off this branch use the fiber estimate with $B<3$, $2B<3v$. This last argument avoids assuming the auxiliary test on the whole series.
\end{proof}

Each marked plane in the enumeration gives a smooth link by \eqref{roots}. The equations form a complete intersection, being monic in successive new variables. Thus \sref{inverse} gives the sphere. This proves line two of Theorem~\ref{classification}.

\section{A single branch and its compactification}\label{single}
Let $C=dA$ have order $m$. Formula \eqref{tangent} implies $d\ge\ell$. Equality would give three pairwise coprime orders with reciprocal sum one, impossible by reduction modulo one of them. Hence $C$ contains three quotient points and
\begin{equation}\label{oneeq}
 d=\ell+k,\quad k>0,\quad kd=R-\sum R/n_i,\quad
 (d,R)=1,\quad I=d-mk>0,\quad(d,m)=1 .
\end{equation}
Here $n_i$ are the orders on $C$. We have $0\le h\le\ell k/R<1$, so these metrics are isolated. Conversely a marked surface satisfying the above assumptions has finite automorphism group. Indeed a logarithmic vector field restricts to zero on the orbifold curve by $\deg K_C=kd/R>0$ and belongs to $H^0(\Omega^1_{\cS}(-kA))=0$ by Kodaira--Nakano. Automorphisms preserving a polarization form an algebraic group of finite type.

\subsection{Which graph to use}
Write $[b_1,\ldots,b_t]=b_1-1/[b_2,\ldots,b_t]$, with entries at least two, also denoting the chain of the corresponding negative self-intersections. Superscripts on an entry inside a chain indicate repetition. Order each arm outwards. At a point on the branch normalize the tangent weight to one and write the normal weight as $b_i$, $a_i=n_i-b_i$. The minimal resolution of the pair has arms $n_i/b_i$ and
\[
 \widehat C^2=d^2/R-\sum b_i/n_i=H_0-3 .
\]
Here $H_0\ge2$, since $H^1(\OO_C(C))=0$ by the restriction sequence and its coarse degree is $\widehat C^2$.

The affine cone of the normal polarization on $C$ has arms $n_i/a_i$ and central weight $-H_0$. Indeed resolve the total space of the negative normal bundle, subtracting $\sum a_i/n_i$ from $-d^2/R$. This cone has a rational homology disc smoothing. To see it, take the section algebra of $C$ on $S$ and its degree-one element $f$ cutting out $C$. Restriction identifies the quotient by $f$ with the full section algebra of the normal polarization by Lemma~\ref{rr}. The morphism defined by $f$ is flat by torsion freeness. Its fiber at one is $S\sm C$, smooth and rationally acyclic by the sequence of the pair and duality. This global fiber has the homotopy type of the local Milnor fiber. In a homogeneous embedding take $\rho=\sum|x_i|^{2D/w_i}$ for a common multiple $D$ of the weights. The weighted Euler field is transverse to every positive level on the central cone. Away from the vertex the central fiber is smooth and flatness gives a submersion there. Compactness and positive rescaling thus give transversality at every sufficiently large level on $f=1$, where properness gives a product end.

The central curve is rational with three arms. All weights are at most $-2$, so this is the minimal good resolution of a small Seifert singularity. We use the implication $(1)\Rightarrow(3)$ in the three-arm theorem of Bhupal and Stipsicz \cite[Theorem 1.4 and Figure 1]{BS}. We give the conversion explicitly, since interchanging the two graphs would change the answer. Their graphs (h), (i), (j) have orders containing respectively $(4,4),(6,3),(2,6)$. We write the remaining three families as follows. Compare also the Seifert data in \cite[Table 1]{PS}.
\begin{enumerate}
\item W, $H_0=4$, graph (a). The smoothing arms are $[2^{b-2},a+1]$ and its two cyclic translates for $a,b,c\ge2$.
\item N, $H_0=3$, graphs (b), (c). The smoothing arms are
\[
 [a+1],\quad [2^{c-2},b+2],\quad
 \begin{cases}[2^{b-2},3,2^{a-2},c+1]&a\ge2,\\
 [2^{b-2},c+2]&a=1,\end{cases}\qquad b,c\ge2 .
\]
\item M, $H_0=2$. Here we give the \emph{resolution} arms
\[
 [2^{a-1}],\quad [2^{b-1}],\quad [u,a-1,b,2^u],\qquad
 a\ge3,\ b\ge2,\ u\ge2 .
\]
Replacing each $n/c$ by $n/(n-c)$ gives (d), (e), (f), (g) for $(a\ge4,b=2)$, $(a=3,b\ge3)$, $(3,2)$, $(a\ge4,b\ge3)$ respectively. This follows by starting with $[2^u]=(u+1)/u$ and adjoining one entry at a time.
\end{enumerate}
The graph determines $d$ by the positive square root and hence $k,\ell$. The orbifold curve, a three-point root stack, is unique, and its Picard group maps isomorphically by degree to $(1/R)\ZZ$ by the coprime orders. In particular $A_C=A|_C$ is determined by the graph. Writing $F$ for the degree-$d$ equation we obtain the invariant restriction algebra
\begin{equation}\label{restrict}
 \bigoplus_{j\ge0} H^0(S,jA)/(F)
 \ \simeq\ \bigoplus_{j\ge0}H^0(C,jA_C),
\end{equation}
where the quotient on the left is taken after forming the algebra.

\subsection{The two complete intersection constructions}
For W put
\[
 (\alpha,\beta,\gamma)=(a(b-1)+1,b(c-1)+1,c(a-1)+1).
\]
Take these weights pairwise coprime. The model is
\[
 S=\PP(\alpha,\beta,\gamma),\qquad
 C=(xy^a+yz^b+zx^c=0),\qquad d=abc+1 .
\]
At the $x$-vertex the normal weight relative to $y$ is $\gamma/\beta\equiv a\bmod\alpha$, giving $\alpha/(\alpha-a)=[2^{b-2},a+1]$. The other checks are cyclic. Smoothness on the torus follows from invertibility of the exponent matrix, and at the vertices from the linear terms. Positivity of intersections gives irreducibility. Adjunction gives genus zero and the self-intersection formula gives $\widehat C^2=1$.

For N put
\[
\begin{gathered}
 l=a+1,\quad X=lc,\quad Z=lb,\quad H=bc-b+c,\quad K=abc+b-c,\\
 D=lbc=H+K,\qquad d=a(b+1)c+b,\qquad \ell=X+Z .
\end{gathered}
\]
Use coordinates $(x,z,y,w)$ in this order and take
\[
 S=(x^b+z^c=yw)\subset\PP(X,Z,H,K),\qquad C=(xw=y^a z)|_S .
\]
The orders $l,H,K$ must be pairwise coprime, implying $(b,c)=1$. All pairs of weights except $X,Z$ are coprime. The affine ring is factorial since $y$ is prime and localization at $y$ is a Laurent polynomial ring. Its punctured spectrum is smooth with trivial Picard group and constant units, so equivariant line bundles are the characters of the grading. Thus $\Cl(S)=\ZZ A$, $A^2=D/(XZHK)=1/(lHK)$ and adjunction gives the stated $\ell$.

The nontrivial inertia is at the $y,w$ vertices and at the single orbit $y=w=0$. In the first two charts the curve equations reduce to
\[
 x^{b+1}+xz^c-z=0,\qquad x-(x^b+z^c)^az=0.
\]
In the first chart a zero with $xz\ne0$ and vanishing $z$-derivative has $x^b=(c-1)z^c$, precluding vanishing of the other derivative. The only points with $y=0$ are the second vertex and the third orbit, smooth on the cover by the displayed equation and the coordinates $y,w$ at the orbit. Relative normal weights at these three points in order are $b+1,ac+1,-1$ modulo $H,K,l$, respectively. Computing the complementary fractions gives exactly the N arms above, $\widehat C^2=0$, and genus zero by adjunction. Both constructions give complete intersections after taking the root.

To prove uniqueness, lift generators of the right side of \eqref{restrict} and add $F$. Reducing modulo $F$ and dividing the remainder by $F$ proves generation in each degree. The same induction lifts a generating set of relations, since $F$ is regular. For W the sole relation is $xy^a+yz^b+zx^c=\lambda F$. For N we have $D<2d$ and $D-d=H-X\ne0$. If positive it is below $H,K$ because $K-(H-X)=(a-1)bc+2b+(a-1)c>0$. It is not divisible by $l$, so no monomial has that weight. The two relations must therefore be $x^b+z^c=yw$, $xw-y^az=\lambda F$. In either case $\lambda=0$ would give a singular $F$-axis in the punctured spectrum of the $A$-ring, contrary to faithfulness of the local characters. Eliminating $F$ recovers the marked surface.

\subsection{A contraction lemma}\label{contract}
We give the precise base point freeness argument used below. On a smooth projective rational surface $Y$ suppose disjoint strings of rational curves $E_j$ with self-intersections $-b_j\le-2$ span a negative lattice of corank one. Write $Q=-(E_i E_j)$ and $Q\gamma=(b_i-2)_i$. Tridiagonal inversion gives $0\le\gamma_j<1$ (apply $Q$ to the all-ones vector and compare at the ends). Suppose a big nef rational divisor $P$ has exactly the strings as null curves and $-K_Y-\sum\gamma_jE_j\equiv cP$, $c>0$. Write $P\sim_{\QQ}H'+G$ with $H'$ ample and $G\ge0$. For small positive rational $\delta$, the pair with boundary $\sum\gamma_jE_j+\delta G$ is klt and for divisible $t>0$
\[
 tP-(K_Y+\sum\gamma_jE_j+\delta G)
       \equiv(t+c-\delta)P+\delta H'
\]
is ample. Base point freeness \cite[Theorem 1.20]{Fu} followed by Stein factorization contracts precisely the strings, birationally since $P^2>0$. Each contracted point is a cyclic quotient point. Indeed the link of a linear string is obtained by gluing two solid tori along their boundary, the intervening pieces being thickened tori. Its fundamental group is cyclic and has order $\det Q_{\rm string}$ by the boundary homology sequence. The finite universal cover of the punctured germ extends uniquely to a finite normal analytic cover by \cite[Proposition 3.13 and its proof]{GKP}. There is just one point over the puncture, since the cover stays connected over smaller punctured conical neighborhoods. The link upstairs is simply connected, so the covering surface is smooth by Mumford's criterion \cite[theorem in the introduction]{Mum}. The deck transformations extend by uniqueness. Linearizing the cyclic action gives the required chart. We use the Hirzebruch--Jung coordinates of \cite[Theorem 3.2]{Reid}. A smooth curve meeting the end of a chain transversely at a single smooth point gives a smooth axis on the quotient chart. In order $n$ and relative weight $c_0$, end coordinates are $x^n,y/x^{c_0}$, so the branch has form $y=x^{c_0}\phi(x^n)$. We use the analogous formula from the opposite end with inverse weight.

\subsection{The four-line construction}\label{fourline}
For M write
\[
 z=b(u+1)-u,\quad c=(a-1)z-(u+1),\quad n=uc-z,\quad R=abn .
\]
The last arm has fraction $n/c$. Require pairwise coprimality of $a,b,n$. Direct expansion gives
\begin{align*}
 \ell&=ab,\qquad d=(a-1)b(u+1)-au=c+1,\qquad k=(ab-a-b)u-b,\\
 d^2&=-R+(a-1)bn+(b-1)an+cab,\qquad kd=R-R/a-R/b-R/n .
\end{align*}
Start with four lines $C_0,L_1,L_2,L_3$ in general position. Blow up $C_0\cap L_2$ successively $a$ times towards $L_2$, $C_0\cap L_3$ $b$ times towards $L_3$, and $L_1\cap L_3$ $u+1$ times towards $L_1$. After the initial blowup take the intersection of the last exceptional curve with the indicated line. Omit the three final exceptional curves $F_1,F_2,F_3$ from the total transform. What remains is the M graph with center $\widehat C^2=-1$ and line transforms of squares $-u,-(a-1),-b$. The omitted curves join the ends of the two short arms to $L_2,L_3$, and the far end of the long arm to $L_1$, respectively.

Project $\widehat C$ orthogonally away from the arms to obtain $P$. Its coefficients added along the arms are positive by inversion, $P^2=d^2/R$, and the graph spans the rational Picard group. Hence $P$ is nef with precisely these null curves. Intersecting with the center and the arms gives the contraction lemma with $c$ there equal to $\ell/d$. The arms are primitive since their saturation index divides $d$ (the full graph has determinant of absolute value $d^2$), its square divides $R$, and $(d,R)=1$ by \eqref{oneeq}. Thus the stated degrees are integral degrees in the primitive class group. The images of the three omitted curves and of a general line have degrees
\begin{equation}\label{omit}
 f_1=b(u+1),\qquad f_2=au,\qquad f_3=ab,\qquad f_0=ab(u+1).
\end{equation}
Indeed $f_0=d+f_1+f_2=af_1=bf_2+f_3=(u+1)f_3$.

The complement of the graph receives a surjection on fundamental groups from the complement of the four lines. The latter is abelian. In affine coordinates delete $x=0,y=0,x+y=1$, then temporarily also $x=1$. In coordinates $x,y/(1-x)$ this is a product of two twice-punctured planes. Filling back $x=1$ identifies a generator of the first group with the product of the two generators of the second up to conjugacy and inversion. The product is central in the second group, so both groups become abelian. The complement group is thus abelian. Primitivity gives $H_1(S_{\reg},\ZZ)=0$ by the lattice exact sequence. Alternatively Theorem~\ref{criterion} below gives simple connectivity independently of the branched classification. We may thus apply the meridian computation in \sref{inverse}. Hence the root gives a sphere.

\begin{lem}\label{Mrigid}
An admissible M graph determines the marked surface up to isomorphism.
\end{lem}
\begin{proof}
Compare any realization with the four-line model. The least residues of $f_i A_C$ in tangent-normalized coordinates at the three stack points are the rows
\[
 \begin{pmatrix}1&0&z\\0&1&u+1\\0&0&d\end{pmatrix}.
\]
Indeed $(u+1)d=n+az$, $ud=n+b(u+1)$ and $u+1<z<c<d<n$ by the formulas and coprimality. Degree modulo one determines all three residues. Each row has coarse degree zero. For the first two rows put $(\alpha,e)=(a,z),(b,u+1)$ respectively. A nonzero restriction of $(f_i-td)A$ for $t\ge1$ would have order at least $e-tc+n$ at the last point, yet $n$ times its degree is
\[
 e-tc+n\{1/\alpha-t(1-1/a-1/b)\}<e-tc+n.
\]
For the third row $f_3<d$. Thus each $f_i$ has exactly one section up to scaling. The entire Hilbert function is common to both models by \eqref{restrict}, and these degrees cannot split into two positive effective degrees because their unique representatives on the four-line model are prime.

The full graph lattice has cyclic discriminant group. At every prime dividing $d$ the arms split off unimodularly leaving rank one. Hence there is a unique subgroup of order $d$ in the discriminant group, so both unimodular Picard lattices are the same overlattice. Adjunction also identifies the canonical classes. Transport the classes of $F_i$ to $J_i$. They have $J_i^2=K_YJ_i=-1$ and pair positively with the anticanonical pullback. Riemann--Roch makes them effective and their images are prime by the preceding paragraph. If $J_i=D_i+B_i$ with $B_i$ a nonzero effective arm part, then $D_i^2=-1-2J_iB_i+B_i^2<-1$ since $J_i$ pairs nonnegatively with the arms. But $-K_YD_i>0$ by the pullback formula, contradicting adjunction. The $J_i$ are therefore disjoint smooth exceptional curves of the first kind. Their two contacts are with nonadjacent vertices and avoid all nodes by intersection numbers. Blowing down first these curves and then the successive new exceptional curves recovers four lines in general position on the smooth rational surface of rank one. Such an ordered projective frame is unique. Reversing the process proves the lemma.
\end{proof}

\section{Stability and enumeration with one branch}\label{oneend}
Here $B=I/m=d/m-k$. All parameters must satisfy \eqref{oneeq}, the indicated lower bounds and pairwise coprimality of the three local orders.

\subsection{The W and N tests}
For W the exact conditions are
\begin{equation}\label{wtest}
 I<3m\min(\alpha,\beta,\gamma),\qquad
 I(tY+Z)<3YZ(m+t)
\end{equation}
for $(t,Y,Z)=(a,\beta,\gamma),(b,\gamma,\alpha),(c,\alpha,\beta)$. The first inequality tests the coordinates. Off $C$ it suffices by the unmarked estimates of \sref{planechecks}. At smooth points of $C$ use \eqref{curvebound} with $C$, since $d^2/R<4$ by the graph and $B<d/m$. At the $x$-vertex the equation is $z(1+yz^{b-1})+y^a=0$. The monomial breakpoint $(1,a)$ gives the second inequality. For a cancellation, the simple torus root argument of \sref{planechecks} needs only $I<3\max(a\beta,\gamma)$, true since $a\beta=d-\alpha>d/2$. Rotate the indices to conclude.

For N put $v=b+1$, $w_0=ac+1$. The tests are
\begin{equation}\label{ntest}
\begin{aligned}
 I&<3m\min(X,Z,H,K),\\
 I(K+aH)&<3(m+a)HK,\\
 I(bZ+vK)&<3(m+v)KZ,\\
 I(w_0H+cX)&<3(m+w_0)XH,\\
 I(D+K)&<3(mc+b)Kl,\\
 I(D+H)&<3(mb+c)Hl .
\end{aligned}
\end{equation}
The four coordinate curves are prime by their equations, and none of smaller degree exists. The branch itself satisfies $I<3d$. At ordinary points on $C$ use $d^2/R<3$. Elsewhere on the smooth locus take a coordinate curve if available (its possible singularities there with two vanishing coordinates are excluded by the equations), and otherwise take $z^c-\lambda x^b=0$ through the point. Here $\lambda\ne0,-1$. This is prime and smooth on the torus by coprimality and elimination of $w$. In these flag tests the degree is at most $D$, and $BD/R=Bbc/(HK)<3$ since $\max(H,K)\ge D/2\ge bc$.

At the orbit $y=w=0$ take $x=1$. A degree-$T$ basis has monomials $x^i z^j y^h w^k$ with $j<c$. Given $h,k$ there is at most one pair $i,j$, and outside a fixed-width boundary strip the sole requirements are
$hH+kK\le T$, $hH+kK\equiv T\bmod l$. Since $z$ is a unit, the initial monomials have distinct exponent pairs. Hence the triangle argument of Lemma~\ref{flag} applies with effective weights $H,K$. The breakpoint $(1,a)$ for $w=y^az$ gives the second test. Cancellation needs $I<3\max(aH,K)$, automatic from $d=K+X$ and $2K-X=(2ab-a-3)c+2b>0$.

At $y=1$ use the two disjoint parts of the standard basis obtained by eliminating $yw$:
\[
 \{x^iz^jy^k:iX+jZ+kH=T,\ k\ge0\},\quad
 \{x^iz^jw^k:iX+jZ+kK=T,\ k\ge1\}.
\]
For $\nu(x)=p,\nu(z)=q$ put $\eta=A_0-p-q$ as in Lemma~\ref{flag}. When $bp<cq$, the second part has leading exponents $(i',j)=(i+bk,j)$. The two parts give exactly the points
\[
 (K/b)i'+Zj\le T,\qquad Xi'+Zj\equiv T\bmod H.
\]
For $Xi'+Zj>T$ recover $k=(Xi'+Zj-T)/H$ and the triangle condition gives $i'\ge bk$. For $bp>cq$ use $z^c$ instead. Thus the right side of \eqref{monobound} applies with weights $(K/b,Z)$ and $(X,K/c)$ respectively. The formulas agree on the dividing ray for monomial valuations.

On the ray $(p,q)=(c,b)$ each layer comes from just one part and $k$ is fixed there, since the layer fixes $Xi'+Zj$. In the second part remove the common factor $(x^b+z^c)^k$ before the Vandermonde estimate. It has a single torus root of multiplicity $k$, so adds at most $k\eta$ per section. The second part has asymptotic fraction $H/D$ by the two Hilbert leading coefficients $1/(2XZH)$ and $1/(2XZK)$. The average $k$ there is $T/(3K)+o(T)$. Thus the total coefficient of $\eta$ is at most
\[
 \frac B3\left(\frac1D+\frac H{DK}\right)=\frac B{3K}<1 .
\]
The branch has monomial value $\min(vp,q)$ and no cancellation on this dividing ray. The rays $(1,v),(c,b)$ give the third and fifth tests. At the former the simple root correction requires $I<3\max(vK/b,Z)$, implied by $3K>d$. Elsewhere the first test suffices for residual terms.

At $w=1$ interchange $H,K$ in the basis argument. The branch $x-(x^b+z^c)^az$ has monomial value $\min(p,w_0q)$, still with no cancellation on the dividing ray. The rays $(w_0,1),(c,b)$ give the fourth and sixth tests. Use $B/(3H)<1$ on the dividing ray and $w_0H/c>aH=d-Z>d/3$ at the other breakpoint. Each ray used gives a positive multiple of a divisorial valuation downstairs. Piecewise linearity and the coordinate tests now prove necessity and sufficiency.

\subsection{The nine series}
In W identify cyclic permutations by taking the lexicographically least triple. The arms encode the three directed edges of its cycle, including repetitions. In N the arm with two entries greater than two determines the parameters if $a\ge2$, and when $a=1$ interchange $b,c$ if needed so that $b\le c$. In the first N row of Table~\ref{wnlist} the opposite order is allowed to display a uniform formula.
\begin{table}[ht]
\caption{Unbounded W and N parameters. The last parameter after the semicolon is the root order.}\label{wnlist}
\centering\small
\begin{tabular}{cl}
\toprule
Model&Range\\\midrule
$\mathrm W(2,b,c;2)$&$b\ge2,\ 3\le c\le2b,\ b\le2c+1,\ (2b-1,c+1)=1$\\
$\mathrm W(2,2,t;4)$&$t\ge3,\ t\not\equiv2\bmod3$\\
$\mathrm W(2,3,t;3)$&$t\ge3,\ t\not\equiv4\bmod5$\\
$\mathrm W(2,t,3;3)$&$t\ge4$\\
$\mathrm W(3,4,t;2)$&$t\ge4,\ t\not\equiv2\bmod5$\\
$\mathrm W(3,t,4;2)$&$t\ge5$\\
$\mathrm N(a,b,2;2)$&$a\ge1,\ b\ge3$ odd, $(a+1,b+2)=1,\ b\le4a+5$,\\
&$a\le b+1$ or $(a,b)=(5,3),(7,5)$\\
$\mathrm N(1,2,t;3)$&$t\ge3$ odd\\
$\mathrm N(1,3,t;2)$&$t\ge4,\ 3\nmid t$\\\bottomrule
\end{tabular}
\end{table}

\begin{prop}
Besides Table~\ref{wnlist}, there are exactly $93$ W and $63$ N entries, given in \file{single.csv}.
\end{prop}
\begin{proof}
For W, $k=(a-1)(b-1)(c-1)-1$. The ratio $k/d$ is strictly increasing in each argument by cross multiplication. Sort the arguments as $s\le t\le u$, keeping both cyclic orders. Comparison with $(2,2,3)$ and $(5,5,5)$ gives $m\le12$, $s\le4$. For $s=m=2$ write the actual cycle as $(2,b,c)$ with $c\ge3$. Then $I=2b+2c+1$. In \eqref{wtest} the first cyclic margin (right minus left) is concave quadratic in $b$, taking values $14c^2-11c-7$, $3(2c^2-5c-1)$, $-2c^2-11c-7$ at $2,2c+1,2c+2$. The second is concave quadratic in $c$ with values $12b^2-4b-17,4b^2-5,-9$ at $3,2b,2b+1$. The third has nonnegative coefficients in $b-2,c-3$ and constant $71$. The coordinate margins $10b-2c-7,6bc-8b-2c+5,-2b+4c+5$ are positive throughout this range. This gives the first row.

Otherwise $t\le7$ by comparison with $(3,8,8)$ or $(2,7,7)$ for $m\ge3$ when $s=2$. Write
\[
 I=A'u+B',\quad A'=st-m(s-1)(t-1),\quad B'=1+m((s-1)(t-1)+1).
\]
For $A'<0$ use $u\le(B'-1)/(-A')$, and for $A'>0$ use
$u\le(3m\max(s(t-1)+1,t(s-1)+1)-B'-1)/A'$. The latter follows by the coordinate test on the constant weight. The zero slopes $(s,t,m)$ are $(2,2,4),(2,3,3),(3,4,2)$, giving rows two to six. Substitution gives $I=9,10,10,15,15$ and the stated coprimalities. For a direct sign check, in each row expand the three cyclic margins as polynomials in $t-t_{\min}$, using the displayed lower endpoint. All coefficients are nonnegative and the constant terms positive, as are the coordinate margins.

For N, $k=abc-ab-c$. The same monotonicity and the first positive values at $(1,2,3),(1,3,2),(2,2,2)$ give $m\le10$. For $c=m=2$ we have $I=2a+b+4$, and $b$ is odd. The fourth margin of \eqref{ntest} is concave quadratic in $b$, with values $32a^2+34a+27,9(2a+3),-16a^2-22a+19$ at $3,4a+5,4a+7$. The sixth is concave quadratic in $a$ with values
\[
 7b^2+4b+12,\quad3(b+2)^2,\quad-b^2+4b+20,\quad-5b^2-12b+28
\]
at $1,b+1,b+2,b+3$. The other three noncoordinate margins have nonnegative coefficients in $a-1,b-3$ with constants $207,342,123$. The coordinate margins are $10a-b+8,6ab-2a+5b-4,-2a+5b+8,12ab-2a+5b-16$. This proves the first N row including its two exceptional endpoints.

For $a=1$ remove the preceding $c=m=2$ family in both orders, then put $b\le c$. Now $I\le-bc+3b+3c$, whence $b\le5$ and $c<3b/(b-3)\le12$ for $b\ge4$. For $b=2,m\ge4$ positivity gives $c\le9$, and for $b=3,m\ge3$ it gives $c\le5$. The two remaining unbounded cases are the last two rows, with $I=8,9$. Substituting $t=3+x,4+x$ respectively gives nonnegative coefficients with positive constants in all margins of \eqref{ntest}. These coefficient checks can also be done using forward differences through degree three.

For $a\ge2$ the remaining $c=2$ case has $m\ge3$, hence $(1-a)b+2a+6>0$ and $b\le9$. For $c\ge3$ comparison with $(a,c,m)=(2,3,2)$ gives $b\le11$. If $a=b=2$, parity gives $m\ge3$, whence $14-3c>0$. Otherwise
\[
 c<\frac{(1+2a)b}{a(b-1)-2}\le14.
\]
Thus use $2\le b\le11$, $2\le c\le13$, $I=A'a+B'$ with $A'=mb+c-(m-1)bc$, $B'=b+mc$. Zero slope contradicts $(b,c)=1$. Use $0<I<3mH$ to bound $a$. Testing the integer boxes just described by \eqref{oneeq}, \eqref{wtest}, \eqref{ntest} and removing series and duplicates gives, for $m=2,\ldots,12$, respectively
\[
 \mathrm W:(43,25,7,6,4,2,2,1,1,1,1),\qquad
 \mathrm N:(40,11,5,2,1,1,1,1,1,0,0).
\]
The loops are given in \file{single.py}. The exact polynomial comparisons for the nine unbounded cases can also be checked with \file{bounds.py}.
\end{proof}

\subsection{The M list and a two-branch estimate}
Since $k<ab$, $u<(ab+b)/(ab-a-b)\le8$. For $u\ge2$ this implies $(a-3)(b-2)<6$, and for $u\ge3$ also $(a-2)(2b-3)<6$. If $u=2$ with $a=3$ or $b=2$, then $d$ is even, so $m\ge3$ and $(a-2)(3b-4)<8$. Thus it suffices to try $3\le a\le8$, $2\le b\le7$, $2\le u\le7$. Keeping the coprime orders and \eqref{oneeq} leaves
\[
\begin{array}{c|rrrrrrrrr}
 a&3&3&3&4&4&4&5&7&8\\
 b&2&2&4&3&5&7&2&2&3\\
 u&3&7&3&2&2&2&3&3&2\\
 n&13&61&53&29&59&89&43&73&85\\
 m&2\text{--}6&2&2&2&2&2&2&2&2
\end{array}
\]
All thirteen are stable. Indeed $I\le5$, $B\le5/2$. This settles curve centers. Away from $C$ take a flag from \eqref{omit} through the point, using a general line missing all centers when off the $F_i$. Its degree lies in $[1,R]$. On $C$ away from the $n$-point use $C$ itself, since $Bd\max(a,b)<3R$ in every column.

For the last point let $J\sim fA$ be a prime having two invariant transverse smooth branches there, of values $a_1,a_2$. Put $c_i=A_0-a_i$ and $H_*=c_1c_2/(c_1+c_2)$. We claim
\[
 S_L(\nu)\le\frac B3\left(\frac{a_1+a_2}f+\frac{nf}R H_*\right).
\]
Use the order filtration along the \emph{whole} prime. At level $j$ in degree $k'L$ the residual restrictions are independent on its normalization, of degree $d_j=f(k'B-jf)/R$. The extra value is at most $\min(t_1c_1,t_2c_2)$ by inversion of adjunction on both branches. The number with this minimum at least $s$ is at most $(1+d_j-s/(nH_*))_+$ by imposing both vanishing orders $\lceil s/c_i\rceil$ before coarse pushdown. Integration gives at most $nH_*(1+d_j)^2/2$ for the sum. Add $j(a_1+a_2)(1+d_j)$ and sum as in Lemma~\ref{flag}.

Take $J$ the image of $F_3$. The two end coordinates in \sref{contract} give transverse invariant branches since $c,c^{-1}\bmod n$ are both greater than one. We have $f=ab\ge6$, $nf=R$, and $H_*\le A_0/2-(a_1+a_2)/4$. Therefore $S_L\le BA_0/6<A_0/m\le A_{S,\Delta}$. The graphs have distinct order triples. This finishes line three of Theorem~\ref{classification}.

\section{Two tests for unbranched quotients}\label{unbranched}

For a metric with no branch and no continuous symmetry beyond its Reeb circle, \eqref{tangent} gives $0\le h=1-N-\epsilon<1$. Thus $h=0$, so $\chi(T_{\cS})=0$. In this section $S$ is a rank-one log del Pezzo surface with cyclic quotient singularities and primitive exceptional lattice, without boundary. Write $n_*=\max(\{1\}\cup\{r_P\})$. We will need both directions of the following result. In particular the topology of the circle bundle in the converse cannot be inferred from the determinant alone without an argument about nonabelian covers.

\begin{thm}\label{criterion}
The smooth locus of $S$ is simply connected. Suppose further that
$H^0(T_{\cS})=0$ and $\chi(T_{\cS})=0$. Then $S$ is K-stable if and only if
\begin{equation}\label{nine}
                        N n_*<9 .
\end{equation}
\end{thm}

\subsection{Perfect covers}
On the minimal resolution let $H$ be the unimodular intersection lattice and $\Lambda$ the exceptional lattice. By \cite[Corollary 1.6]{KeMc} the smooth locus of a log del Pezzo surface is rationally connected. The connecting curves lift to the resolution, which is then a smooth rationally connected projective surface, hence rational by Castelnuovo's criterion. Indeed rational connectedness gives irregularity zero, and uniruledness gives vanishing of the second plurigenus. Remove the interiors of disjoint plumbing neighborhoods of the strings. The complement has the homotopy type of $S_{\reg}$. Each neighborhood retracts onto a tree of spheres. By excision and Poincar\'e--Lefschetz duality the support maps in degree two are the inclusion $\Lambda\to H$ in cohomology and the intersection map $H\to\Lambda^\vee$ in homology. Hence
\[
 H^2(S_{\reg},\ZZ)=H/\Lambda,\qquad
 H_1(S_{\reg},\ZZ)=\operatorname{coker}(H\to\Lambda^\vee)=0 ,
\]
the last equality by primitivity and unimodularity. Restriction to the links is the induced surjection $H/\Lambda\to\Lambda^\vee/\Lambda$. In particular the local cyclic orders are pairwise coprime and the class group calculations of \sref{surface} apply.

 For the klt Fano pair $(S,0)$, Braun's theorem \cite[Theorem 2]{Bra} gives finiteness of the topological fundamental group $\pi_1(S_{\reg})$. If nontrivial, it has a nonabelian simple quotient $G$. Extend the corresponding finite cover to a normal cover $X\to S$ by \cite[Proposition 3.13]{GKP}. Since $S$ is projective, the finite analytic algebra and its multiplication algebraize by GAGA. This is quasi-\'etale, locally given by inclusion of cyclic groups, so $X$ is again log del Pezzo and rational. The faithful deck action embeds $G$ in the plane Cremona group. By the plane classification of Dolgachev and Iskovskikh as recorded in \cite[Theorem 1.1]{Pro}, $G$ is $A_5,A_6$ or $\mathrm{PSL}_2(7)$.

Every element fixes a point. Lift to the minimal resolution and use the holomorphic Lefschetz number of the structure sheaf, which is one. Stabilizers are cyclic and their orders on distinct exceptional orbits are coprime, since they divide distinct local orders downstairs. For each prime $l$ dividing $|G|$, all subgroups of order $l$ must thus occur in stabilizers on the same orbit. Those stabilizers are conjugate and each contains a unique subgroup of that order. This excludes $A_6$ by the two cycle types of order three.

Write $G=\mathrm{PSL}_2(p)$, $p=5,7$. The nonidentity element orders are respectively $2,3,5$ and $2,3,4,7$, by the two maximal tori and the unipotent subgroup. All involutions are conjugate, with centralizer of order $4,8$, respectively. Indeed their determinant-one lifts have trace zero, and the determinant on the general linear centralizer is surjective by the norm map in the nonsplit case. The projective centralizer comes from the torus normalizer. The unique even stabilizer has order $h=2,4$, respectively, since elements of order four must also fix points. An involution $t$ has precisely $|C_G(t)|/h=2$ fixed points since a cyclic even stabilizer contains just one involution. Write $hw$ for the order of the corresponding point of $S$. The two points have identical type of order $w$ on $X$, and identical type of order $2w$ on $X/\langle t\rangle$, by the local cyclic description.

If $w$ is even, the map to $G$ lifts to $\mathrm{SL}_2(p)$. Indeed the obstruction in $H^2(\pi_1(S_{\reg}),\FF_2)$ injects into $H^2(S_{\reg},\FF_2)$ by the universal covering spectral sequence. This last group has dimension one and restricts injectively to the link of the even point. Integrally the restriction onto its discriminant group is surjective and $H^3(S_{\reg},\ZZ)$ is torsion free by the support sequence, being a subgroup of the free group on the strings. In fact the reduction of the integral generator restricts to the nonzero reduction of a generator of $\ZZ/(hw)$. On this link the monodromy homomorphism from $\ZZ/(hw)$ lifts, since any lift of the image of its generator has order dividing $2h\mid hw$. The obstruction to lifting the global map is the pullback of the central extension class. Its image on the link is zero by naturality, whence it vanishes globally. The lift is onto since $\mathrm{SL}_2(p)$ has just one involution and the extension cannot split. Apply the fixed point argument to the new cover and to the negative of a nontrivial unipotent. Its order is $2p$ so it fixes a point over the even point, but its image has order $p$ and cannot belong to the stabilizer of order $h$.

For a point of order $w$ with minimal string $[b_1,\ldots,b_k]$ (entries denote negatives of self-intersections), put
\[
 Q=-\big(E_iE_j\big),\qquad Q\gamma=(b_i-2)_i,\qquad
 D_w=k-\gamma^{\mathsf t}Q\gamma .
\]
The type as well as the order is understood, and $D_1=0$. Write $Z=X/\langle t\rangle$. Both surfaces are rational log del Pezzo surfaces by the same quasi-\'etale argument. On a rational resolution, each string adds $k$ to the Euler number and subtracts $\gamma^{\mathsf t}Q\gamma$ from the canonical square. Thus $12=e(X)+K_X^2+\sum D_w$ and similarly for $Z$. Now $2K_Z^2=K_X^2$ and $2e(Z)-e(X)=2$. Away from the two fixed points the correction terms cancel in twice the formula for $Z$ minus that for $X$. This gives $12=2+2(2D_{2w}-D_w)$, or
\[
                        5=2D_{2w}-D_w .
\]
It remains to treat odd $w$. Both local canonical indices are odd, since the second is $2w/\gcd(2w,1+a)$ with $a$ odd. The pullback of an index multiple of the canonical divisor is integral, so both correction terms lie in $\ZZ_{(2)}$. Modulo two, $Q$ at the first point is nonsingular and $\gamma$ is its characteristic vector. Its square equals $k$ modulo two, by splitting off unit vectors until the remaining form is alternating. Hence $D_w$ is even in $\ZZ_{(2)}$, contradicting $2D_{2w}-D_w=5$. This proves simple connectivity.

\subsection{Two consequences of Riemann--Roch}
Let $s$ denote the number of noncanonical points. A point of type $\frac1r(1,a)$ is canonical precisely when $a=r-1$. In the notation of Lemma~\ref{rr}, the numerator for $-K_{\cS}-\OO$ in the local calculation is $xy-1$, where $x=\zeta,y=\zeta^a$. The difference from the tangent numerator after division by the denominator is $xy$. Summing the characters and applying vanishing gives
\begin{equation}\label{ant}
 h^0(-K_S)=1+N+\sum_{\text{noncanonical }P}\left(1-\frac{a+a'+2}{r}\right)
           =2+\chi(T_{\cS})-s .
\end{equation}
In particular $s\le2$ if $\chi=0$. If $s=0$, then $N=1$ and $R\mid\ell$, hence $R=1$, impossible on the smooth rank-one rational surface.

For any rational rank-one cyclic quotient del Pezzo surface $V$, if $G$ is a prime curve smooth on the canonical orbifold and $-K_V-G$ is ample, adjunction gives a rational coarse curve. The same normal bundle subtraction gives
\begin{equation}\label{vec}
 \chi(T_{\mathcal V}(-\log G))=(-K_V)(-K_V-G)+\eps>0 ,
\end{equation}
where $\eps$ is a sum of nonnegative terms as in Lemma~\ref{rr}. By duality the second cohomology is dual to the sections of $\Omega^1_{\mathcal V}(\log G)\otimes K_{\mathcal V}$. In the residue sequence the outer terms have no sections, by negative Kodaira--Nakano vanishing for $\Omega^1_{\mathcal V}\otimes K_{\mathcal V}$ and by negative degree for $K_{\mathcal V}|_G$. For the vanishing theorem take a root of a Fubini--Study metric for a very ample multiple of $-K_V$. At each isolated quotient point add a small invariant cutoff squared norm to its local potential. On the transition annulus the unperturbed curvature is positive definite. This produces a positive orbifold metric, to which the integrated Bochner identity applies in finite charts with weights inverse to their orders. The same vanishing and Euler characteristic calculation apply if $K_V+G\equiv0$, the coarse curve is rational and $-K_V$ ample. In that case the Euler characteristic equals $\eps$ and strict positivity requires $\eps>0$. In the ample case of \eqref{vec} there is always a nonzero vector field tangent to $G$. Such fields agree with infinitesimal automorphisms downstairs by extension from the smooth locus on the finite charts. Thus in the second part of Theorem~\ref{criterion} a prime of degree $d<\ell$ cannot be smooth on $\cS$.

\subsection{Expected vanishing on a rank-one surface}
Let $v$ be a prime divisor centered at a point. On a smooth model $\pi:Y\to S$ with exceptional matrix $-Q$ containing $E_v$, put
\[
 W=(Q^{-1})_{vv},\quad F=W^{-1}\sum_i(Q^{-1})_{iv}E_i,\quad
 P=\pi^*(-K_S),\quad \tau=\sup_{C\sim dA}\ell v(C)/d ,
\]
where $C$ runs over primes. Then $F_v=1$, $FE_i=-\delta_{iv}/W$. For effective $D$, the divisor $\bar D=\pi^*D-v(D)F$ is effective. Its exceptional coefficients away from $v$ solve the orthogonality equations with an inverse matrix having nonnegative entries. Indeed one can write the corresponding principal matrix as $cI-U$ with $U$ nonnegative of spectral radius less than $c$. Also $\bar C\bar D\ge0$ for distinct primes, by replacing one factor by its strict transform.

Put $r_C=\ell v(C)/d_C$ for $C\sim d_C A$. For $t\ge0$ rational and $m$ sufficiently divisible, the sections for $m(P-tE_v)$ correspond to divisors $D_m\in|-mK_S|$ with $v(D_m)\ge mt$ (up to scalar for nonzero sections). For such a divisor
\[
 \pi^*D_m-mtF=\bar D_m+(v(D_m)-mt)F\ge0.
\]
The converse follows by taking the $E_v$ coefficient. Thus $\vol(P-tE_v)=\vol(P-tF)$, also for real $t$ by continuity. The ratios $v(D_m)/m$ are convex combinations of the $r_C$. Conversely $P-r_C F\sim_{\QQ}(\ell/d_C)\bar C$ is effective up to rational equivalence. Every smaller nonnegative parameter gives a big class by interpolation with $P$. These two observations identify the big threshold with $\tau$. It is finite by intersecting with an ample class and it is at least $\sqrt{NW}$ since $P-tF$ has positive square and positive intersection with the big nef divisor $P$ below that value.

For distinct primes, and with $\widetilde C$ the strict transform, we have
\[
 \bar C\bar D=\frac{d_Cd_D}{R}\left(1-\frac{r_Cr_D}{NW}\right)\ge0,
 \qquad
 (P-tF)\widetilde C=\frac{d_C}{\ell}\left(N-\frac{t r_C}{W}\right).
\]
Intersections with exceptional curves are nonnegative for $t\ge0$. Thus $P-tF$ is nef for $0\le t\le\mu=NW/\tau$. If $\tau>\sqrt{NW}$, at most one $r_C$ can exceed $\sqrt{NW}$, hence such a prime exists and attains $\tau$. With $d=d_C$ the Zariski decomposition of $P-tF$ for $\mu\le t\le\tau$ is given up to real linear equivalence by
\[
 P-tF\sim_{\RR}\frac{\tau-t}{\tau-\mu}(P-\mu F)
       +\frac{t-\mu}{\tau-\mu}\frac{\ell}{d}\bar C .
\]
Indeed $P-\mu F$ is perpendicular both to the strict transform and to all $E_i$ with $i\ne v$. Replacing the strict transform by $\bar C$ in their combined matrix splits off $\bar C^2=(d/\ell)^2(N-\tau^2/W)<0$, proving negative definiteness on the support of the second term. The volume is $N-t^2/W$ on the first interval and
$(N-\mu^2/W)(\tau-t)^2/(\tau-\mu)^2$ on the second. When $\mu=\tau$ only the first interval occurs. Integrating and dividing by $N$, or integrating the square of the remaining ample multiple in the curve case, gives
\begin{equation}\label{tau}
 S_{-K_S}(v)=(\tau+NW/\tau)/3,\qquad S_{-K_S}(C)=\ell/(3d).
\end{equation}

At a center of order $n$ (possibly one), writing $A_v=A_S(v)$, we claim
\begin{equation}\label{diag}
                         4W\le n A_v^2 .
\end{equation}
Take a smooth toric subdivision containing the diagonal, also when $n=1$, working locally at the center. In order from $(1,0)$ to $(0,1)$ write its rays $(p_i,q_i)/n$, with consecutive numerator determinants $n$. Then $A_i=(p_i+q_i)/n$, $W_{ij}=(Q^{-1})_{ij}=q_i p_j/n$ for $i\le j$, by the ray recurrence. In fact for a fixed column $j$ the proposed column vanishes at the two boundary rays and satisfies the homogeneous recurrence off $j$. At $j$ the residual is $(q_{j+1}p_j-q_jp_{j+1})/n=1$. Thus $nA_i\ge2$, $D_i=nA_i^2-4W_{ii}\ge0$ and on adjacent exceptional rays
\[
 D_{ij}=nA_iA_j-4W_{ij}=2+(p_i-q_i)(p_j-q_j)/n\ge2 .
\]
Here the adjacent rays lie on the same side of the diagonal or one is the diagonal. At a free point on $E_i$ the new data are
\[
 A'=A_i+1,\quad W'=W_{ii}+1,\quad
 D'=D_i+2nA_i+n-4\ge0,\quad D_{i,'}=D_i+nA_i\ge2 .
\] A corner blowup gives $A'=A_i+A_j$, $W'=1+W_{ii}+2W_{ij}+W_{jj}$ and $D_{i,'}=D_i+D_{ij}$, and similarly on the other side. Indeed in the basis of total transforms and the new exceptional curve the latter is orthogonal with square $-1$. The new coefficient functional is the sum of the coefficient functionals at the center plus the new coordinate, and the old functionals are unchanged. They preserve all three inequalities, since the new diagonal defect in the second case is $D_i+D_j+2D_{ij}-4$. Any divisor over the point appears after point blowups of the chosen resolution, by taking a common smooth resolution and factoring the birational morphism of smooth surfaces. Unrelated exceptional strings do not affect this block of the inverse matrix. This proves the claim without assuming that the valuation is monomial. For the diagonal over a point of maximal order equality holds, so
\[
        S_{-K_S}(v)/A_v\ \ge\ 2\sqrt{NW}/(3A_v)=\sqrt{Nn_*}/3 .
\]
This proves the strict necessity of \eqref{nine}, including its endpoint.

\subsection{An equivariant extraction}
Suppose \eqref{nine} holds but \eqref{val} fails. If the center is a point, put $B_v=NW/A_v^2$ and $y=\tau/A_v$. By \eqref{diag}, $B_v\le Nn_*/4<9/4$, while \eqref{tau} gives $y+B_v/y\ge3$. As $y\ge\sqrt{B_v}$ we are on the increasing branch, so
\[
        y\ge (3+\sqrt{9-4B_v})/2>3/2>\sqrt{B_v}.
\]
Choose the prime attaining $\tau$. If the center is a curve, take the curve itself, for which $\ell/d\ge3$. Let $\lambda=1/\lct(S;C)$ for the chosen prime $C\sim dA$. It is the maximum of the reciprocal thresholds of the reduced pullbacks in uniformizing charts, including the value one at the generic point. Indeed these maps are unramified in codimension one and both orders and log discrepancies multiply by the ramification index on extensions of divisorial valuations. The maximum is attained by log resolution. In the point case $\lambda\ge v(C)/A_v$ and $\ell v(C)/d=\tau$. Thus in either case
\begin{equation}\label{large}
                   \ell\lambda/d\ge(3+\sqrt{9-Nn_*})/2>3/2 .
\end{equation}
If $\lambda>1$ a chart attaining it must have singular curve. If $\lambda=1$ then $d<\ell$, so \eqref{vec} and $H^0(T_{\cS})=0$ force a singular chart curve, which also attains the maximum. In the rest of the proof the point and the extracted valuation may differ from those of the original test.

We give details of the plane calculation because the equivariance and the location of the intersection with the exceptional curve will both be used. Choose a semi-invariant local equation $f$ in diagonal coordinates. Such an equation is obtained by projecting a generator of the invariant principal ideal to the character of its one-dimensional fiber at the origin. We claim there are equivariant coordinates and coprime weights $(p,q)$ such that
\[
 \lambda=w/(p+q),\qquad w=\min_{x^i y^j\in\operatorname{supp}f}(pi+qj),
\]
and the transform meets the open torus of the exceptional curve or, for ordinary weights, meets both axis ends. In fact the weight computes the threshold as soon as every intersection multiplicity with the exceptional curve in its smooth charts is at most $w/(p+q)$. At coefficient $(p+q)/w$ the exceptional coefficient in the log pullback is one, so this follows by inversion of adjunction \cite[Theorem]{Kawakita} on the smooth uniformizing charts. Here we first work above the smooth plane, before dividing the weighted blowup by the original cyclic group. The two charts of the weighted blowup are uniformized by cyclic maps unramified in codimension one, so log canonicity descends. The later quotient by the original group can ramify along the exceptional curve, and will be accounted for separately.

Start with the ordinary blowup at multiplicity $m\ge2$. If all tangent multiplicities are at most $m/2$, we are done. Otherwise the unique heavier direction is invariant. Make it $y=0$ and increase $s$ from one in
\[
 w(s)=\min(i+sj),\qquad R(s)=w(s)/(1+s).
\]
Initially $R$ increases. Stop at the first break where the least initial $j$ is at most $R$. On a linear segment the sign of $R'(s)$ is the sign of $j-R(s)$. The first break with this property exists, since $R$ has risen strictly above $m/2\ge1$ and the eventual least $j$ is at most one by reducedness. Only finitely many changes occur for a fixed equation, as the active nonnegative integral slope strictly drops at every break. The greatest initial $j$ at the break is at least $R$, so the least initial $i$ is at most $R$ too. For $s=q/p$ these minima are the two end multiplicities, as follows on substituting $x=u^p,y=u^qz$ and in the opposite chart. On the open torus write the face, after its monomial factor, as a polynomial in $y^p/x^q$. Its degree is at most $w/(pq)$ by the step $(q,-p)$. The chart parameter maps to this coordinate by a power, unramified away from the ends. Thus a root of multiplicity $k$ satisfies $pqk\le w$. This suffices if $p\ge2$ since then $pq\ge p+q$. If $p=1$ there is at most one root heavier than $R$, as $2q>q+1$. Its coordinate $y/x^q=a_0$ is fixed, and $y\mapsto y-a_0x^q$ is equivariant, since invariance of $a_0\ne0$ equates the two characters. The old lower faces are unchanged below $q$ and the new least initial $j$ at $q$ is $k>R$. Continue from there.

An infinite succession would have strictly increasing integral exponents $q$ and define a formal graph $y=\phi(x)$. Substitution in the original $f$ and $f_y$ gives orders at least $w$ and $w-q$ at each step. Both tend to infinity since $R$ stays bounded below by a constant greater than one. Thus $f(x,\phi(x))=f_y(x,\phi(x))=0$ formally, giving the repeated factor $(y-\phi(x))^2$, impossible for a reduced convergent plane curve. At a terminal break the face has at least two terms. After removing its monomial factor, its polynomial on the open torus has positive degree and nonzero constant term and hence a nonzero root. For the initial ordinary blowup in the balanced case, if no tangent lies off the axes, both axes occur. This proves both assertions of the claim.

In the final coordinates write the type as $\frac1n(1,a)$, taking $n=1$ at a smooth center. On the quotient take the normalized blowup of $(x^{nq},y^{np})$. This is algebraic and projective since the ideal has finite colength and the analytic and algebraic finite jets agree. It inserts just the primitive ray $(p,q)/e$, $e=\gcd(n,ap-q)$, in $\ZZ^2+\ZZ(1,a)/n$. Denote the extraction by $Y_1\to S$, the divisor by $E$ and the transform by $C'$. Write
\[
 A_0=(p+q)/e,\quad v=w/e,\quad W=npq/e^2,\quad
 x=\ell v/(dA_0),\quad B_E=NW/A_0^2.
\]
Indeed $e$ is the largest divisor of $n$ for which $(p,q)/e$ belongs to the quotient lattice, and is the ramification index along the ray. The linear canonical support function has value $A_0$ there, while the order of $C$ is $v$. Upstairs the exceptional square is $-1/(pq)$ and the pullback of $E$ is $e$ times the upstairs exceptional curve. The projection formula gives $-1/E^2=W$. In particular $B_E=Nnpq/(p+q)^2\le Nn_*/4$. The old threshold formula uses a smooth model, but $W$ agrees with its value there since the pullback of $E$ is the unique divisor supported over the point with coefficient one at $E$ and orthogonal to the other exceptional curves. We have $v/A_0=\lambda\ge1$ and $x=\ell\lambda/d>3/2$, so $x^2>B_E$. Using $K_{Y_1}+E=\pi^*K_S+A_0E$ and $C'=\pi^*C-vE$, where $\pi:Y_1\to S$, gives
\begin{align}
 (C')^2&=d^2/R-v^2/W<0,\label{negative}\\
 (K_{Y_1}+E+C')C'&=d(d-\ell)/R+v(A_0-v)/W<0.\label{strict}
\end{align}
For $u=d/\ell\ge1$ divide the second expression by $Nu$. The result $u-1+x(1-xu)/B_E$ is negative at one and decreasing. For $u<1$ the sign is immediate.

\subsection{Contraction and the smooth image case}
Normalize $C'$ on the canonical orbifold. If the coarse genus is $g$, and $s_i,c_i,I_i$ are the stabilizer, conductor exponent and intersection order with $E$ on each branch of a smooth chart, adjunction gives
\[
 (K_{Y_1}+E+C')C'=2g-2+
            \sum_i(1-1/s_i+(c_i+I_i)/s_i).
\]
The sum uses one representative for each orbit of local branches. Indeed, in a smooth chart the dualizing differential $\dd x/f_y$ in coordinates with $x$ finite on the reduced plane curve has pole divisor on the normalization equal to the conductor divisor. Equivalently, finite duality identifies the direct image of the dualizing sheaf of the normalization with the conductor times the dualizing sheaf of the curve. The conductor and intersection divisors on a branch are counted with weight $1/s_i$, whereas passage from the coarse normalization to its orbifold contributes $1-1/s_i$. The branch stabilizer acts faithfully on its parameter since the chart is free away from its origin. At a singular curve point each branch has positive conductor exponent, since a zero exponent would split off a normal factor in the local ring.

Each intersection branch contributes at least one. The two ends of the exceptional curve are distinct even after dividing by the original cyclic group, so meeting both contradicts \eqref{strict}. There must therefore be a meeting on the open torus. This is a smooth part of the toric surface, where $s_i=1$. Strict negativity forces $g=0$, just one such point, $I_i=1$ and $c_i=0$. Another singularity of the chart curve would contribute at least one, and two more stack points would contribute at least one in total. Thus the chart curve is smooth and there is at most one further orbifold point of order $q_0$ (put $q_0=1$ if absent). As $C'E=v/W$, this proves
\begin{equation}\label{trans}
                         C'E=1,\qquad v=W .
\end{equation}

The extraction has relative Picard number one since its sole exceptional divisor is $\QQ$-Cartier and the base is $\QQ$-factorial. Thus $\rho(Y_1)=2$. The negative curve spans an extremal ray, supported by $H-(HC'/(C')^2)C'$ for $H$ ample. It is negative for the klt pair with boundary $(1-\eta)(E+C')$ for small $\eta>0$. Indeed on the canonical charts the reduced boundary now has simple normal crossings, and negativity persists by \eqref{strict}. Contract it by \cite[Theorem 3.2(3)]{Fuj} to $Q_0\in T$ and let $G$ be the image of $E$. Resolving the point of order $q_0$ attaches a string at the opposite end of the transform of $C'$. The resulting negative string has determinant
\[
                           J=-q_0(C')^2
\]
by the Schur complement. Initially only the transform of $C'$ can be a $(-1)$-curve. If present it is the end next to the transform of $G$ and its contraction can expose only the next end. Each step preserves the determinant and the transverse end intersection. A nonempty minimal string has determinant at least two. Thus $Q_0$ is smooth for $J=1$ and cyclic of order $J$ otherwise, and $G$ is smooth in the canonical charts by \sref{contract}. For the attachment used here one may straighten the smooth invariant branch equivariantly, by taking an eigenfunction equation as one coordinate and a complementary eigenparameter as the other. Then its strict transform meets the end once and transversely. The surface $T$ is rational of rank one. Pushing down the relation $C'\equiv(d/\ell)P-vE$ gives
$-(K_T+G)\equiv(x-1)A_0G$, ample since $x>1$. Here $P$ in the relation denotes the pullback of $-K_S$ to $Y_1$. In fact $f_*P\equiv(\ell v/d)G$ for the contraction $f:Y_1\to T$. Formula \eqref{vec} supplies infinitely many automorphisms of $(T,G)$.

If $J>1$ the connected automorphism group of $(T,G)$ fixes the isolated point $Q_0$. It lifts to the minimal resolution and fixes its graph. Every subsequent center over $Q_0$ is the intersection of the current transform of $G$ and the current end of the nonempty string. Hence the action lifts to the common resolution and preserves the two exceptional sets to be contracted to $Y_1$ and $S$. It descends because the maps have connected fibers and normal targets, and is faithful on the common open set. This contradicts finiteness of $\Aut(S)$, which is linear algebraic by the anticanonical polarization and has zero Lie algebra.

If $J=1$ the first center is no longer distinguished. Instead every reverse blowup is at a smooth point of the current transform of $G$, so for $f:Y_1\to T$ we have
\begin{equation}\label{crep}
 K_{Y_1}+E=f^*(K_T+G),\qquad \ell d/R=A_0v/W,\qquad x=B_E .
\end{equation}
Indeed each reverse point blowup adds the exceptional curve to the canonical divisor and subtracts it from the strict transform of the smooth boundary. Push this identity down through the resolution of $Y_1$. Intersecting with $C'$ gives $\ell d/R=A_0v/W$, hence $x=B_E$.

Write $\mathcal G$ for $G$ on the canonical stack of $T$. Its coarse curve is rational with at most two stack points inherited from the ends of $E$. A nonzero projective vector field vanishing at those points lifts to $\mathcal G$, as seen in the parameter $z\mapsto z^m$. Thus $-K_{\mathcal G}$ has a section. Put $L_T=-K_T-G$, ample since $x>1$. On the stack, adjunction identifies $L_T|_{\mathcal G}$ with $-K_{\mathcal G}$, and $H^1(L_T-G)=H^1(K_T+2L_T)=0$ by Kodaira vanishing. We obtain a nonzero section of $L_T$. As $Q_0$ is smooth this section pulls back across $f$, giving an effective representative of $-K_{Y_1}-E$ by \eqref{crep}. Its pushforward shows $h^0(-K_S)>0$.

By \eqref{ant} there is exactly one noncanonical point, of type $\frac1n(1,a)$. If $P_0$ is the product of the other orders, then
\[
 P_0\mid\ell,\qquad P_0\le t=Nn=\ell^2/P_0=a+a'+2-n<n .
\]
Thus $n=n_*$ and $t$ is an integer at most eight. By \eqref{large}, \eqref{diag} and \eqref{crep},
\[
 2\le(3+\sqrt{9-t})/2\le x=B_E\le t/4\le2 .
\]
Hence $t=8$. Equality in $B_E\le Nn_*/4$ forces the center to have order $n$ and $p=q=1$. Writing $\ell=P_0b$ gives $P_0b^2=8$, so $P_0=2$ or $8$ and $n$ is odd by coprimality. Both $a,a'$ are one modulo $e$, and $e\mid4$ by the formula for $t$. Thus $e=1$, $A_0=2$, $W=n$. Equations \eqref{negative}, \eqref{trans} and \eqref{crep} imply
$-1/q_0=4/N-n=-n/2$, impossible since $n>8$. This proves Theorem~\ref{criterion}.

\section{One noncanonical singularity}\label{unone}

Continue under the hypotheses of Theorem~\ref{criterion} with \eqref{nine}. Write $\rho_i$ for the canonical orders, $P_0=\prod\rho_i$, $k_c=\sum(\rho_i-1)$, $n/a=[b_1,\ldots,b_l]$ for the noncanonical string, and $f=\ell/P_0$. We proved
\begin{equation}\label{tf}
 t=Nn=P_0f^2=a+a'+2-n<n,\qquad t\le8,\quad f\le2.
\end{equation}
Another useful form of Riemann--Roch, valid with any number of strings, is
\begin{equation}\label{balance}
                   \chi(T_{\cS})=8+\sum_{\text{all entries}}(b_j-3).
\end{equation}
Indeed, if $\epsilon$ is the sum of the two end vectors, counting a single end twice, then on an $r/s$ string $\gamma=\mathbf1-Q^{-1}\epsilon$ and
$\gamma^{\mathsf t}Q\gamma=\sum(b_j-2)-2+(s+s'+2)/r$.
Use Noether's formula in Lemma~\ref{rr}. In particular $l+k_c\ge9$ and $k_c\le P_0-1\le7$, so $l\ge2$.

\begin{lem}\label{cycle}
The unique anticanonical divisor on the minimal resolution $Y$ is a reduced normal crossing cycle consisting of the noncanonical string and a single $(-1)$-curve joining its ends. It misses the canonical strings.
\end{lem}
\begin{proof}
By \eqref{ant} the unique divisor $D_S$ lifts to $D_Y=\pi^*D_S+\sum\gamma_i E_i$. This is integral since $D_S+K_S$ is principal. Pushforward is inverse on the linear systems. Every noncanonical exceptional coefficient is positive. For a component $C\sim eA$ of $D_S$ let $L$ be its transform. Since $e\le\ell<n$, $C$ passes through the noncanonical point. We have $L^2\le e^2/R\le N<1$ and $-K_Y L>0$. Adjunction makes $L$ a smooth rational curve of square zero or $-1$. Square zero contradicts uniqueness by Riemann--Roch, since $K_Y-L$ is negative against $\pi^*(-K_S)$.

For $e<\ell$ the chart curve at the noncanonical point is singular. Otherwise the correction to the square there is $a/n$ or $a'/n$, each at least $t/n=N$ since $a,a'\le n-2$. The total correction is $1+e^2/R$, leaving less than one at the canonical points. On an $A_{\rho-1}$ string the correction is $u^{\mathsf t}Q^{-1}u$ for the vector of intersections. The diagonal entries are $j(\rho-j)/\rho$, the off-diagonal entries positive. Less than one allows only a single transverse end intersection or none. Thus $C$ would be smooth in all charts, contrary to \eqref{vec}. Two different components are now impossible since
$4\le n C_1C_2=e_1e_2/P_0\le t/4\le2$.
Write $D_S=mC$.

Let $u$ be the intersections of $L$ with the noncanonical string, $z_i=1+v_i$ its coefficients in $D_Y$, and $B$ the sum of the canonical square corrections for $L$. Intersecting with $L$ and with the string gives
\begin{equation}\label{mult}
 z^{\mathsf t}u=1+m-mB,\qquad Qv=mu-\epsilon.
\end{equation}
The first right side is at most three. If no canonical string meets $L$, then $P_0\mid e$ so $m\le f$. Two strings would give $B\ge1/2+2/3>1$, impossible. For one of order $\rho$, $P_0/\rho\mid e$, hence $m\le f\rho$ and $1+m-mB\le1+m/\rho$.

Suppose $m\ge2$. Every positive $u_i$ forces $v_i\ge1$ by the second equation. Thus $u$ is a single unit vector at $j$, and $z_j=2$ or $3$. Set $v_0=v_{l+1}=-1$. The recurrence $b_i v_i=v_{i-1}+v_{i+1}+m\delta_{ij}$ gives strictly increasing values from either end towards $j$, hence $l\le2v_j+1$. For $z_j=3$ one needs $f=2$, so $k_c\le1$ and $l\le5$, impossible. For $z_j=2$ we have $l\le3$, $k_c\ge6$, a single canonical order $P_0=7$ or $8$, and $f=1$. Thus $m=P_0$ and $b_j\ge P_0-1$. The noncanonical sum in \eqref{balance} is at least $P_0-6$, whereas it must be $P_0-9$.

Now $m=1$. A single unit intersection would require $l=1$ when $v_j=0$, or $b_j\le1$ when $v_j=1$, by the same recurrence. An entry $u_i\ge2$ forces $z_i\ge2$, impossible. Hence two distinct entries are one and have $v_i=0$. Equation \eqref{mult} places them at the ends and gives $v=0$, $B=0$. A triple intersection could occur only for $l=2$, which forces $P_0=t=8$ and $b_1+b_2=5$ by \eqref{balance}, giving $n=5$. This proves the lemma.
\end{proof}

\subsection{The eight starting cycles}
A corner blowup includes the new exceptional curve in the cycle. Both the absolute determinant $t$ and the sum $\sum(d_i-3)=k_c-10$ of the cycle with negative weights $d_i$ are invariant. The determinant follows by the Schur complement at $L$. Blow down the unique $(-1)$-curve until two adjacent ones occur. There must be at least one since the cycle has a positive direction. For three vertices with just one $(-1)$-curve and weights $b,c\ge2$ on the others the determinant would be $b+c+3-bc\le3$, so $k_c\le2$, inconsistent with the sum. With two or three $(-1)$-curves the determinant is four, likewise impossible. Thus the terminal cycle has negative weights
\[
                       1,1,b_1,\ldots,b_M,\qquad M\ge2 .
\]
Here the $b_i$ have been relabeled. Contract the first vertex, leaving a fiber $F$ of square zero and a string $c=(b_1,\ldots,b_{M-1},b_M-1)$. Denote the positive continuant (tridiagonal determinant with adjacent entries $-1$) by $D$. Expansion along $F$ gives
\[
 t=D(c_1,\ldots,c_{M-1})+D(c_2,\ldots,c_M)+2\ge M+3,\qquad
 \sum b_i=3M+k_c-6 .
\]
The first determinant is at least $M$ and the second at least one. Enumerating compositions with parts at least two for $2\le M\le5$, $5\le P_0 f^2\le8$, and coprime factorizations of $P_0$ gives Table~\ref{eight} up to reversal.

\begin{table}[ht]
\centering
\caption{Starting cycles. The last four entries are matrix coefficients.}\label{eight}
\begin{tabular}{ccccrrrr}
\toprule
 & $t$ & $\{\rho_i\}$ & $(b_i)$ & $A$&$B$&$C$&$D$\\
\midrule
1&5&5&$2,2$&1&0&3&1\\
2&6&6&$2,3$&2&1&5&3\\
3&6&$2,3$&$2,2,2$&1&0&4&1\\
4&7&7&$2,4$&3&2&7&5\\
5&7&7&$3,3$&5&3&8&5\\
6&8&2&$2,2,2,2,2$&1&0&6&1\\
7&8&8&$2,5$&4&3&9&7\\
8&8&8&$3,4$&7&5&11&8\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Uniqueness on a ruled surface}
On the resulting surface $Y_0$ the pencil of $F$ is free by $H^1(\OO)=0$ and $\OO_F(F)=\OO_F$. Its two neighbors $S_1,S_2$ are sections of squares $-b_1,1-b_M$. The cycle $D_0$ remains anticanonical. The curves disjoint from it are just the canonical strings, as is seen before the corner contractions from the positive coefficients of $\pi^*(-K_S)$ on the cycle. They are vertical. A reducible fiber component $B$ off the cycle satisfies $0\le D_0 B=2-2p_a(B)+B^2$, so is a $(-1)$-curve meeting the cycle once or a $(-2)$-curve disjoint from it. Fibers are trees obtained by point blowups on a minimal ruling.

In a reducible fiber without cycle components the two sections meet different multiplicity-one $(-1)$-curves. Intersection with the fiber forces one neighbor of multiplicity one at each end and then successively a chain
\begin{equation}\label{unit}
                        (-1,-2^{\,\rho-1},-1)
\end{equation}
with all multiplicities one. We allow $\rho=1$. Contracting from either end in any allocation of $\rho$ steps recovers a smooth fiber.

For $M\ge3$ the $M-2$ intervening vertical components form a segment of a special fiber. Each attached tree begins with a $(-1)$-curve, followed only by canonical strings. If its multiplicity is $z$ and that of the attaching component is $h$, then intersection with the fiber gives
$z=h+z\sum j(\rho-j)/\rho$, one term per string attached at its $j$th member. Hence at most one string occurs, attached at an end, and $z=\rho h$, allowing $\rho=1$. Such a tree is made by $\rho$ consecutive blowups towards the attaching component. Count each such tree and each fiber \eqref{unit} once. Since $\rho(Y_0)=M+1+k_c$, the sum of the numbers of fiber components minus one is $M-1+k_c$. The special segment contributes $M-3$ when present, and each object counted contributes $\rho$. Thus there are two objects when $M\ge3$, one otherwise.

For $M=2$ the sections meet on a smooth fiber. In the unique fiber \eqref{unit} contract $b_1+1$ times on the first side and $b_2$ times on the second. The two sections now have square one and meet once. This is $\mathbb F_1$, since on $\mathbb F_e$ a section other than the negative section has square at least $e$ and of its parity. Off the negative section the two graphs in $\OO(1)$ are, after translation and scaling, zero and a linear form with prescribed zero. The three base points given by $F$, the contracted fiber and the crossing fix the base.

For $M=3$ the one vertical vertex has multiplicity one and square $-2$. The parameters are two and three, so it has the tree of parameter two and the remaining fiber is \eqref{unit} with $\rho=3$. Remove the tree and contract twice and once on the respective sides of that fiber. On $\mathbb F_0$ we get two constant sections, three marked fibers and a point on the special fiber off the sections. These data have a unique normalization.

For $M=5$ the parameters are two and one. The segment multiplicities $1,h,1$ force attached parameter sums $2-h,2-2/h,2-h$. Hence $h=2$ and there is one tree of parameter one on the middle vertex. Remove it, contract the middle and the first end, and contract once on either side of the other reducible fiber. Again the result is $\mathbb F_0$ with two constant sections and three marked fibers. Reversing the contractions, the middle vertex is obtained by blowing up the first section on the special fiber, then the node. With base and fiber coordinates $x,y$ its open coordinate is $y^2/x$, so scaling acts transitively with finite stabilizer on the possible attaching points.

These descriptions give existence as well as uniqueness. Blow up $F\cap S_2$ to recover the two adjacent $(-1)$-curves. Connected automorphisms preserve all the contractions, since they act trivially on the integral lattice and each negative curve is unique in its class. The displayed normalizations have finite stabilizers.

\subsection{The parameter rule and its converse}
Blow up the corner between the two $(-1)$-curves. Omitting the new $(-1)$-curve gives $[2,b_1,\ldots,b_M,2]$. Further corner blowups on the unique $(-1)$-curve change the remaining string $[h_1,\ldots,h_j]$ by either rule
\begin{equation}\label{moves}
 [h_1+1,h_2,\ldots,h_j,2],\qquad
 [2,h_1,\ldots,h_{j-1},h_j+1].
\end{equation}
Test $\gcd(n,P_0)=1$ only on the final string $n/a$. For instance the initial string in row three fails but the first move followed by the second twice yields $73/54$.

Equivalently take coprime positive $x,y$ with $x\le y$ when $A=D$ in Table~\ref{eight}. Solve $xj-yh=1$ with $0\le h<x$, $1\le j\le y$. Then
\[
 U=Ax+By,\quad V=Cx+Dy,\qquad n=xU+yV,\quad a=hU+jV.
\]
Apply the same final gcd test. Indeed put $T(b)=\left(\begin{smallmatrix} b&-1\\1&0\end{smallmatrix}\right)$,
$L_0=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and
$Z=L_0^{-1}(\prod_iT(h_i))L_0 L_0^{-\mathsf t}$.
Its initial value is the matrix in the table. Direct multiplication makes \eqref{moves} congruences by $L_0,L_0^{\mathsf t}$, respectively. Their product in reverse chronological order is
$\left(\begin{smallmatrix}x-h&y-j\\h&j\end{smallmatrix}\right)$
since the column sums run once through all coprime pairs by the subtractive Euclidean algorithm. Reversal interchanges the diagonal entries and exchanges the two operations. All nonsymmetric initial rows have $A<D$. The unique successive contractions down to two adjacent $(-1)$-curves recover the initial cycle and the word up to this reversal.

For sufficiency let $L$ now be the unique $(-1)$-curve in the cycle, and let $Q$ be the matrix of the final string. The divisor
\[
 P=L+\sum (Q^{-1}\epsilon)_i E_i\sim_{\QQ}-K_Y-\sum\gamma_i E_i
 \qquad\text{has}\qquad P^2=PL=-1+(a+a'+2)/n=t/n .
\]
It is nef, with null curves precisely the string and the canonical strings. Indeed a further null curve misses the cycle, so lies numerically in the span of the canonical strings by rank. Its intersections there are nonnegative, forcing nonpositive coefficients, impossible against an ample class. Apply \sref{contract}. The final string is noncanonical since equality $t=n$ would violate coprimality.

The full lattice of the cycle and canonical strings has index $\sqrt{tP_0}=P_0 f$ in the unimodular lattice. The saturation index of the exceptional part divides this number. Since $(n,P_0 f)=1$, the coordinates of a saturation element on the long string are integral by duality. Each canonical string admits an integral test class meeting just its end once among canonical components, from a terminal curve of \eqref{unit} or the attaching tree, using total transform thereafter. These classes generate the respective discriminant groups. This proves primitivity. Formula \eqref{balance} gives $\chi=0$, and \eqref{ant} forces the cycle to be preserved. The preceding stabilizer calculation and Theorem~\ref{criterion} now apply. All constructions admit real representatives. This finishes the fourth line of Theorem~\ref{classification}.

\section{Two noncanonical singularities and the equality case}\label{critical}
Assume now $s=2$, with at most one further canonical point by \cite[Theorem 1.2]{HK}. Put $c_i=a_i+a_i'+2-r_i$ at the two noncanonical points. Then
\[
 h^0(-K_S)=0,\qquad N=c_1/r_1+c_2/r_2-1,\quad 0<c_i<r_i .
\]
The lower bounds follow from $N>0$. In particular
$\ell^2\equiv c_i(R/r_i)\not\equiv0\bmod r_i$, so $Nn_*\ne4$.

\begin{lem}\label{strong}
We have $Nn_*<4$. Every effective rational divisor numerically equivalent to $-K_S$ gives a log canonical pair.
\end{lem}
\begin{proof}
Write $B_*=Nn_*/4$. For a prime $C\sim dA$ let $x=\ell/(d\lct(S;C))$. Then $x\le\max(1,\sqrt{B_*})$. Indeed if not, \eqref{vec} excludes a smooth chart curve and the extraction of \sref{unbranched} gives \eqref{negative} and \eqref{strict}, since only $x>1$, $x^2>B_E$ were needed. The contraction to a singular point produces a vector field, and contraction to a smooth point an anticanonical section. Both are impossible.

If $B_*>1$, take the ordinary chart blowup at an order $n_*$ point and divide by the local group. Let $u$ be the ramification along its exceptional curve $E$ on the cover, so $A_0=2/u$, $W=n_*/u^2$. The threshold $\tau$ of \eqref{tau} is exactly $\sqrt{NW}=A_0\sqrt{B_*}$, since a strict inequality gives a prime violating the preceding bound. Thus $D=P-\tau E$ is nef of square zero on this rank-two surface $V$, and
\[
                 (-K_V)D=\tau(\tau+1-A_0)/W>0.
\]
As a curve class it spans the extremal ray cut out by $D$. It is $K_V$-negative by the displayed inequality, so \cite[Theorem 3.2(3)]{Fuj} gives its contraction. Square zero forces a fibration. The general fiber $F$ is rational, avoids quotient points and satisfies
$2=(\tau+1-A_0)EF$. Since $\tau>A_0$ and $EF$ is a positive integer, $EF=1$ and $\tau=1+A_0$. Thus $Nn_*=(u+2)^2\ge9$, impossible. This proves the first assertion and gives $x\le1$ for every prime. Take convex combinations of $(\ell/d)C$ for the second.
\end{proof}

Call $S$ \emph{critical} if one of these pairs fails to be klt. Then some prime realizes $x=1$. Every effective degree exceeds $\ell$ by the lemma and \eqref{ant}. For this prime $\lambda=d/\ell>1$ so we can use the same extraction at a singular chart curve. The two inequalities \eqref{negative} and \eqref{strict} remain strict, since $B_E<1$ and the affine expression following \eqref{strict} decreases from zero at $d/\ell=1$. The contraction gives $K_T+G\equiv0$, and $Q_0$ is singular since otherwise \eqref{crep} gives $1=B_E$. The calculation of \eqref{vec} remains valid with zero first term, including the vanishing since $-K_T$ is ample. A positive correction would again give liftable automorphisms. Its vanishing forces every point to be canonical, as one vanishing term $(r-1-a)/r$ suffices at each point. Adjunction gives $\sum_{P\in G}(1-1/r_P)=2$. Besides $Q_0$ only the two ends of $E$ are possible. Thus the orders are one of the three Euclidean triples.

\subsection{The marked order}
Write $J$ for the order at $Q_0$ and $p,q$ for the others on $G$, and let $d=K_T^2$. On the minimal resolution $Y_T$, $\widehat G^2=d-2$. The resolution of the extraction $Y_1$ of \sref{unbranched} is obtained by $j$ successive blowups at the intersection of the transform of $\widehat G$ and the current end over $Q_0$. Negativity of
$E^2=d-2-j+(1-1/p)+(1-1/q)$
gives $d-2-j=-b\le-2$, in particular $j>0$. Thus this is the minimal resolution $Y$ of $S$. Removing the last exceptional curve $L$ leaves, besides any off-curve strings, the strings
\begin{equation}\label{critstrings}
        [2^{j-1},3,2^{J-2}],\qquad [2^{p-1},b,2^{q-1}].
\end{equation}
Consequently $b\ge3$.

The torsion of $\Cl(T)$ injects into the local class group at $Q_0$. Indeed represent a saturation element by a rational combination of exceptional components. If the coefficients on the marked string are integral, after pullback to $Y$ the coefficient on $L$ is integral. Subtract it times $L$. Primitivity for $S$ forces all remaining coefficients integral. Conversely the numerically trivial class $K_T+G$ is torsion and has unit residue at all three points. Hence the torsion order is $J=\operatorname{lcm}(p,q,J)$. Writing $R_T$ for the product of all orders on $T$, the primitive orthogonal lattice has determinant $R_T/J^2$. Since $-K_T$ is Cartier,
\[
 pq/J\le R_T/J^2\le d\le 9-((p-1)+(q-1)+(J-1))=pq/J .
\]
Thus there are no other points.

\subsection{The three marked pairs}
The cyclic cover associated to $K_T+G$ is connected by the faithful local character at $Q_0$. It is a smooth uniformizing cover at every singular point and \'etale elsewhere. Its source $U$ is del Pezzo of degree $pq$, with invariant Picard rank one by averaging. The pullback of $G$ is a smooth connected anticanonical elliptic curve. Its equation has primitive character for the natural anticanonical linearization, since at the fixed point above $Q_0$ the tangent determinant is one and the normal character primitive. We describe all possibilities. We use the elementary classification in degrees nine, eight and six, obtained by blowing down exceptional curves to $\PP^2$ or $\mathbb F_0$. Infinitely near centers and collinear triples are excluded by ampleness.

\smallskip
\noindent\emph{Orders $(3,3,3)$.}
On the plane the generator has distinct eigenvalues $1,\zeta,\zeta^2$ since there is no fixed divisor. Up to interchanging coordinates a primitive cubic is a combination of $x^2y,y^2z,z^2x$. All coefficients must be nonzero by smoothness at the vertices and are normalized to one by the diagonal group. The exponent matrix is nonsingular, giving smoothness on the torus. Cyclic permutation is transitive on the markings.

\smallskip
\noindent\emph{Orders $(2,4,4)$.}
The unique negative section excludes $\mathbb F_1$. On $\PP^1\times\PP^1$ the generator interchanges rulings and its square acts by two involutions, giving $(x,y)\mapsto(y,-x)$. The two diagonal corners have order four and the other two form an orbit of order two. For $\lambda=\pm i$ the primitive bidegree $(2,2)$ equation has form
\[
                    x-\lambda y+c(x^2y+\lambda xy^2)=0 .
\]
Smoothness at opposite corners requires both groups of terms. Simultaneous scaling gives $c=1$. The coordinates $x/y,xy$ are \'etale on the torus and make the smoothness check linear in either variable. Exchange of factors and simultaneous inversion account for the characters and the markings.

\smallskip
\noindent\emph{Orders $(2,3,6)$.}
On the plane blown up at the three coordinate points the six exceptional lines form a hexagon. There are no others by $\sum m_i=3t-1$, $\sum m_i^2=t^2+1$ for a plane image of degree $t$ and Cauchy's inequality. Each orbit sum is an integral multiple of the primitive anticanonical class, so the action is transitive. The generator rotates one step up to inversion. The kernel on the hexagon is the torus by contracting alternating edges. Use $g(x,y)=(y,y/x)$, removing any translation since $\det(1-g)=1$ on the character lattice. The fixed sets of $g,g^2,g^3$ have respectively one, three and four points on the torus and none on the boundary. The logarithmic area form is invariant. After division by the boundary section the anticanonical basis consists of $1$ and the orbit of $x$. For $\lambda^2-\lambda+1=0$ the equation is
\[
     x+\lambda^{-1} y+\lambda^{-2} y/x-1/x+
                              \lambda^{-4}/y+\lambda^{-5} x/y=0 .
\]
Multiplication by $xy$ gives a quadratic in $y$ of discriminant $(x^2+1)^2-4x(x+1)^2$, a quartic of discriminant $-110592$. On each edge the two adjacent terms give a linear equation with nonzero coefficients. Reflection exchanges the characters and the marking is unique.

In each model the stabilizers have determinant one and the curve contains all nonfree points by its character. The quotient curve is rational by Riemann--Hurwitz. Every automorphism of the pair lifts, since the trivialization of the $J$th power changes by a scalar admitting a $J$th root. The connected normalizer centralizes the action. In the three cases it reduces respectively to diagonal changes preserving the cubic, simultaneous scalings preserving the biquadratic, or torus elements fixed by the rotation. All are finite. This proves existence and uniqueness including the marking, also up to conjugation.

\subsection{Construction for every length}
Use \eqref{critstrings} with $j=b+d-2$, $b\ge3$. The orders and indices are
\[
\begin{array}{c|c|cc|c}
 (p,q,J)&j&r_A=(j+1)J-1&r_B=(b-2)pq+p+q&\ell\\ \hline
 (2,3,6)&b-1&6b-1&6b-7&5\\
 (2,4,4)&b&4b+3&8b-10&6\\
 (3,3,3)&b+1&3b+5&9b-12&6
\end{array}
\]
The two orders are coprime in each row. Put $P_Y=-K_Y-\sum\gamma_i E_i$, $R=r_A r_B$ and let $L_\perp$ be the projection of $L$ away from the strings. The end and middle entries of the inverse matrices give
\[
 R L_\perp^2=r_A pq-Jr_B=(pq)^2,\qquad
 R P_Y L=(p+q)r_A-(J-1)r_B=(p+q)pq.
\]
Thus $P_Y$ is on the positive side and $P_Y^2=(p+q)^2/R$. The saturation index divides $pq$ by the determinant after adjoining $L$, and its square divides $R$. In the first row $R$ is prime to six, in the second it has 2-adic order one, and in the third 3-adic order one. This proves primitivity.

We record a useful contraction observation. If disjoint negative strings span a codimension-one subspace and $P_Y$ as above has positive square on the ample side, the projection of any ample class to their orthogonal is a positive multiple of $P_Y$. That projection adds a nonnegative combination of the strings. Thus $P_Y$ is nef and positive on every other curve. Section~\ref{contract} contracts exactly the strings. Here $k=b+7$ components give $\chi=0$ by \eqref{balance}. A connected automorphism preserves $L$ and descends to the marked pair, hence is trivial. Also $Nn_*=(p+q)^2/\min(r_A,r_B)<4$. The central component of the second string has log discrepancy $(p+q)/r_B$ and order $pq/r_B$ on the image of $L$, of degree $pq$. This verifies criticality.

Only rows two and three at $b=3$ can agree, by $k,\ell$ and the smaller order. We prove they do agree in \sref{endpt} below. We omit the third row at this endpoint when counting.

\section{A finite calculation in the resolution lattice}\label{integer}

\subsection{Integral coordinates}
Let $k$ be the total length, $z_i=b_i-2$, $\gamma=Q^{-1}z$ and $\alpha_i=1-\gamma_i$. For each string $B$ of length $h$ and order $r$, write $f_i,g_i$ for the determinants strictly before and strictly after vertex $i$, respectively, with empty determinant one. Then
\begin{equation}\label{minor}
 r(Q_B^{-1})_{ij}=f_{\min(i,j)}g_{\max(i,j)},\qquad
 \alpha_i=(f_i+g_i)/r,\qquad D_B:=\sum_{i\in B}z_i\alpha_i=2-(2+f_h+g_1)/r .
\end{equation}
These follow by the tridiagonal recurrence and $Q_B\alpha=\epsilon$. For the last formula sum $z_i\alpha_i$ using $z=Q\mathbf1-\epsilon$ on the string.

Write a class as $(e,u)$, its pushforward degree and its intersections with the exceptional curves. Its square and anticanonical degree are
\begin{equation}\label{lattice}
 e^2/R-u^{\mathsf t}Q^{-1}u,\qquad \ell e/R+\gamma^{\mathsf t}u .
\end{equation}
On each string choose the local residue $x$ of $A$ in the basis given by the first end. The exact integrality conditions in an actual realization are
\begin{equation}\label{integral}
               \sum_{i\in B}f_i u_i\equiv ex\pmod r .
\end{equation}
Indeed the row of $f_i$ kills $Q_B$ modulo $r$, and $f_1=1$, so the kernel is exactly $Q_B\ZZ^h$. Start with any lift of $eA$ and add integral exceptional combinations. The residue is a unit and satisfies
\begin{equation}\label{units}
          g_1x^2(R/r)\equiv1,\qquad\ell x\equiv1+f_h\pmod r .
\end{equation}
Apply integrality of the square to a lift of degree one with only first-end intersections $x$, and use $-z=\epsilon-Q\mathbf1$ for $-K_Y$. Reversal replaces $x$ by $g_1x$. We keep the lexicographically smaller orientation, using the smaller residue in a tie. Distinct orders prevent permutation, and for a symmetric string equality of the two residues implies $g_1=1$, hence length one. Finally test that the sum in \eqref{lattice} is even on the indicated degree-one lift. This suffices for the characteristic congruence since the exceptional generators already satisfy it.

\begin{lem}\label{first}
For $e=1,2,\ldots$ set $m=ex\bmod r$ in $[0,r-1]$ independently on each string. For $i=h,h-1,\ldots,1$ replace $(u_i,m)$ by $(\lfloor m/f_i\rfloor,m\bmod f_i)$. With the resulting vector $u(e)$ set
\begin{equation}\label{H}
 H(e)=1+\tfrac12\left(e(e+\ell)/R+u(e)^{\mathsf t}Q^{-1}(z-u(e))\right).
\end{equation}
In any realization the first $e$ with $H(e)>0$ equals the least positive effective degree $e_0$. Each string then has at most one nonzero intersection, equal to one, and $u(e_0)$ is the actual vector of the strict transform.
\end{lem}
\begin{proof}
The final remainder is zero. By \eqref{integral} the lift is integral, and \eqref{H} is its Euler characteristic. The second cohomology vanishes by intersection of $K_Y$ minus the lift with $\pi^*(-K_S)$. Thus positivity implies effectivity. At $e=R$ positivity is automatic.

Conversely a curve of least positive degree is prime. Let $L$ be its transform and $E$ the reduced exceptional divisor. Since $e_0\ne\ell$, the class $K_Y+E+L$ has no section by pushforward and minimality. Duality and rationality imply $H^1(\OO_{E+L})=0$. The exact sequence of the union makes $L$ smooth rational, and its intersection with each connected string has length at most one, since that string supplies only one constant difference on the intersection scheme. As $1=f_1<\cdots<f_h<r$, the division algorithm recovers exactly the vector of $L$. Now $-K_YL>0$ by \eqref{lattice}, so $L^2\ge-1$ and $H(e_0)=2+L^2>0$. The same intersection conclusion holds for any prime of degree $d$ with $0<d-\ell<e_0$.
\end{proof}

We will use the following irreducibility test. An integral class $v$ of positive degree $d<2e_0$, square $-1$, anticanonical degree one and nonnegative intersections with all exceptional components is represented by a unique exceptional curve of the first kind. Indeed Riemann--Roch gives effectivity and only one nonexceptional component $B$ can occur, with multiplicity one. If $v=B+Z$ for a nonzero effective exceptional part, then $B^2\ge-1$ by adjunction and \eqref{lattice}, so
$-1=B^2+2vZ-Z^2>-1$. Negativity gives uniqueness.

\subsection{The common endpoint}\label{endpt}
At $b=3$ the last two rows of \sref{critical} have strings $[2,2,2,3,2]$, $[2,2,3,2,2]$, of orders $14,15$. Number the vertices from zero across the two strings. The linear congruences give $4,11$ modulo $14$ and $2,7,12$ modulo $15$. The unit and reversal tests leave $11,2$. Substitution in \eqref{H} gives $(H(1),\ldots,H(9))=(0,0,0,0,0,0,0,1,1)$. The classes of degrees eight and nine with unit intersections respectively at $\{3,5\}$ and $\{0,7\}$ satisfy \eqref{integral} and have square $-1$ and anticanonical degree one. Thus both are irreducible on either model. Blowing down either and continuing along the exposed end, for three or four contractions in all, gives the all-two arms with central square zero or one, respectively. In each case the projection of the center away from the arms has square $d=2$ or $3$ and intersects $-K$ in $d$. Since $K^2=d$ and the arms are orthogonal to $K$, this projection is $-K$ on the positive side. The contraction observation of \sref{critical} recovers the marked canonical surface with $K_T+G\equiv0$. The marked orders are respectively four and three. By marked uniqueness the two original models are isomorphic.

\subsection{The bounded search}
Assume henceforth that $S$ is noncritical. Any effective real divisor numerically equivalent to $-K_S$ is a finite convex combination of the rational prime multiples considered in Lemma~\ref{strong}. Every divisorial inequality is strict, and numerical and real linear equivalence agree here. As $-K_S$ is ample its real linear system is nonempty. Thus $S$ is exceptional in the sense of Liu and Shokurov. We use only their general bound $\alpha_i\ge1/13$ \cite[Theorem 1.6]{LS}. The enumeration retains equality at this cutoff even though \cite[Theorem 1.9(3)]{LS} gives the stronger lower bound $7/79$ in Picard rank one. From \eqref{balance} and Noether's formula,
\[
 \sum z_i=k-8,\qquad N=9-k+z^{\mathsf t}Q^{-1}z,\qquad
                 \sum z_i\alpha_i=1-N .
\]
Consequently $10\le k\le20$. The lower bound uses the two noncanonical strings. No discrepancy bound was used on the critical series.

\begin{prop}\label{sieve}
There are at most $59$ noncritical marked lattice inputs. All have $k\le16$. Their orders determine their markings, and the least effective class is a unique $(-1)$-curve on the resolution.
\end{prop}
\begin{proof}
Here and below we specify the finite calculations by bounded loops, including the comparison tests. The program \file{dual.py} implements the following enumeration.

\begin{enumerate}
\item For each $k$ and positive lengths $h,j$ with $h+j\le k$, use canonical order $P=1+k-h-j$, omitting order one. For $x=1,\ldots,k-9$ distribute $x$ and $k-8-x$ among the $h$ and $j$ entries, respectively, as nonnegative increments of two. Keep strings up to reversal. Require $\alpha_i\ge1/13$ and $D_B<12/13$ on each noncanonical string, since the other contributes at least $1/13$. Increasing an entry decreases the inverse matrix entrywise by the resolvent identity. Thus $\alpha$ decreases and $D_B$ increases by \eqref{minor}. These inequalities allow pruning. The reversal test is applied only to outputs.
\item Require orders $r<s$ and pairwise coprimality of $r,s,P$. Put $R=rsP$. Require $R(1-D_{B_1}-D_{B_2})$ to be a positive integer square $\ell^2$ and $\ell^2\max(s,P)<4R$. Loop over all units at each point, including the canonical point, with \eqref{units}, the orientation convention and the characteristic test.
\item Compute the first positive value of \eqref{H}, stopping at latest at $R$. Reject any string with sum of intersections greater than one. On all remaining inputs \eqref{lattice} gives $-1,1$ and $e_0>\ell$. Remove an input if at any met vertex
\[
                    \ell f_i g_i\ge e_0(f_i+g_i).
\]
Indeed the order of the minimal curve there is $f_i g_i/r$ by \eqref{minor}, so this witnesses failure of klt. Only equality occurs. We use this in one direction only.
\end{enumerate}
The counts are
\[
\begin{array}{c|rrrrrrrrrrr|r}
 k&10&11&12&13&14&15&16&17&18&19&20&\text{sum}\\\hline
 \text{input}&13&24&45&69&70&93&171&78&123&68&23&777\\
 \text{rejected}&0&10&29&56&59&86&166&75&121&67&23&692\\
 \text{equality}&2&3&3&3&3&3&3&3&2&1&0&26\\
 \text{left}&11&11&13&10&8&4&2&0&0&0&0&59
\end{array}
\]
The largest first degree is $55$. For example orders $8,37$, residues $3,30$, $\ell=2$ and strings $[2,3,2]$, $[2^6,4,2]$ first give positivity at $14$. The second remainder is $13$ whereas $f=(1,2,3,4,5,6,7,22)$, excluding a single unit. As a check, for $10\le k\le16$ replace the discrepancy tests by $D_B<1$ and the constant four by nine. Of $1771$ inputs, $1692$ fail the intersection test and $20$ give equality, leaving precisely the same marked list. Sorting by orders gives no repeats or coincidences with the critical orders for the same $k$. This proves the proposition.
\end{proof}

\section{Realization of the short strings}\label{models}

\begin{prop}\label{sixty}
The $59$ inputs of Proposition~\ref{sieve} give $64$ complex isomorphism classes and $60$ isometry classes. The input with orders $11,13$ gives two inequivalent real models.
\end{prop}

\subsection{Reduction to nineteen configurations}
We use eighteen rows of three-armed configurations and one further row X. For all but the input $(11,13)$ the first vector in Lemma~\ref{first} meets an end of one noncanonical string and an interior vertex $G$ of the other, missing the canonical string if present. This is an assertion about the retained inputs, before existence is known. In a realization the intersections have multiplicity one and take place away from all corners.
$[2^{j-1},d_1+1,d_2,\ldots,d_s]$ with $d_1\ge2$. Contract the least curve $L$ and $j-1$ successive exposed ends. The first step raises both incident squares by one and creates one transverse intersection. Inductively each exposed $(-1)$-end joins $G$ to the next vertex, away from the other two neighbors of $G$. Each contraction brings together two transverse branches meeting the contracted curve at distinct points. We obtain a center $G_0$ of square $G^2+j$ and three nonempty arms, namely $[d_1,\ldots,d_s]$ and the strings on either side of $G$, read outwards. A canonical string of order $P$, if present, is separate. Of the $k$ string vertices we lost $j-1$, while the Picard number dropped from $k+1$ to $k+1-j$. Retain the arm arising from the first string as the marked arm. The order of the two other arms plays no role. Sort by these data and record the determinant of the first arm and $j$. Table~\ref{armrows} lists the results. An entry $s{:}i\text{--}j$ allows every integer from $i$ through $j$ on the arm of determinant $s$. The column of orders specifies the representative used for direct construction. The supplement gives the full list in \file{short.csv}. The comparison in \file{crosscheck.py} checks the marked strings, including the effect of reversal on each residue.

Conversely blow up the marked intersection $j$ times towards the center, ending with $L$. With string orders $r_A,r_B$, first fraction $r_A/a_A$ from the end meeting $L$, remaining arm determinants $p,q$, and $R=Pr_A r_B$, the target least degree $e$ satisfies
\begin{align*}
 e^2&=-R+(R/r_A)a_A+(R/r_B)pq,\\
 \ell e&=-R+(R/r_A)(1+a_A)+(R/r_B)(p+q).
\end{align*}
To see precisely what is needed for the converse, start with a configuration obtained in this way from a realization of any input of the row. Use a choice of the row, possibly a different one, and form the two strings by the indicated blowups. The last exceptional curve meets the end of one string and the interior vertex of the other as above. The right sides of the two formulas are now $R L_\perp^2$ and $R P_YL$, respectively, computed before any primitivity assertion. Thus $L_\perp^2=e^2/R>0$ and $P_Y=(\ell/e)L_\perp$ by the one-dimensional orthogonal complement. Projection adds an effective combination of string components, so this is the positive side. The full sublattice obtained by adjoining $L$ to the strings has absolute determinant $R L_\perp^2=e^2$. The saturation index $\delta$ of the strings divides its index $e$ since the saturation intersects this full sublattice precisely in the strings. Also $\delta^2\mid R$. Testing these divisibilities leaves only $\delta=1$ except that $\delta=2$ is also possible arithmetically in N3a and N3b. We make no transfer between those rows, even though their unmarked graphs coincide.

For each transfer the contraction observation of \sref{critical} therefore applies. The resulting surface has $\chi(T_{\cS})=0$ by the weights and \eqref{balance}, and $N n_*<4$ by the input. A connected stabilizer of the configuration fixes each component and lifts along the prescribed corners, hence descends to the contracted surface. Conversely a connected automorphism group of the surface lifts to the minimal resolution, acts trivially on its discrete Picard group and fixes the negative curve $L$ since its class has just one representative. It descends through the successive contractions. These actions are faithful on the common open set. In particular finiteness of the automorphism group passes from one realization to the next.

No surface so obtained can be critical, by the comparison of orders at fixed $k$ in Proposition~\ref{sieve}. Its marking is consequently the unique retained one. The degree of the image of $L$ is $e$, since $P_YL=\ell e/R$. Thus the backward reduction recovers the original configuration by uniqueness of the least curve. In the rows with several choices the three determinants are distinct. The arm to use for any other choice is therefore intrinsic, and the constructions in the two directions are inverse on isomorphism classes, commuting with conjugation. Rows M7, P2 and P3 with repeated determinants are treated directly with their labels. In particular we never divide a count by the order of an abstract graph symmetry.

\begin{table}[ht]
\caption{The marked configurations. The middle column lists the arms from the center out. A superscript on a weight denotes repetition.}\label{armrows}
\centering\footnotesize\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrcclcr@{}}
\toprule
Row& Orders & $G_0^2$ & Arms & Choices & $P$ & Count\\
\midrule
M1&$5,27$&$-1$&$[2]\,[2^{2}]\,[3,2^{5}]$&$2{:}1\text{--}2,\,3{:}1\text{--}3,\,13{:}2\text{--}5$&1&9\\
M2&$3,67$&$-1$&$[2]\,[2^{2}]\,[4,2^{6}]$&$2{:}1,\,22{:}2\text{--}3$&1&3\\
M3&$5,83$&$-1$&$[2]\,[2^{2}]\,[5,2^{7}]$&$3{:}1,\,33{:}2$&1&2\\
M4&$11,101$&$-1$&$[2]\,[2^{2}]\,[6,2^{8}]$&$46{:}2$&1&1\\
M5&$14,37$&$-1$&$[2]\,[2^{3}]\,[2,3,2^{3}]$&$14{:}2\text{--}3$&1&2\\
M6&$14,67$&$-1$&$[2]\,[2^{3}]\,[3,3,2^{4}]$&$28{:}2$&1&1\\
M7&$15,41$&$-1$&$[2^{2}]\,[2^{2}]\,[2^{2},3,2^{2}]$&$15{:}2$&1&1\\
N1&$19,29$&$0$&$[2]\,[2^{4}]\,[3,2^{2}]$&$2{:}3\text{--}4,\,5{:}3\text{--}7,\,7{:}4\text{--}8$&1&12\\
N2&$31,37$&$0$&$[2^{2}]\,[2^{3}]\,[2,3,2]$&$4{:}4,\,8{:}4\text{--}5$&1&3\\
N3a&$29,64$&$0$&$[2]\,[2^{5}]\,[4,2^{2}]$&$6{:}4$&1&1\\
N3b&$44,53$&$0$&$[2]\,[2^{5}]\,[4,2^{2}]$&$10{:}5$&1&1\\
W1&$17,57$&$1$&$[2^{2}]\,[2^{3}]\,[3,2]$&$3{:}5\text{--}7,\,4{:}5\text{--}8,\,5{:}6\text{--}9$&1&11\\
C1&$11,15$&$-1$&$[2]\,[2^{5}]\,[3,2^{2}]$&$2{:}1,\,6{:}1\text{--}2$&1&3\\
C2&$11,31$&$-1$&$[2]\,[2^{5}]\,[4,2^{3}]$&$6{:}1$&1&1\\
C3&$5,23$&$-1$&$[2^{2}]\,[2^{5}]\,[3,2]$&$3{:}1,\,6{:}1$&1&2\\
P1&$7,19,2$&$-1$&$[2]\,[2^{3}]\,[3,2^{3}]$&$2{:}1,\,4{:}1\text{--}2$&2&3\\
P2&$5,19,3$&$-1$&$[2^{2}]\,[2^{2}]\,[3,2^{2}]$&$3{:}1$&3&1\\
P3&$7,17,2$&$-1$&$[2^{3}]\,[2^{3}]\,[3,2]$&$4{:}1$&2&1\\
\bottomrule\end{tabular}\end{table}

\subsection{How to verify and use the center data}
Table~\ref{centers} specifies the representatives on Hirzebruch surfaces $\mathbb F_n$. Write $(a,c)=a\sigma+cF$ for the negative section and a fiber, with an ordered choice for $n=0$. For example $U_7(1,3)$ means the initial curve $U$ of class $(1,3)$ has label seven. The entry $i(A,B)$ means to blow up a point on exactly the indicated tracked curves, assigning label $i$ to the new exceptional curve. Letters denote initial curves, numbers denote previously created curves, and all are current strict transforms. All multiplicities are one except that $2B$ means a double point of $B$. The number $k$ is one plus the number of steps. Labels $0$ through $k-1$ give the final exceptional strings in the order of the lattice calculation. Higher labels need not be consecutive. Row X is the case $(11,13)$.

Here are the checks showing why this particular list of centers suffices in both directions. Use the basis $\sigma,F$ and the total transforms of the new exceptional curves. Append at each step a coordinate equal to the negative of the indicated multiplicity for each old vector, zero for an unmentioned vector, and use the new unit vector for the exceptional curve. In this basis the pairing is
\[
 (a,c,u)(b,d,v)=ad+bc-nab-u^{\mathsf t}v,\qquad
             -K_Y=(2,n+2,-1,\ldots,-1).
\]
For the first $k$ labeled vectors $v_i$ the following finite tests give
\begin{align*}
 (v_i v_j)&=-Q,\quad -K_Yv_i=2-b_i,\quad
 D=(R/\ell)(-K_Y-\textstyle\sum_{i<k}\gamma_i v_i),\\
 D&\text{ integral and primitive},\qquad D^2=R,\qquad D(\sigma+(n+1)F)>0 .
\end{align*}
For every basis vector $w$, \eqref{integral} holds with $e=wD$, $u_i=wv_i$. Here $D(\sigma+(n+1)F)$ uses the total pullback of the ample class from the ruled surface. The checks identify the entire marked lattice in any realization. Indeed $D^\perp$ has determinant $R$ and therefore equals the string lattice, while intersection with $D$ surjects onto $\ZZ$. Given a positive or negative degree, take any vector of that degree. The differences in its intersection coordinates allowed by \eqref{integral} are exactly the image of the string lattice. The same holds in degree zero. Consequently these coordinates give an isometry from the calculated lattice to the lattice of any realization, carrying $-K$ to $-K$ as this class is determined by its degree and intersections. In particular this comparison does not assume that a given surface already admits the indicated map to a ruled surface.

For the two exceptional divisibility tests the actual vectors $D$, in the order of the blowups of Table~\ref{centers}, are
\[
\setlength{\arraycolsep}{1.7pt}\begin{array}{c|rrrrrrrrrrrrrrr}
 \mathrm{N3a}&58&87&-29&-29&-31&-17&-17&-17&-17&-17&-14&-14&-14&-14\\
 \mathrm{N3b}&73&277&-29&-29&-29&-56&-56&-56&-56&-56&-56&-14&-14&-14&-14 .
\end{array}
\]
Both are primitive. This verifies the missing index test separately for each construction. For each further vector the square is $-1$, anticanonical degree one and all intersections with the first $k$ vectors nonnegative. For ease of checking, its degrees in contraction order are as follows.
\[
\begin{array}{lr@{\qquad}lr@{\qquad}lr}
 \mathrm{M1}&7,10&\mathrm{M2}&8,9&\mathrm{M3}&9,10\\
 \mathrm{M4}&10,11&\mathrm{M5}&10,14&\mathrm{M6}&12,14\\
 \mathrm{M7}&12,14&\mathrm{N1}&11,13,19&\mathrm{N2}&14,15\\
 \mathrm{N3a}&14,17,29&\mathrm{N3b}&14,29&\mathrm{W1}&13,14,17\\
 \mathrm{C1}&8,11&\mathrm{C2}&10,11&\mathrm{C3}&9,10,15\\
 \mathrm{P1}&10,14&\mathrm{P2}&12,15,20&\mathrm{P3}&12,14,21\\
 \mathrm X&10,11,16
\end{array}
\]
The first number is always $e_0$. The irreducibility test following Lemma~\ref{first} applies except at $29$ in N3a and N3b. Since the minimum degree is $14$, a decomposition of the pushforward of degree $29$ would have exactly two prime terms, of degrees $14,15$, both with multiplicity one. Here $\ell=2$ and $15-\ell<14$. On the first string the residues of $15x$ are respectively $6$ modulo $29$ and $19$ modulo $44$, whereas the two lists of $f_i$ are $(1,2,3,4,5,11,17,23)$ and $(1,2,3,4,5,6,25)$. The last assertion in the proof of Lemma~\ref{first} excludes degree fifteen. The argument excluding an exceptional summand is unchanged. This proves the existence of every required contraction curve on any realization.

Read the steps backwards. All the curves are now known to exist and are distinct by their classes. Each image of a surviving curve stays irreducible. The vector of the next curve to contract, after deleting the coordinates already removed, is the last exceptional basis vector. It has square $-1$ and anticanonical degree one, hence is smooth rational by adjunction. Blowing it down identifies the orthogonal complement with the next Picard lattice. A surviving curve meeting it $m$ times has image of multiplicity $m$ at the center, and its coordinate $-m$ is deleted. This gives the specified incidences, including the exclusions, at every step.

We reach a smooth rational surface of rank two, hence some $\mathbb F_n$. Except in M7 and X the negative curve $Z$ determines $n$ and the section. The fiber class is then the unique nef class of square zero and intersection one with $Z$, and the resulting coordinates are those of the table. In M7 a curve of square one forces $\mathbb F_1$ by $a(2c-na)=1$ and $c\ge na$. Its class is $(1,1)$ and $U$ has square five and meets it three times, which gives $(1,3)$ by irreducibility. In X, $V^2=0$ and $VW=1$ make $V$ a ruling fiber, after choosing the ruling when $n=0$. Since $W^2=2$ it is a section with $2c-n=2$, $c\ge n$. Index two would place $U$ in $2\sigma+3F$ in the basis with $F=V$, contradicting irreducibility. On $\mathbb F_0$ use $V$ as the first basis vector as in the table. The remaining classes follow by intersection with $V,W$.

An isomorphism of contracted surfaces lifts to the minimal resolutions. The ample generator of the free class group is intrinsic. Thus the orders and the oriented residues of \sref{integer} fix the labeled strings pointwise on the graph, even if the graph alone admits a reversal. The degree and all string intersections now fix each auxiliary class, hence each of its negative curves. The isomorphism therefore follows the whole path down to a labeled isomorphism of configurations on the ruled surface. In the other direction, such an isomorphism lifts through all the centers. For existence, the integer checks, the contraction observation and finiteness of the stabilizer give a realization as above. The calculation is implemented in \file{dual.py}. An independent check, \file{check\_printed.py}, reads both printed tables, computes the normal by signed maximal minors, and reconstructs the other forty inputs after splitting off the total transforms of the contracted curves as an orthogonal block of square $-1$ classes.

\begingroup
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{4pt}\setlength{\LTpost}{6pt}
\footnotesize
\begin{longtable}{@{}lc p{4.98in}@{}}
\caption{Blowup centers and labels on the ruled surfaces.}\label{centers}\\
\toprule
Row&$n$&Initial classes and successive centers\\\midrule\endfirsthead
\multicolumn{3}{l}{\emph{Table \thetable\ continued}}\\
\toprule Row&$n$&Initial classes and successive centers\\\midrule\endhead
\bottomrule\endfoot
M1&1&\raggedright $Z_{6}(1,0)\quad U_{7}(1,3)\quad V_{9}(1,1)$\par $5(Z,U)$ $4(5,U)$ $3(4,U)$ $2(3,U)$ $11(2,U)$ $0(U,V)$ $1(0,U,V)$ $8(1,U,V)$ $10(1,8)$\tabularnewline[4pt]
M2&2&\raggedright $B_{7}(2,4)\quad F_{9}(0,1)\quad Z_{10}(1,0)$\par $6(2B)$ $5(6,B)$ $4(5,B)$ $3(4,B)$ $2(3,B)$ $1(2,B)$ $12(1,B)$ $0(B,F)$ $8(0,B,F)$ $11(0,8)$\tabularnewline[4pt]
M3&1&\raggedright $Z_{8}(1,0)\quad U_{9}(1,3)\quad V_{11}(1,1)$\par $7(Z,U)$ $6(7,U)$ $5(6,U)$ $4(5,U)$ $3(4,U)$ $2(3,U)$ $13(2,U)$ $0(U,V)$ $1(0,U,V)$ $10(1,U,V)$ $12(1,10)$\tabularnewline[4pt]
M4&1&\raggedright $V_{3}(1,1)\quad Z_{11}(1,0)\quad U_{12}(1,3)$\par $10(Z,U)$ $9(10,U)$ $8(9,U)$ $7(8,U)$ $6(7,U)$ $5(6,U)$ $4(5,U)$ $15(4,U)$ $0(V,U)$ $1(0,V,U)$ $2(1,V,U)$ $13(2,U)$ $14(2,13)$\tabularnewline[4pt]
M5&2&\raggedright $V_{4}(1,2)\quad Z_{8}(1,0)\quad U_{9}(1,4)$\par $7(Z,U)$ $6(7,U)$ $5(6,U)$ $13(5,U)$ $0(V,U)$ $1(0,V,U)$ $2(1,V,U)$ $3(2,V,U)$ $10(3,U)$ $11(3,10)$\tabularnewline[4pt]
M6&2&\raggedright $V_{4}(1,2)\quad Z_{9}(1,0)\quad U_{10}(1,4)$\par $8(Z,U)$ $7(8,U)$ $6(7,U)$ $5(6,U)$ $13(5,U)$ $0(V,U)$ $1(0,V,U)$ $2(1,V,U)$ $3(2,V,U)$ $11(3,U)$ $12(3,11)$\tabularnewline[4pt]
M7&1&\raggedright $U_{3}(1,3)\quad V_{8}(1,1)\quad W_{9}(1,1)$\par $5(U,V)$ $6(U,5,V)$ $7(U,6,V)$ $4(U,7)$ $12(4,7)$ $0(U,W)$ $1(0,U,W)$ $2(1,U,W)$ $10(2,W)$ $11(2,10)$\tabularnewline[4pt]
N1&1&\raggedright $Z_{6}(1,0)\quad U_{8}(1,2)\quad V_{9}(1,1)\quad F_{10}(0,1)$\par $7(Z,U,F)$ $14(7,F)$ $3(U,V)$ $2(3,U)$ $1(2,U)$ $0(1,U)$ $12(0,U)$ $4(3,V)$ $5(4,V)$ $11(5,V)$\tabularnewline[4pt]
N2&1&\raggedright $U_{4}(1,3)\quad V_{8}(1,2)\quad Z_{9}(1,0)$\par $11(U,Z)$ $10(U,Z,11)$ $5(U,10)$ $13(5,10)$ $0(U,V)$ $1(0,U,V)$ $2(1,U,V)$ $3(2,U,V)$ $7(3,V)$ $6(3,7)$ $12(3,6)$\tabularnewline[4pt]
N3a&1&\raggedright $Z_{8}(1,0)\quad U_{10}(1,2)\quad V_{11}(1,1)\quad F_{12}(0,1)$\par $9(Z,U,F)$ $16(9,F)$ $4(U,V)$ $3(4,U)$ $2(3,U)$ $1(2,U)$ $0(1,U)$ $14(0,U)$ $5(4,V)$ $6(5,V)$ $7(6,V)$ $13(7,V)$\tabularnewline[4pt]
N3b&3&\raggedright $U_{6}(1,5)\quad V_{10}(1,4)\quad Z_{11}(1,0)$\par $13(U,Z)$ $12(U,Z,13)$ $16(U,12)$ $0(U,V)$ $1(0,U,V)$ $2(1,U,V)$ $3(2,U,V)$ $4(3,U,V)$ $5(4,U,V)$ $9(5,V)$ $8(5,9)$ $7(5,8)$ $14(5,7)$\tabularnewline[4pt]
W1&1&\raggedright $Z_{8}(1,0)\quad U_{9}(1,2)\quad F_{10}(0,1)\quad V_{11}(1,1)$\par $7(Z,F)$ $6(7,F)$ $14(6,F)$ $5(U,V)$ $4(5,U,V)$ $13(4,V)$ $3(4,U)$ $2(3,U)$ $1(2,U)$ $0(1,U)$ $12(0,U)$\tabularnewline[4pt]
C1&1&\raggedright $B_{5}(2,2)\quad U_{7}(1,3)\quad Z_{8}(1,0)$\par $9(U,Z)$ $11(U,9)$ $0(B,U)$ $1(0,B,U)$ $2(1,B,U)$ $3(2,B,U)$ $4(3,B,U)$ $6(4,B,U)$ $10(4,6)$\tabularnewline[4pt]
C2&1&\raggedright $Z_{7}(1,0)\quad U_{8}(1,3)\quad B_{10}(2,2)$\par $6(Z,U)$ $5(6,U)$ $12(5,U)$ $0(U,B)$ $1(0,U,B)$ $2(1,U,B)$ $3(2,U,B)$ $4(3,U,B)$ $9(4,U,B)$ $11(4,9)$\tabularnewline[4pt]
C3&1&\raggedright $Z_{2}(1,0)\quad F_{5}(0,1)\quad U_{6}(1,1)\quad B_{8}(2,3)$\par $3(Z,F,B)$ $4(3,F,B)$ $16(4,B)$ $9(2B)$ $11(B,9)$ $0(U,B)$ $1(0,U,B)$ $7(1,U,B)$ $10(1,7)$\tabularnewline[4pt]
P1&2&\raggedright $B_{6}(2,4)\quad U_{8}(1,2)\quad Z_{9}(1,0)$\par $5(2B)$ $4(5,B)$ $3(4,B)$ $11(3,B)$ $0(B,U)$ $1(0,B,U)$ $2(1,B,U)$ $7(2,B,U)$ $10(2,7)$\tabularnewline[4pt]
P2&2&\raggedright $U_{3}(1,2)\quad B_{5}(2,4)\quad Z_{8}(1,0)\quad F_{9}(0,1)$\par $2(U,B,F)$ $16(2,B,F)$ $6(2B)$ $7(B,6)$ $11(B,7)$ $0(U,B)$ $1(0,U,B)$ $4(1,U,B)$ $10(1,4)$\tabularnewline[4pt]
P3&1&\raggedright $Z_{3}(1,0)\quad U_{5}(1,2)\quad B_{7}(2,3)\quad F_{9}(0,1)$\par $4(Z,U,B,F)$ $18(4,B,F)$ $8(2B)$ $11(B,8)$ $0(U,B)$ $1(0,U,B)$ $2(1,U,B)$ $6(2,U,B)$ $10(2,6)$\tabularnewline[4pt]
X&0&\raggedright $U_{3}(1,2)\quad V_{6}(1,0)\quad W_{7}(1,1)\quad B_{9}(2,2)$\par $4(U,V,B)$ $5(4,U,V,B)$ $16(5,U,B)$ $11(2B)$ $0(U,W,B)$ $1(0,U,W,B)$ $2(1,U,W,B)$ $8(2,W,B)$ $10(2,8)$\tabularnewline[4pt]
\end{longtable}\endgroup

\subsection{Eleven configurations of sections}
All incidence arguments use the following conventions. A center listing a smooth curve lies on its current strict transform. An omitted label rules out that curve at the center. After the first blowup over a point, every subsequent point over it lies on some exceptional curve already produced there. In particular a new center listing only initial letters starts over a different point. The arithmetic genus of an integral curve $(a,c)$ is $(a-1)(c-1-na/2)$ by adjunction. Each section is smooth. For a curve of arithmetic genus one with a prescribed double point, the drop of one in genus leaves a smooth rational strict transform and no other singularity.

Off $Z=\sigma$ use base coordinate $t$ and fiber coordinate $w$ of $\OO(n)$, replacing $w$ by $w/t^n$ at infinity. Automorphisms over the base are $w\mapsto cw+P(t)$ with $c\ne0$, $\deg P\le n$. A section of class $(1,n+s)$ has polar divisor of degree $s$ as a meromorphic section. Two smooth branches lose exactly one unit of contact at each common blowup. If after one blowup they continue at distinct points on the new exceptional curve, their original contact was simple. We apply this rule throughout.

In M1, M3, M4, M5 and M6 the second center is on $U$ off the transform of $Z$, so the two poles of $U$ are simple and one is marked. Its intersection number $n+2$ with $V$ is exhausted at one point. Normalize the marked pole, the other pole and the contact to $\infty,0,1$. Translation and scaling give uniquely
\[
                    V=0,\qquad U=(t-1)^{n+2}/t ,
\]
with a section denoted by its fiber coordinate. The first sequence follows $U$ at the marked pole and the other follows the contact and the specified exceptional corners. Indeed the $n+2$ common centers of $U,V$ account for the entire intersection. Conversely this rational section has the prescribed two simple poles and its only zero at one. Once two smooth branches separate, any continuation along just one of them is determined by its intersection with the last exceptional curve.

In M7 set $V=0$. The two triple contacts of $U$ with $V,W$ lie over distinct points since $VW=1$. Neither can be the crossing of $V,W$, since each total intersection with $U$ is used up at its triple contact. Put them at $0,\infty$ and the crossing of $V,W$ at one. Then
$W=t-1$, $U=t^3/(t^2+t+1)$.
Indeed the numerator of $U$ is proportional to $t^3$ and that of $U-W$ must be constant. At infinity the difference has order three in the bundle coordinate.

In N1 and N3a the single pole of $U$ lies on the marked fiber. At the other marked point the continuations along $U$ and $V$ separate immediately. Thus only one of their two intersections is marked. Put it at infinity, and the marked simple intersection with $V$ and the residual intersection at zero and one. Thus $V=0$, $U=t(t-1)$, $F=\{t=\infty\}$. In W1 the pole cannot be on $F$, since the center $7(Z,F)$ omits $U$. The double contact cannot lie on $F$, since $5(U,V)$ omits $F$, and $V$ is disjoint from $Z$. They give $V=0$, $U=(t-1)^2$, $F=\{t=0\}$.

In N2 and N3b the two common blowups of $U,Z$ give one double pole. The initial center on $U,Z$ omits $V$, so the simple pole of $V$ is different. The $n+3$ common centers account for $UV=n+3$ at a third point. Put these at $\infty,0,1$, translate away the polynomial part of $V$ and normalize the leading coefficient of the difference. Then
\[
 V=-(-1)^{n+3}/t,\qquad U=((t-1)^{n+3}-(-1)^{n+3})/t .
\]
All eleven configurations are real and unique. The three distinguished base points and the fiber normalizations give finite stabilizers. Indeed the action on the base has finite image and a fiber automorphism fixing two distinct labeled sections is the identity. The remaining infinitely near points are fixed by the branch or corner indicated in Table~\ref{centers}.

\subsection{Four plane cubics}
On $\mathbb F_1$ contract $Z$. A curve $(a,c)$ becomes a degree-$c$ plane curve of multiplicity $c-a$ at the image point. For a nodal cubic choose normalization parameters zero and infinity over the node. Sections of a line give cubics with constant coefficient a fixed nonzero multiple of the leading coefficient. By scaling the parameter arrange equality, giving
\begin{equation}\label{cubic}
                           [x:y:z]=[t:t^2:1+t^3].
\end{equation}
Conics give precisely the analogous subspace in degree six by dimension and injectivity of restriction. In particular a divisor of three smooth points counted with multiplicities is cut by a line exactly when their product is $-1$. For six smooth points the conic condition is product one. The smooth flexes have $t^3=-1$. The projective automorphisms are $t\mapsto\zeta t$ or $\zeta/t$, $\zeta^3=1$, by preservation of the two branches and the linear system. They act simply transitively on ordered distinct flexes. For a cuspidal cubic with cusp at infinity, vanishing differential gives a common ratio of quadratic to cubic coefficients. Translation gives the span of $1,t,t^3$, so zero is the only smooth flex and every conic restriction has vanishing fifth coefficient.

In C1 and C2 the center after the first one on $U,Z$ follows $U$ off $Z$. Hence the two intersections with $Z$ are simple and distinct. Their contraction gives a nodal cubic with one marked branch. The smooth conic $B$ avoids the node and has contact six at $t_0$. Hence $t_0^6=1$. If $t_0^3=-1$ this is a double flex line. The remaining choices are transitive under rotations fixing the marked branch. At $t_0=1$ the unique conic is
\[
                 z^2-6xz-6yz+21x^2-22xy+21y^2=0 .
\]
Its restriction is $(t-1)^6$. Reducibility would force a flex at one. Take the branch zero and follow the centers. This gives one real model per row.

In C3 and P3 the plane cubic is singular since the marked double point is away from $Z$. In C3 the cubic $B$ passes through the contracted point $P$ smoothly. The local intersection of the image of $F$ with the cubic at $P$ is $1+2$, by the product of multiplicities at $P$ and the two common centers upstairs. Thus its total contact is three, giving a flex tangent downstairs. The line $U$ is a flex tangent at another point $Q$, excluding a cusp. Fix $P=-1$, $Q=-\zeta$ with $\zeta$ a nontrivial cube root of unity. The choice of one branch after blowing up the node gives two models, since the stabilizer of the ordered flexes is trivial. Conjugation followed by $t\mapsto1/t$ restores the ordered flexes and exchanges branches.

In P3 again $P$ is a flex. The conic $U$ has intersection divisor $2P+4Q$ on $B$, since at the first common blowup upstairs it separates from the continued contact of $B,F$. A cusp would give $P=0$ and the fifth coefficient of $t^2(t-Q)^4$ would force $Q=0$. Thus in \eqref{cubic} set $P=-1$. Then $Q^4=1$, $Q\ne-1$. For $Q=1$ the divisor $P+2Q$ is a line section, so the conic is doubled. The choices $\pm i$ are exchanged by inversion, which generates the stabilizer of $P$. At $Q=i$ the unique conic restricts to $(t+1)^2(t-i)^4$ and is irreducible, since neither $3Q$ nor $P+2Q$ is a line section. The ordered points have trivial stabilizer. In particular the choice of a node branch cannot be undone by a labeled automorphism. Conjugation at $Q=i$ followed by inversion restores $P,Q$ and exchanges those branches.

\subsection{Three bisections}
In M2, P1 and P2 the bisection $B$ of class $(2,4)$ on $\mathbb F_2$ is disjoint from $Z$ and has arithmetic genus one. The double point is a node. Indeed after the first blowup at the double point the smooth transform meets the new exceptional curve in length two. If concentrated at one point, the next blowup there would place the third prescribed center on the older exceptional curve as well. This is excluded in M2 by $4(5,B)$, in P1 by $3(4,B)$ and in P2 by $11(B,7)$. Completing the square gives $w^2=f(t)$ for a binary quartic with one double and two simple roots. Normalize them to $0,1,\infty$. We obtain
\[
                            w^2=t^2(t-1).
\]
The remaining group is generated by sign change and
$(t,w)\mapsto(t/(t-1),w/(t-1)^2)$, since the midpoint of the two roots on each fiber is preserved.

In M2 the marked tangent fiber may be taken at one and sign exchanges the two branches. In P1 write $U=q(t)$ with leading coefficient $a$. The order-four contact is off the node and off the two branch fibers, where a section would meet the smooth bisection transversely. In particular its base point $u$ is finite, and $a\ne0$ since otherwise the section would pass through the branch point at infinity. Restriction to the section gives $q^2-t^2(t-1)=a^2(t-u)^4$. Then
\[
                 (q-a(t-u)^2)(q+a(t-u)^2)=t^2(t-1).
\]
The two coprime factors have degrees one and two, so are $c(t-1),t^2/c$. Their difference has a double root, forcing $c^2=4$ and $u=2$. Up to sign $U=t^2/4+t-1$. In fact $(t-1)^2 q(t/(t-1))=q(t)$ and the derivative of this base change at zero is $-1$. Thus it preserves $U$ and exchanges the node branches.

In P2 take the marked tangent fiber at one. Write $U=a(t-1)(t+v)$, since $U$ passes through the point over one and misses the branch point at infinity. A triple contact at $u\ne0,1$ requires
\[
              (t-1)(t+v)^2-t^2/a^2=(t-u)^3 .
\]
Thus $v^2=u^3$, $v^2-2v=3u^2$, $2v-1-1/a^2=-3u$. With $s=v/u$ this gives $(s-2)(s+1)^2=0$. The root $-1$ is excluded and $u=4$, $v=8$, $a=1/(3\sqrt3)$ up to sign. After fixing the tangent fiber there is only the sign change, and it carries $U$ to the opposite section. The remaining stabilizer is trivial. The two slopes at the node are $\pm i$, exchanged by conjugation.

\subsection{Two real models with identical strings}
In X the strings are $[2,2,3,2]$, $[2^5,3]$ with residues $8,7$, $R=143$ and $\ell=1$. Use coordinates $x,y$ on the factors of $\mathbb F_0$, so $V$ is a fiber of the first projection. The centers require, at distinct $P,Q$,
\[
 \begin{aligned}
 I_P(U,V)=I_P(V,B)=2,\quad &I_P(U,B)=3,\\
 I_Q(U,W)=I_Q(U,B)=3,\quad &I_Q(W,B)=4 .
 \end{aligned}
\]
All these orders are exact. For instance the three common centers of $U,B$ at each point exhaust $UB=6$, and the two and four common centers exhaust $VB=2$ and $WB=4$. The double point of $B$ is elsewhere. Here $U$ is the graph of a degree-two function of $y$, branched at $P$ and unramified at $Q$ by its contact with the degree-one graph $W$. Normalize $P$, the other ramification point and $Q$ to $(\infty,\infty),(0,0),(1,1)$. Then
\[
                 U:\ x=y^2,\qquad V:\ x=\infty,\qquad
                 W:\ x=(3y-1)/(3-y).
\]
The last graph differs from $y^2$ by $(y-1)^3/(3-y)$. Agreement to order three determines it uniquely since two different graphs of bidegree $(1,1)$ meet only twice. A factor exchange cannot preserve the class of $V$. Each factor has three points fixed by the normalization, so there is no residual projectivity.

Since $VB=2P$ the affine $x^2$ coefficient of $B$ is a nonzero constant, normalized to one. Restriction to $U$ is a nonzero multiple of $(y-1)^3$. Comparing the high terms gives
\[
          B:\ (x-y^2)(x+b y+c)+b(y-1)^3=0,\qquad b\ne0 .
\]
Restriction to $W$ gives $(y-1)^3((W+b y+c)/(3-y)+b)$. Hence contact four requires $1+c+3b=0$ and is then exact, since the bracket is $(W-1)/(3-y)$ and $W$ has nonzero derivative at one. At $Q$ the $x$ derivative is $-2b$, and at $P$ the linear coefficient of $1/x$ is $-1$ after homogenization. With $t=y-1$ the discriminant in $x$ is
\[
            (t-b)\big(t(t+2)^2-b(t-2)^2\big).
\]
The cubic factor takes value $8b^2$ at $b$ and has discriminant $128b(b^2-22b-4)$. At $y=\infty$ the other point is simple by the coefficient $1-x$ of $y^2$. Over finite $y$ the equation is monic in $x$, so completing the square identifies singular points precisely with multiple roots of the discriminant. The required double point therefore occurs exactly for
\[
                              b=11\pm5\sqrt5 .
\]
The derivative discriminant $4(b^2-20b+4)$ is then nonzero, so the double point is an ordinary node and the discriminant is not a square. The simple factor $t-b$ gives irreducibility over $\CC(y)$. There is no fiber component, by monicity at finite $y$ and the nonzero restriction at infinity. These two real values cannot be interchanged by an isomorphism or by conjugation.

\subsection{Completion of the classification}
In each row the specified contacts determine all remaining centers. Explicitly, at a point of multiplicity $m$ substitute $u^{-m}f(u,u(v+\lambda))$ for a finite direction $\lambda$, and $u^{-m}f(uv,u)$ for the vertical direction. Smooth branches remain transverse to the new exceptional curve. At a node the two slopes are distinct and both transverse. At a blowup of a corner the two new attachment points on the exceptional curve are distinct. In particular a branch transverse to the previous exceptional curve goes through a different point from its old direction. This verifies the indicated continuations and separations, including the final corners. The program \file{centers.py} checks the multiplicities and the updated intersection products in all $25$ choices before the elementary identifications above, comprising $250$ centers of which $192$ are infinitely near. In particular the prescribed strings are smooth and have precisely the required transverse intersections. The finite stabilizers descend and lift as proved above. Theorem~\ref{criterion} and \sref{inverse} give an isolated metric in each conjugacy class.

There is one complex class per input except for the two inputs of C3 and the single inputs P2, P3 and X, each giving two. Equivalently, the four inputs in C3, P2 and P3 contribute four conjugate pairs, and the other $55$ inputs contribute $56$ fixed classes. Only X retains two classes after conjugation. This proves Proposition~\ref{sixty}. Together with \sref{action}, the branched cases and Sections~\ref{unone} and~\ref{critical}, it proves Theorem~\ref{classification}. The topology and counting of the nondiscrete part remain to be justified.

\section{Topology of the metric space}\label{topology}

\subsection{Counting components}
The normalized equation spaces in \sref{multi} give local sections of the deformation map after ordering roots and fixing projective coordinates. Indeed straightening the leading coefficients, division in the eliminant and recovering the equations are algebraic on the indicated coordinate opens. For conics one can choose eigenvectors and square roots locally. The tangent calculation of \sref{upper} identifies the remaining parameters with the full smooth deformation germ before its finite quotient. Proposition~\ref{germ} therefore gives homeomorphisms to open subsets of $\cM$. All the lists are disjoint by the marked classification and cover $\cM$. Each parameter space is connected, so each open summand, whose complement is also open, is a component.

With no weight one we have two fixed points. With one weight one, infinity is fixed and the extra fiber or the linear leading coefficient in E supplies one further label when present. With weights $(1,1,v)$, $v>1$, the number of labels is $i+e$ as in \sref{multi}. The two positive-dimensional ordinary plane cases there give $X_{1,2},X_{2,2}$. The counts from \file{planes.csv} are
\[
\begin{array}{c|rrrrrrrr}
 h&8&7&6&5&4&3&2&1\\\hline
 r=0&1&0&0&0&0&0&3&1\\
 r=1&0&1&2&4&0&12&9&58\\
 r=2&0&0&0&2&4&5&31&77
\end{array}
\]
In the first four rows of Table~\ref{tails}, $u=1$ adds respectively one copy with $r=0$, one with $r=1$, one with $r=1$, and three with $r=1$. The other parameters add countably infinitely many with $r=1,2,2,2$ respectively. For example $m=2u+1$ works in the fourth row. The discrete part is countable and already the extra-symmetry line gives infinitely many isolated points.

\subsection{Two and four real dimensions}
For $h=1$ the cross ratio $\lambda$ identifies $M_{0,4}$ with the triply punctured line. For $r=0,1$ the full group of six cross-ratio transformations acts, with quotient coordinate
\[
                  (\lambda^2-\lambda+1)^3/(\lambda^2(1-\lambda)^2).
\]
Indeed the function is invariant of degree six and the deleted set is its pole fiber. For $r=2$ the action may be taken to be inversion, so $\lambda+\lambda^{-1}$ gives $\CC\sm\{2\}$. Conjugation now gives $\mathbb H$ and $\mathbb H\sm\{0\}$ up to translation. Their boundaries have different numbers of components.

For $X_{2,0}$ the binary quintic invariants $I_4,I_8,I_{12}$ give $\PP(1,2,3)$ with repeated-root curve $I_4^2=128I_8$ \cite[Section 1, pp.~424--425]{dPW}. Replace the second coordinate by $I_4^2-128I_8$. All coordinates are real-defined and the complement is $\CC^2/\{\pm1\}$. Taking conjugation as well amounts to independent sign changes on the real and imaginary planes. Each quotient is a plane by complex squaring, so $X_{2,0}\cong\RR^4$.

For $X_{2,1}$ put the fixed point at infinity, center the other four by translation and write their polynomial as $z^4+Az^2+Bz+C$. Thus $X_{2,1}=Y\sm D$ where
\[
 Y=\PP(2,3,4)/\langle\kappa\rangle\cong\PP(1,2,3)/\langle\kappa\rangle
\]
via $[A:B:C]\mapsto[A:C:B^2]$, and $D$ is the image of the discriminant. We show that $Y$ is a topological four-sphere and that $D$ may be shrunk to a point.

First $Y$ admits local semialgebraic Euclidean charts. At smooth real points use local lifts of conjugation in a weighted chart, reducing to standard conjugation by diagonal scaling, and square the imaginary plane modulo sign. At the two singular points the chart actions are $\frac12(1,1)$ and $\frac13(1,2)$. Conjugate one coordinate if necessary so that both eigenvalues equal $\zeta_r$. Regard the real and imaginary planes as two complex lines with coordinates $s,t$ and put $U=s+it$, $V=s-it$. The actions are now
\[
       (U,V)\mapsto(\zeta_r U,\zeta_r^{-1}V),\qquad (U,V)\mapsto(V,U).
\]
The proper surjection $(UV,U^r+V^r)$ separates orbits by recovering $U^r,V^r$ as an unordered pair and fixing the product. This gives the desired charts.

The image $D_\infty$ of the vanishing of the weight-one coordinate is a closed disk, the conjugation quotient of $\PP(2,3)$. Its complement is $\CC^2/\langle\kappa\rangle\cong\RR^4$. The discriminant is also a disk after conjugation. Indeed the expression $(z-x)^2(z^2+2xz+y)$ defines a continuous bijection from $\PP(1,2)$ to the discriminant before conjugation. When there are two double roots they are opposite and the two expressions are identified by scaling by $-1$. The quadruple root would require the excluded zero parameter. Compactness gives a homeomorphism compatible with conjugation.

Triangulate $Y$ with both disks and finitely many closed coordinate boxes and their boundaries whose interiors cover $Y$. Apply \cite[Theorem 2.2(1)]{Shi} to the constant function with these compact subsets. The semialgebraic Hauptvermutung \cite[Theorem 2.1]{Shi} makes the boxes PL balls and the disks intrinsically PL disks. Thus the ambient triangulation is a PL manifold. This argument requires existence of PL identifications only. A collapsible subpolyhedron has a ball as closed regular neighborhood \cite[Proposition 4.7]{Spa}. Each disk is therefore the intersection of nested closed PL four-balls with successive balls in the interior, using sufficiently fine derived neighborhoods. No local flatness of the disk is needed.

For such a sequence, shrink the image of the next ball inside the current ball by a homeomorphism fixed on its boundary, making the image diameter less than $2^{-i}$ at stage $i$ in a fixed compatible metric. This is possible using radial shrinkage on a compact subset of the interior in standard ball coordinates. Later changes are confined to the small image. The uniform limit is onto by compactness and collapses exactly the intersection, since every point outside eventually has stationary image separated from the remaining balls. The resulting quotient is homeomorphic to $Y$. Applying this first to $D_\infty$ gives $Y\cong S^4$ by one-point compactification. Applying it to $D$ and removing the collapsed point gives $X_{2,1}\cong\RR^4$.

\subsection{A cohomological distinction}
For $h\ge2$ we claim
\[
 \dim_{\QQ}H^2(X_{h,r},\QQ)=
 \begin{cases}0&r=0,1,\\1&r=2.\end{cases}
\]
For finite smooth actions the cohomology of the quotient is the invariant cohomology over fields of characteristic prime to the group order. Small neighborhoods lift to unions of contractible balls, so higher direct images vanish and averaging splits off the constant sheaf.

Let $F_m(V)$ denote ordered configurations. By forgetting the last point and using Leray--Hirsch inductively, cohomology for $V=\CC$ is generated by $b_{ij}=\dd\log(z_i-z_j)/(2\pi i)$, and for $V=\CC^*$ also by $a_i=\dd\log z_i/(2\pi i)$. The fibration is locally trivial by disjoint disks and the forms restrict to meridian bases on the fibers. For $r=1$ fix infinity. Pullback to $F_{h+2}(\CC)$ is injective since the affine quotient has a section and it respects permutations. Any two distinct edges can be exchanged by a permutation, so every wedge of two edge classes has zero average. This proves the vanishing, also for the larger group at $r=0$.

For $r=2$ take $m=h+1$ and divide $F_m(\CC^*)$ by scaling. Write
\[
 A=\sum a_i,\quad B=\sum_{i<j}b_{ij},\qquad
 T=\sum_{i<j}(a_i+a_j)\wedge b_{ij}.
\]
The only potentially nonzero averaged wedges are mixed, with two orbits according to incidence. Thus $T,A\wedge B$ span the permutation invariants. Scaling has a section $z_1=1$. Integration along the action circle kills pullbacks but sends $A\wedge B$ to $mB-\binom m2 A\ne0$ by a meridian at $z_1=z_2$. This leaves at most one dimension. The invariant form $mT-2A\wedge B$ is horizontal for scaling. Integrate it on the torus where $z_3$ circles zero and $z_1$ circles a fixed nonzero $z_2$ in disjoint small disks, other points far away. Only $a_3,b_{12}$ have nonzero periods and the integral is $\pm2$. The class is rational and conjugation invariant since conjugation negates the degree-one classes. This proves the claim.

\subsection{The two remaining eight-dimensional spaces}
At every point $p$ of $X_{4,1}$ the link is a seven-sphere modulo a subgroup of $\mathfrak S_6\times\langle\kappa\rangle$, of order prime to seven. Thus the link has zero third cohomology over $\FF_7$ and
$H^4(X_{4,1},X_{4,1}\sm\{p\};\FF_7)=0$.

In $X_{4,0}$ take the seventh roots of unity. A projectivity preserving them preserves their circle, hence cyclic order up to reversal. Rotations and inversion give the entire dihedral group of order fourteen. Including conjugation gives a group $\Gamma$ of order $28$ with normal rotation subgroup $C_7$. The tangent characters of the rotation are $2,3,4,5$ modulo seven, since the seven tangent lines give the regular representation and the projective Lie algebra removes $0,1,-1$. Thus the action of $C_7$ on the tangent sphere is free. The lens space $L=S^7/C_7$ has the cohomology of $BC_7$ in degrees below seven by the classifying map. In the circle bundle $BC_7\to BS^1$ the Euler class is seven times a generator. The mod-seven Gysin sequence gives a fiber generator $u$ in degree one and a pulled-back generator $v$ in degree two with $uv\ne0$ by integration along the fiber. Inversion changes both signs. Thus $uv$ is invariant under $\Gamma/C_7$ and survives this order-four quotient. The link has nonzero third cohomology and the local fourth cohomology is nonzero. This distinguishes $X_{4,0}$ from $X_{4,1}$. Different dimensions are distinguished by covering dimension. The counts above now give Table~\ref{types} and prove Theorem~\ref{top}.

\section*{Computational supplement}
The proof of Theorem~\ref{max} is independent of the computer calculations. For Theorems~\ref{top} and~\ref{classification}, the text gives the parameter ranges for all infinite series. The directory \file{anc} contains the finite catalogue, the Python programs, and the data. The file \file{sources.json} contains the five JavaScript source listings, the two transcribed tables, the data guide, and a sample verification log as UTF-8 text.

In \file{anc}, first run \file{python -B unpack.py} to restore these text files. This step checks their digests and does not execute the listings. See \file{README.md} for the data dictionary. With Python 3.12 and Node.js installed and Python assertions enabled, run \file{python -B verify.py}. This regenerates five CSV tables and one JSON file in a temporary directory and compares them byte for byte with the supplied files. Run \file{python -B check\_printed.py} separately to check the tables in the \LaTeX{} source against the retained lattice inputs. These calculations require neither network access nor third-party packages.

For marked planes, \file{planes.cjs} implements the affine recursion of \sref{multiend}, using safe-integer tests and integer division for the bounds. A second enumeration in \file{planes\_independent.cjs} checks the finite list and bounded portions of the series. The text justifies the unbounded ranges. For the two-string sieve, \file{dual.py} uses \eqref{H} independently of the program that generates \file{short.csv}. The calculations on local equations use exact arithmetic in $\QQ(i,\sqrt{3})$ and $\QQ(i,\sqrt{5})$. These checks cover the integer and polynomial calculations specified in the proofs. The geometric arguments in \sref{models} determine equivalence under conjugation.

\section*{AI USE DECLARATION}
OpenAI's ChatGPT and Codex were used throughout the research and preparation of this manuscript. Their contributions included developing mathematical arguments, proposing and testing cases, writing proofs, generating and checking code, locating references, and preparing the English text and \LaTeX{} source. In particular they contributed to the quotient and deformation arguments in Sections~\ref{surface}--\ref{action}, the moment comparison in Proposition~\ref{freeze}, the second-branch argument in \sref{upper}, the normal forms, valuative estimates and enumerations in Sections~\ref{multi}--\ref{oneend}, the covering and contraction arguments of Theorem~\ref{criterion}, the cycle and marked-cover constructions in Sections~\ref{unone}--\ref{critical}, the lattice sieve and explicit realizations in Sections~\ref{integer}--\ref{models}, and the topological distinctions in \sref{topology}. This use included substantive mathematical contributions to the proposed proofs of all three main theorems. The calculations in the supplement were also developed and run with AI assistance.

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doin}[2]{\href{https://doi.org/#1}{#2}}

\end{document}